\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!38!black,citecolor=blue!38!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Continuous Common Halos at Every Diameter},pdfauthor={Fengyou Sun},pdfsubject={Continuous Common Halos at Every Diameter}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\en}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\mathfrak c}
\newcommand{\oD}{\overline D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\av}{avg}
\DeclareMathOperator{\esssup}{ess\,sup}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[1]
\title[Continuous common halos at every diameter]{Beyond the Halo Conjecture: Continuous Common Halos at Every Diameter}
\author{Fengyou Sun}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
In every finite dimension we construct two nested recurrent translation-invariant Busemann--Feller density bases whose indicator maximal operators agree pointwise under every diameter restriction. One continuous function gives their halo constants for all heights above one and all nonempty sets of allowed diameters, including singletons. Its value at one is one and it is asymptotic to $2^d t\log t/\log\log t$ at infinity. One basis differentiates the class defined by the common halo. For the other, a compactly supported function in that class has infinite upper derivative throughout the unit cube. We also show that failure of weak type $(1,1)$ under translations forces a quantitative lower bound on the increase of the halo immediately to the right of one.
\end{abstract}
\maketitle

\section*{Introduction}

A halo constant measures the largest expansion of a set at a prescribed density. What can be learned about differentiation if we know this expansion at every height and can prescribe the diameter of the averaging sets? We construct bases for which even the entire collection of indicator tests leaves the differentiation question undecided. The main point is to obtain a single continuous halo, including at height one, while imposing these constraints simultaneously.

\subsection*{Bases and diameter restrictions}
We use the Busemann--Feller convention for differentiation bases \cite{guzman,hagelstein}. A basis $\B$ in $\R^d$ consists of bounded nonempty open sets, with arbitrarily small members through every point. Each point of a member may use its average. We require all translates and impose no dilation condition. For $I\subseteq(0,\infty)$ write
\[
 \av_R f=\frac1{|R|}\int_R f,\qquad
 M_{\B,I} f(x)=
 \sup_{\substack{x\in R\in\B\\ \diam R\in I}}\av_R |f|,
\]
\[
 \Phi_{\B,I}(t)=\sup_{0<|E|<\infty}
      \frac{|\{M_{\B,I}\ind_E>1/t\}|}{|E|}
      \quad (t>1).
\]
Here $|\,\cdot\,|$ denotes Lebesgue measure, diameters are Euclidean and an empty supremum of nonnegative averages is zero. We omit $I$ for the unrestricted operators and halos. No measurability condition on $I$ is needed. The strict superlevel set is a union of open members and can be exhausted in measure by finite subunions. For this reason upper estimates can be proved for finite lists of active sets, those whose averages exceed the specified threshold. We extend each halo by $\Phi_{\B,I}(t)=t$ on $[0,1]$.

The same formulas define $M_{\mathcal A}$ and $\Phi_{\mathcal A}$ for an arbitrary family $\mathcal A$ of bounded nonempty open sets, even if it has no shrinking members. Weak type $(1,1)$ means that
\[
       |\{M_{\mathcal A}f>\lambda\}|\le C\|f\|_1/\lambda
               \qquad(f\in L^1,\ \lambda>0)
\]
with one constant for the family. For the family of all open axis-parallel cubes we write $M_{\rm cube}$. One can take $C=3^d$ for this family. From a finite active list select disjoint cubes greedily in decreasing side. Each discarded cube lies in the concentric triple of a selected cube it meets. Sum the integrals on the disjoint cubes and then exhaust the output. We use this estimate also for cubes in lower dimensions.

Differentiation of $f$ means that the averages over $x\in R\in\B$ converge to $f(x)$ as $\diam R\to0$, for almost every $x$. The upper derivative $\oD_{\B}f(x)$ is the corresponding upper limit. A density basis differentiates every indicator. The question posed by the Halo Conjecture for bases invariant under translations and positive dilations concerns differentiation in the \emph{native class}
\[
                   \left\{f:\int_{\R^d}\Phi_\B(|f|)<\infty\right\}.
\]
We call a density basis positive if it differentiates this class, and negative otherwise. Here we study the question under translations alone. A translation-invariant basis is \emph{recurrent} if each finite list of members can be contracted into the basis by a common arbitrarily small positive factor.

\subsection*{Exact equality and continuity}
Theorem~\ref{everycontinuous} gives, for each $d\ge1$, a positive and a negative basis made of finite unions of open axis-parallel boxes. For each $I$, their maximal operators agree on every indicator at every point. In addition their halo constants have a value $\Psi(t)$ independent of $I\ne\varnothing$. These are distinct assertions. Equality across bases at a fixed $I$ does not compare outputs obtained from different sets of allowed diameters. Once the unrestricted upper bound is known, it suffices to recover $\Psi(t)$ from below at each single diameter. The test sets for these lower bounds may depend on both the height and the diameter.

The function $\Psi$ is continuous on $[1,\infty)$. It has two quantitative features,
\[
 \liminf_{t\downarrow1}
 \frac{\Psi(t)-1}{(t-1)\log(1/(t-1))}\ge 2,\qquad
 \lim_{t\to\infty}\frac{\Psi(t)\log\log t}{t\log t}=2^d .
\]
The first follows from Theorem~\ref{lowerrate} and Corollary~\ref{uniformlowerrate}. In particular the right derivative at one is infinite. The second attains the sharp coefficient under translations in Theorem~\ref{sharpcoefficient}. Indeed the exhibited divergence rules out weak type $(1,1)$, since the witness belongs to $L^1$ and such a bound implies differentiation by continuous approximation. Throughout we write
\[
 \ell(s)=\frac{1+\log^+s}{\log(e+\log^+s)},\qquad
 w(s)=s\ell(s),\qquad \log^+s=\max(0,\log s)\quad(s>0),
\]
with natural logarithms, $\ell(0)=1$ and $w(0)=0$. The native integrability condition for this pair is equivalent to $\int w(|f|)<\infty$.

\subsection*{Construction and organization}
The appendices give the preliminary estimates and the original construction under translations developed in \cite{papertwo}. In particular, the main sets there have variants which preserve each individual indicator test at the same observation point and diameter. The choice of variant can depend on the test set. This dependence permits the full main sets to collect contributions from many levels of an unbounded function even when the variants differentiate that function. We use the term \emph{analytically equivalent} for bases with identical upper and lower extrema of signed averages on every locally integrable real input at each point below each strict upper diameter cutoff. We write $\cc=2^{\aleph_0}$. The finite-list energies and their cutoff convention are defined in Appendix~\ref{dual}, and the energy conclusions used below are stated in Lemma~\ref{many19}. No proof here requires a result from a companion manuscript.

For clarity, a fresh entry specifies one array with its physical side and grid lengths. Each rescaled copy is a separate occurrence. A main array uses the labels and paths of Appendix~\ref{sharptranslation} with the block sizes of Appendix~\ref{optimaltrans}. An ordinary site carries one label. A rare site carries a path in one column. A full parent for a label uses every site carrying it, and a variant is a subset satisfying \eqref{bandvariants}. The auxiliary arrays are separate from these main arrays. In Sections~\ref{origjump} and~\ref{strictsection} we use exactly the original auxiliary arrays of Appendix~\ref{bands}. Elsewhere we specify replacements. A grid cell is open when used to form a basis member. In sums and integrals we may partition by half-open cells of the same grid. Pointwise recovery of an observation point is always proved for the actual open members.

Section~\ref{oneprofile} changes the auxiliary sets to achieve equality at every diameter with an explicit profile that has a jump at one. Sections~\ref{origjump} and~\ref{strictsection} explain the obstruction for the original single-label sets. Section~\ref{continuous} removes the jump with equality required above a prescribed height. Section~\ref{heightobstruction} gives the restriction on approach to one. Finally, Sections~\ref{allcontinuous}--\ref{assemblysection} construct one profile and one pair working at every height. The proof controls overlaps between sets with nearly full coverage and the remaining active members. This is where tracking the full cost of the overlap becomes necessary for an exact halo constant.

\section{One exact halo at every diameter}\label{oneprofile}

Theorem~\ref{bandmain} keeps the indicator operators equal across bases for each given restriction. We now arrange that even the numerical value of the halo is independent of the restriction. Throughout this section the bases are constructed afresh.

\begin{theorem}[Exact equality at every height and diameter]\label{allheights}
For each $d\ge1$ there are nested translation-invariant Busemann--Feller density bases $\B_0\subset\B_+\subset\B_-$ in $\R^d$ satisfying all the conclusions of Theorem~\ref{bandmain} and, simultaneously, for every nonempty $I\subset(0,\infty)$ and every $t>1$,
\begin{equation*}\tag{1.a}\label{sameprofile}
 \Phi_{\B_0,I}(t)=\Phi_{\B_+,I}(t)=\Phi_{\B_-,I}(t)
                  =\Phi_{\B_-,(0,\infty)}(t)=t L_t .
\end{equation*}
Here $L_t$ is given by \eqref{profileformula} below. In particular
$L_t\sim 2^d\log t/\log\log t$. The regions are finite unions of open boxes. The two recurrent bases $\B_0,\B_-$ have opposite differentiation behavior in the common native class.
\end{theorem}

At each prescribed diameter we approach a chosen halo from below using many disjoint labels sharing a small common set. For the upper bound we first account for groups of such labels covering nearly a whole cube. An estimate for the interaction of these groups with all remaining averages is essential. Summing separate bounds for the two contributions would lose the exact value.

\subsection{The profile and its tangent bounds}
Fix a sufficiently large constant $N$ depending only on $d$. For $t\ge1$ set
\begin{equation*}\tag{1.b}\label{profileformula}
\begin{gathered}
 x=x_t=N+\log t,\qquad \eta=\eta_t=(\log\log x)^{-1/100},\\
 L_t=2^d(1+100\eta)\frac{x}{\log x}
            \left(1+\frac{e^N\log N}{\log x}\right),
 \qquad q_t=L_t^{-1},\qquad p_t=q_t/t,\\
 \alpha_t=tL'_t/L_t,\qquad \theta=(1+\eta)x,\qquad
                         \lambda=\theta\eta^{20}.
\end{gathered}
\end{equation*}
Only $t>1$ is used for the halo. On $[0,1]$ we retain the convention of the introduction. The factor in parentheses involving $e^N$ permits uniform estimates down to $t=1$ and tends to one at infinity for fixed $N$. In the estimates preceding the conclusion, little-oh bounds are uniform as $N$ increases, with $d$ fixed.

Write $K=e^N\log N$ and $D_x=x\,d/dx$. Then
\[
 D_x\log L_t=1-\frac1{\log x}-\frac{K}{(\log x+K)\log x}
     -\frac{\eta}{(1+100\eta)\log x\log\log x}.
\]
This lies in $[0.99,1]$ and its $D_x$ derivative is bounded uniformly. Hence $\alpha_t\asymp1/x$, $d\alpha_t/d\log t=O(x^{-2})$ and $q_t$ is decreasing and convex, since
$t^2 q_t''=q_t(\alpha_t+\alpha_t^2-d\alpha_t/d\log t)>0$.
Also $L_t\ge e^N$ and $\log L_t\le N+O(\log x)$, whence
\[
              e^{-x-O(\log x)}\le p_t\le e^{-x}.
\]
Call $s$ in range at $t$ if
\begin{equation*}\tag{1.c}\label{scalerange}
                    x/(\log x)^3\le x_s\le 2x .
\end{equation*}
We call smaller parameters early and larger ones late. Throughout \eqref{scalerange},
\[
 \eta_s/\eta=1+o(1),\qquad
 L_s/L_t=(x_s/x)^{1+O(1/\log x)}
             =(x_s/x)(1+o(\eta^2)).
\]
This follows by integration of the logarithmic derivative over an interval of length $O(\log\log x)$ in $\log x$. For early parameters $L_s/L_t\le(\log x)^{-2}$.

Let $v_s=(1+\alpha_t)L_s/L_t$. On \eqref{scalerange},
\begin{equation*}
 p_s(v_s-1)_+\le\alpha_t p_t,\qquad
 p_s e^{-\theta(1-v_s)_+}\lesssim p_t .
\end{equation*}
Indeed convexity gives $q_s\ge (1+\alpha_t)q_t-\alpha_t q_t s/t$. Divide the resulting upper bound on $(1+\alpha_t)q_t-q_s$ by $s$ and take the positive part. This proves the first inequality, with equality at $s=t$. For the second one only $s<t$ needs attention. Write $b=x_s/x$. Integrating the logarithmic derivative gives $b\le L_s/L_t\le b^{1-\kappa}$ with $\kappa=3/(\log x-3\log\log x)$. Concavity at one gives $1-v_s\ge(1-\kappa)(1-b)-1/x$. Also $\log(L_t/L_s)\le-\log b\le 6(1-b)\log\log x$ by the secant bound over $[(\log x)^{-3},1]$. Since $\kappa=o(\eta)$ and $\log(p_s/p_t)=x(1-b)+\log(L_t/L_s)$,
\[
  \log(p_s/p_t)-\theta(1-v_s)_+
           \le 2-\tfrac12\eta x(1-b).
\]
In particular the second bound gains a factor $e^{-\eta x/4}$ when $v_s<1/2$, since then $b<1/2$.

\subsection{A dual estimate for the interaction between stages}
All pointwise inequalities between grid functions in the estimates below are understood almost everywhere. We will divide a finite active list into groups with almost full coverage of a cube, called high packets, and the remaining members, called low. The following estimate uses only the hypotheses stated here.

\begin{lemma}[Mixed dual estimate]\label{lem:mixedcharge}
Use finitely many stages ordered from coarse to fine as in Lemma~\ref{bandordinary}, with coarse and fine dyadic lengths $H_j$ and $h_j$ satisfying $h_j\ge H_{j+1}$. Write $\langle\cdot\rangle_j$ for averaging on the coarse cells of stage $j$. Suppose $Y_j,P_j$ are nonnegative bounded functions of bounded support, constant on the fine and coarse cells respectively, and
\[
 \langle e^{\theta Y_j}\rangle_j\le e^{\lambda P_j},\qquad
 \lambda/\theta\le\eta^{15},\qquad P=\sum_j P_j\le\eta^{-5},
 \qquad \int P\lesssim W .
\]
All grids have the same origin. The list of packets below is finite. The multiplicity bound and the implied constants are fixed independently of $t,N$ and the list. Here $W\ge0$ is the low weight. Let the nonnegative low test $Z$ satisfy $Z\le Y=\sum_jY_j$ and $\int_E Z\ge(1+\eta^3)p_tW$.

For each high packet $h$ of stage $j=j(h)$ and parameter $s=s_h$ in the range \eqref{scalerange} let $Q_h$ have volume $V_h$. Assume the $Q_h$ have bounded multiplicity. Inside $Q_h$ let $D_h$ be a union of coarse cells at stage $j$ that is disjoint from every other high cube, and put
\[
    \mu_h=\esssup_{D_h}P,\qquad
    \sum_h\mu_h V_h\lesssim W .
\]
Take $\mu_h=0$ if $D_h$ is empty. Suppose $F_h\ge0$ is supported in $Q_h$, and for some $0<\epsilon_h\le1/100$,
\[
   \int_E F_h\ge(1+20\epsilon_h)(1+\alpha_t)p_t V_h,\qquad
   F_h\le R(1-\chi_h)+v_s\chi_h\quad\hbox{on }Q_h,
               \qquad 0\le R\lesssim_d 1/L_t.
\]
Here $0\le\chi_h\le1$ is supported in $D_h$, constant on the fine cells of stage $j$, with
\[
  \int\chi_h\le(1+\epsilon_h)p_s V_h,\quad
  \langle\chi_h\rangle_j\le b_h p_s,\quad
  \langle\chi_h(e^{\theta Y_j}-1)\rangle_j
         \le b_h p_s(e^{\lambda P_j}-1),
\]
where $1\le b_h\lesssim\eta^{-5}$. Then for $N$ sufficiently large, uniformly in the lists and $t$,
\[
             |E|\ge p_t\left((1+\eta^3/2)W+
                         \sum_h(1+10\epsilon_h)V_h\right).
\]
\end{lemma}
\begin{proof}
Write $Y_{<j},P_{<j}$ for partial sums and use similar notation with $\le j$. Set
\[
   G_j=\exp(\theta Y_{\le j}-\lambda P_{\le j}),\qquad G_0=1.
\]
The coarse-cell average of $G_j$ is at most $G_{j-1}$. Integrating $G_j-1$ successively gives
\[
       \int e^{-\lambda P}(e^{\theta Y}-1)
                 \le\int(1-e^{-\lambda P})\le\lambda\int P.
\]
A localized version needed below is
\[
 B_h=\int_{D_h}e^{-\lambda P_{<j(h)}}(e^{\theta Y_{<j(h)}}-1),
                 \qquad \sum_h B_h\le \lambda\int P .
\]
Indeed at step $j$ freeze the preceding value on the sets $D_h$ with $j(h)=j$ and leave it frozen in later steps. These sets are disjoint and the unmarked part is a union of current coarse cells. The final frozen process $G$ therefore satisfies $\int(G-1)\le0$ and $G\ge e^{-\lambda P}$. On each $D_h$ the integrand defining $B_h$ is $G-e^{-\lambda P_{<j(h)}}$. Thus
\[
 \sum_h B_h\le\int(G-e^{-\lambda P})\le\int(1-e^{-\lambda P})
                  \le\lambda\int P .
\]
All differences integrated here have bounded support.

Fix $h$, write $j=j(h)$ and $s=s_h$. The key localized estimate is
\begin{equation*}
 e^{-\lambda\mu_h}\int\chi_h(e^{\theta Y}-1)
        \le b_h p_s\left(B_h+\lambda\mu_h|D_h|\right).
\end{equation*}
On every fine cell $C$ of stage $j$ inside $D_h$, successive averaging from the finest stage back to $C$ gives
\[
 \av_C\exp\{\theta(Y-Y_{\le j})-\lambda(P-P_{\le j})\}\le1 .
\]
Since $P\le\mu_h$ there, the average of $e^{\theta(Y-Y_{\le j})}$ is at most $e^{\lambda(\mu_h-P_{\le j})}$. Now $\chi_h$ is constant on $C$. On the coarse cell containing $C$ write $r=P_{<j}$, $p=P_j$, $A=\langle\chi_h\rangle_j$ and $T=\langle\chi_h(e^{\theta Y_j}-1)\rangle_j$. Averaging first on fine cells, then on the coarse cell, bounds the mean of the localized integrand on the left by
\[
 \begin{aligned}
 & e^{\theta Y_{<j}-\lambda(r+p)}(A+T)-e^{-\lambda\mu_h}A\\
 &\quad\le b_hp_s\left[
     (e^{\theta Y_{<j}}-1)e^{-\lambda r}
                   +e^{-\lambda r}-e^{-\lambda\mu_h}\right].
 \end{aligned}
\]
Indeed the coefficient of $A$ is nonnegative because $r+p\le\mu_h$, so the two current-stage upper estimates may be substituted directly. Integrate over $D_h$ and use $e^{-\lambda r}-e^{-\lambda\mu_h}\le\lambda\mu_h$ to obtain the claim.

To allow for the local density, put $d_h=\lambda\mu_h/\theta$ when $v_s\ge1/2$, and $d_h=0$ otherwise. Replace $F_h$ by $a_h F_h$, $a_h=1-d_h/v_s$. Since $d_h\le\eta^{10}$, the coefficients lie in $[0,1]$. The total loss in the \emph{asserted lower bounds} for their integrals is $O(p_t\eta^{15}W)$ by the hypothesis on $\sum\mu_hV_h$.

Let $R_*$ be $R$ times the multiplicity bound. Since the $D_h$ meet no other high cube, convexity of the positive part and the bound on $F_h$ give
\[
 (Z+\textstyle\sum_h a_hF_h-1)_+
 \le (Y+R_*-1)_+
      +\sum_h\chi_h\big[(v_s-1)_+
                +(Y-(1-v_s)_+-d_h)_+\big],
\]
where $s=s_h$ in the sum. At the high endpoint this uses
\[
 (Y+v_s-d_h-1)_+\le(v_s-1)_+
                       +(Y-(1-v_s)_+-d_h)_+ ,
\]
which is equality for $v_s\le1$ and follows by subadditivity otherwise. For $y,c\ge0$,
$(y-c)_+\le\theta^{-1}e^{-\theta c}(e^{\theta y}-1)$.
The integral of the first term is thus at most
\[
  \theta^{-1}e^{-\theta(1-R_*)+\lambda\eta^{-5}}\lambda\int P
      =o(\eta^3 p_t W)
\]
uniformly as $N$ increases. Here $R_*=o(\eta)$ and $\lambda\eta^{-5}\le\theta\eta^{10}$. The constant high terms cost at most $\sum_h(1+\epsilon_h)\alpha_t p_t V_h$ by the tangent bound. For the remaining terms the localized estimate gives a total at most
\[
 \frac{1}{\theta}\sum_h
   b_h p_s e^{-\theta(1-v_s)_+-\theta d_h+\lambda\mu_h}
                      (B_h+\lambda\mu_h|D_h|)
      \lesssim p_t\eta^{-5}\frac\lambda\theta W.
\]
Indeed for $v_s\ge1/2$ the compensation cancels exactly. For $v_s<1/2$ use $\lambda\mu_h\le\theta\eta^{10}\le\eta x/4$. In either case the factor $p_s$ times the exponential is at most $e^2p_t$.

Finally use $|E|\ge\int_E F-\int(F-1)_+$ with $F=Z+\sum_h a_h F_h$. For each packet the coefficient in units of $p_t V_h$ before the total attenuation loss is at least
\[
     (1+20\epsilon_h)(1+\alpha_t)-(1+\epsilon_h)\alpha_t
                 =1+20\epsilon_h+19\epsilon_h\alpha_t .
\]
For explicit bounds write $\int P\le C_P W$, $\sum_h\mu_h V_h\le C_DW$, $b_h\le C_b\eta^{-5}$ and $\nu=\lambda/\theta$. The ordinary excess, the reduction in the guaranteed integrals and the mixed excess together cost at most
\[
 p_t W\,\nu\big[C_P+5C_D+e^2 C_b(C_P+C_D)\eta^{-5}\big].
\]
Here $e^{-\theta(1-R_*)+\lambda\eta^{-5}}\le p_t$ for large $N$, and $1/v_s\le2$ whenever attenuation is used. This cost is at most $\eta^3p_tW/2$. It vanishes for $W=0$ and consumes no part of the margins $\epsilon_h$, which may tend to zero independently. This proves the assertion.
\end{proof}

\subsection{The stages and the lower bound}

Keep the main stages, marked stages, ordinary cubes, membership rules, and copying procedure of Appendix~\ref{bands}, including \eqref{bandgap}. Replace its auxiliary stages by the ones described here, common to all bases. As before, each occurrence $j$ has physical side $u$, upper grid length $H_j\le u/100$, mesh $\Delta=u/m\le H_j$ and fine length $h_j=\Delta/L_{\rm sub}$. The last three lengths are powers of two, $m$ is integral, $L_{\rm sub}$ is a power of two, and the intervals $[h_j,H_j]$ are disjoint. All coordinates use the same dyadic grid. At a main occurrence impose \eqref{bandlocal} for the \emph{full} symbols through order $B^{12}$ and take $L_{\rm sub}\ge B^{20}$. Here the test requests the ordinary label or the entire column and leaf symbol of Appendix~\ref{sharptranslation}, with its probability there. Summing over compatible symbols recovers tests for ordinary labels and for membership in any indicated type. We retain the separate global tests of Appendix~\ref{optimaltrans}.

\smallskip\noindent\emph{A shared set and private labels.}
For each rational $s>1$ take a sequence $\epsilon\downarrow0$ with $0<\epsilon<\min(10^{-5},q_s^2)$. For each pair use all positive dyadic rational sides $u$ as fresh entries in the countable enumeration. Put
\[
 n=\left\lfloor\frac{(1-p_s)L_s}{1+100\epsilon}\right\rfloor,\qquad
 \zeta_s=\eta_s^4,\quad \sigma=\frac{\epsilon q_s}{100d},\quad
 K_s=\left\lceil(1+x_s+L_s)^{12}\right\rceil .
\]
Here $n\asymp L_s$. Take $L_{\rm sub}\ge K_s$ so large that
$2dn/L_{\rm sub}\le\epsilon p_s/100$. Require $(1+20/m)^d\le1+\epsilon$ and $1/m<\sigma/10$.

In unit coordinates use the $m^d$ open grid cells in $(0,1)^d$. Each cell carries exactly one symbol, either the common symbol $*$ or one private label $l\in\{1,\ldots,n\}$. Write $C$ for the union of the common cells, $U_l$ for the private cells of label $l$ and $R_l=C\cup U_l$. The common cells lie within the concentric cube of volume $\zeta_s$. Require
\begin{equation*}\tag{1.d}\label{privatesizes}
 |C|=(1\pm\epsilon/10)p_s,\qquad
 |U_l|=(1\pm\epsilon/10)(1-p_s)/n .
\end{equation*}
The notation $1\pm a$ specifies the closed interval between these two bounds. Consequently
\[
 |U_l|\ge(1+90\epsilon)q_s,\qquad
 |R_l|\le q_s\big(1+1/s+O(\epsilon+q_s)\big).
\]
At this occurrence use all translates of $uS$, where $S$ is any finite union of open boxes with
\begin{equation*}\tag{1.e}\label{subsets21}
                    S\subseteq R_l,\qquad |S|>(1+50\epsilon)q_s .
\end{equation*}
This includes $R_l$ itself. The possibility of choosing a precise volume inside a parent avoids a rounding error from the integer $n$.

\smallskip\noindent\emph{Finite grid tests.}
In \eqref{bandlocal} replace the interval by a box of $M^d$ consecutive indices, $M=H_j/\Delta$, and take integer vector offsets. Require the comparison through order $K_s$, with constant two and upper weights
\[
                      \pi_l=1/n,\qquad \pi_*=2p_s/\zeta_s .
\]
Also require for each private label two cells of that label at every displacement $k(1,\ldots,1)$ with $(1-3\sigma)m\le k\le(1-\sigma/2)m$.

Here is a simultaneous realization. Let $\zeta'$ be the volume of cells wholly in the central cube, so $\zeta'\ge\zeta_s/2$ for large $m$. On each of these cells give the common symbol weight $p_s/\zeta'$ and split the remaining weight equally among the private labels. Elsewhere divide the unit weight equally among the private labels. Use the product of these finite weights. The averages of the volumes are the central values in \eqref{privatesizes}. For distinct sites the product of the displayed upper weights bounds the tuple average. In a local test a single replacement changes the normalized count by at most $K_s/M^d$. The minimum positive product for fixed parameters is independent of $m$. The deviation estimate in Appendix~\ref{bands}, with $m^d$ coordinates, therefore beats the polynomial number of tests. For a fixed displacement there are at least $(\sigma m/2)^d$ candidate pairs, exterior to the central cube. The mean count for a specified label is at least $(\sigma m/2)^d/n^2$ and a change affects at most two pairs. The same argument proves simultaneous availability of the displacement and volume tests. The main-stage strengthening follows from the one-dimensional version, with its order fixed before choosing $m$. Thus every occurrence can be placed by the recursion of Appendix~\ref{bands}.

\smallskip\noindent\emph{Lower bound at a prescribed $r>0$.}
Fix $1<s<t$ with $s$ rational. At each sufficiently small $\epsilon$ choose a prescribed side $u$ so that
$z=r/(\sqrt d\,u)\in(1-2\sigma,1-\sigma)$. For each label choose two interior points $a,b$ of its private cells with $b-a=z(1,\ldots,1)$. Indeed the nearest integer to $mz$ is an allowed displacement, and the difference of the open cells contains the desired vector. The open box $\prod_\nu(a_\nu,b_\nu)$ contains the entire middle cube $(2\sigma,1-2\sigma)^d$, including $C$. The crop of $R_l$ by this box loses at most $4d\sigma$ in volume.

For each point of the middle cube off grid faces, use its private label, or any label for a common cell. In the cropped parent take a subset of volume $(1+60\epsilon)q_s$ containing that point and $C$, with $a,b$ in its closure. Indeed $|C|<(1+60\epsilon)q_s$, and the cropped parent has more than the required volume. First reserve $C$ and sufficiently small open neighborhoods of the three points intersected with the crop. Add the portion of the cropped parent to the left of a moving coordinate hyperplane. Volume varies continuously up to the full cropped volume, and the union is a finite union of open boxes. Its diameter is exactly $\sqrt d\,z$.

Testing on $uC$ gives strict activity after scaling, since $t(1-\epsilon/10)>s(1+60\epsilon)$ for sufficiently small $\epsilon$. It follows that
\[
 \Phi_{\B_0,\{r\}}(t)\ge
      \frac{(1-4\sigma)^d}{(1+\epsilon/10)p_s}.
\]
First let $\epsilon\downarrow0$ at fixed $s$, then take rational $s\uparrow t$. This proves the lower bound $1/p_t$ at every single diameter.

\subsection{The contribution of the main stages}

We give the estimate for the modified main stages of Appendix~\ref{optimaltrans}, including the variants \eqref{bandvariants}. The weights in the next lemma need not exhaust the union of the parents.

\begin{lemma}[Charge for a main stage]\label{lem:maincharge}
Use $x=N+\log t$, $\eta=(\log\log x)^{-1/100}$, $\theta=(1+\eta)x$, $\lambda=\theta\eta^{20}$, $L_t\ge 2^d(1+100\eta)x/\log x$ and $p_t=1/(tL_t)$. Normalize the physical side of stage $j$ to one. All lengths in the proof are divided by that side. Its horizontal mesh is $\Delta=1/m$ and its normalized fine length is $h_j=\Delta/L_{\rm sub}$ with $L_{\rm sub}\ge B^{20}$. Use the comparison \eqref{bandlocal} for full symbols through order $B^{12}$ on the coarse grid of side $H_j$, with uniform comparison constant.

After normalization the grid is aligned since $1/\Delta$, $H_j/\Delta$ and $\Delta/h_j$ are integral. Let the finitely many active members, at threshold $1/t$ on $E$, be full parents $y_i+R_{v_i}$ or their translated variants. Write $r_v=|R_v|$. Let $w_i$ be the volumes of disjoint assigned pieces contained in the corresponding full parents. Suppose $P_j$ is constant on each coarse cube, dominates the sum of the $w_i$ for origins within maximum-norm distance five of that cube, and satisfies $P_j\lesssim_d\eta^{-5}$. For sufficiently large $N$ there is a nonnegative charge $Z_j$ majorized by a nonnegative function $Y_j$ constant on fine cubes such that
\[
  \int_E Z_j\ge(1+\eta^3)p_t\sum_i w_i,\qquad
               \av_Q e^{\theta Y_j}\le e^{\lambda P_j(Q)}
\]
for every coarse cube $Q$. One can take both functions bounded and of bounded support for every finite list.
\end{lemma}

\begin{proof}
For $B<\sqrt x$, use on each full parent the constant charge
$(1+\eta^3)w_i/((1-1/D)L_t r_{v_i})$, adding the contributions. Activity and the lower volume bound in \eqref{bandvariants} give the integral estimate. Since $r_v\gtrsim 1/B$, taking the supremum on each fine cube gives $Y_j\lesssim_d (B/L_t)P_j$. This suffices because $\sqrt x/L_t=o(\eta^{20})$.

Suppose $B\ge\sqrt x$. From the definitions in Appendices~\ref{sharptranslation} and~\ref{optimaltrans}, $B=D4^D W_J$ with $J=2^D$, $\log B\asymp D2^D$ and $\log(e+B^2)\le6\log X_1$. In particular $D\gtrsim\log\log x$, $D^{-1}=o(\eta^4)$ and $\eta^5\sqrt D\to\infty$ uniformly in this range. Write $P_v$ for the ordinary part of the normalized parent, and put
\[
 a=\frac{1+\eta^3}{(1-2\eta^4)L_t}.
\]
On members for which the ordinary integral exceeds $(1-2\eta^4)r_{v_i}/t$, use the charge $a(w_i/r_{v_i})\ind_{y_i+P_{v_i}}$. Its sum $Z^{\rm ord}$ gives the desired integral lower bound on this sublist. On the remaining members the rare integral of the full parent exceeds $\eta^4r_{v_i}/t$.

\smallskip\noindent\emph{The ordinary upper function.}
Majorize the sum as in Lemma~\ref{bandordinary}, now also allowing all transverse origins whose translated transverse cubes meet the current fine transverse cell. Call the result $Y^{\rm ord}$. On a fixed fine transverse cell and a fixed horizontal phase bin, at one integer offset only one ordinary label contributes in the full-symbol model. The origins contributing to that label span at most $(1+1/L_{\rm sub})\Delta$ horizontally and $1+h_j$ in each transverse direction. Disjointness of the assigned pieces and the swept volume of this full parent bound the contribution by $aA$, where
\[
 A=(2+1/L_{\rm sub})(2+h_j)^{d-1}=2^d(1+O_d(B^{-20})).
\]
The sum of model means is at most $C_d aP_j(Q)$ since an origin has at most two possible offsets in one bin, and the ordinary symbol weight is $O(r_v)$. Omit locally all origins farther than five from $Q$, as they have zero actual contribution even after rounding. Set $\theta_o=(1+\eta)\theta$. For large $N$,
\[
             \theta_o a A\le(1-50\eta)\log x.
\]
The chord inequality on $[0,aA]$ and multiplication over the model offsets therefore bound the model mean of $\exp(\theta_o Y^{\rm ord})$ by
$\exp(C_d x^{1-50\eta}P_j(Q))$.

\smallskip\noindent\emph{Weighted selection on the rare parts.}
In this paragraph $J=2^D$ is the number of columns at depth $D$. Let $j_*$ be the last column with $X_{j_*}\le 2x$. Ignore later columns. Their total volume in any one parent divided by $r_v$ is at most
\[
 C D J\sum_{X_l>2x} W_l e^{-X_l}
       \le C D J e^{-x}\sum_l W_l e^{-X_l/2}
       =o(\eta^4/t).
\]
Here $x\le B^2$ implies $X_1\ge x^{1/6}$, and $D J\sum_l W_l e^{-X_l/2}\le e^{-X_1/3}$ for large $D$. If there is no such $j_*$ there are no remaining rare members. Group the origins in integer unit cubes. Within one such block translate its lower vertex to zero. Round each first-coordinate origin to one of its two neighboring lattice shifts, and replace the transverse factor by $(0,2)^{d-1}$. As in Lemma~\ref{block17}, the two horizontal choices cover the original cells with their types preserved. One choice thus gives an integral on the remaining rare cells at least $c_0\eta^4 b_v/t$, where $b_v=b_i$ for a label at level $i$, and $c_0>0$ is uniform.

For an integer offset $a'$ and label $v$ merge the weights of all copies giving this pair by setting
\[
      \gamma_{a'v}=b_v^{-1}\sum_{i:\,(a',v)}w_i,\qquad
      P_{\rm block}=\sum_{a',v}b_v\gamma_{a'v}.
\]
We have $\gamma_{a'v}\le C_d$. The original assigned pieces are disjoint and lie in a one-mesh horizontal enlargement of the rounded full label times the transverse double cube. Its volume is at most $3\cdot 2^{d-1}r_v\lesssim_d b_v$, by enlarging each horizontal cell separately. This bound permits the following fractional version of the selection, even if arbitrarily many pairs have very small weights.

For each $0<z<C_d$ select among the pairs with $\gamma_{a'v}>z$, independently at each offset. Call an offset sparse at level $z$ if at each tree level $i$ at most $M_i/J^8$ of its labels satisfy $\gamma_{a'v}>z$. At such an offset apply Lemma~\ref{prune17} in all columns. At each nonsparse offset apply it in column $j_*$ alone. The decisions can be kept constant between consecutive values of the finitely many weights. Integrating the retained indicators in $z$ gives weights $\widetilde\gamma_{a'v}\le\gamma_{a'v}$ with
$\sum b_v\widetilde\gamma_{a'v}\ge3P_{\rm block}/4$.
Use these weights on the rounded rare cells through column $j_*$, times the transverse double cube, and multiply by
\[
                       b=\frac{C'_d}{\eta^4 L_t}.
\]
For a given pair the same rounded integral lower bound holds irrespective of how many origins were merged. Thus the integral of the resulting charge $Z^{\rm rare}$ on $E$ from this block is at least
\[
 \frac{c_0\eta^4 b}{t}\sum_{a',v} b_v\widetilde\gamma_{a'v}
        \ge \frac{3c_0 C'_d}{4}p_t P_{\rm block}.
\]
Take $C'_d\ge 8/(3c_0)$ and sum over blocks.

Separate off the contributions from columns $l<j_*$ at offsets nonsparse at the integration level $z$. Their count before multiplication by $b$ is bounded pointwise within the block by
\[
       D^2 J^8 W_{j_*-1}P_{\rm block},
\]
interpreted as zero when $j_*=1$. Indeed at level $z$ a nonsparse offset costs at least $1/(D J^8)$ in label weight and a site carries at most $D W_{j_*-1}$ earlier labels. More explicitly, if $N(z)$ counts the nonsparse offsets in this block and $A_{a'}(z)=\{v:\gamma_{a'v}>z\}$, then
\[
 \int_0^{C_d}N(z)\,dz
 \le DJ^8\int_0^{C_d}\sum_{a'}\sum_{v\in A_{a'}(z)}b_v\,dz
 =DJ^8P_{\rm block}.
\]
Multiplication by $DW_{j_*-1}$ gives the bound. Since
$W_{j_*-1}\lesssim J^{-32} x/(\sqrt D\log x)$ whenever $j_*\ge2$, the resulting deterministic charge is at most
\[
           O_d(\eta^{-4}D^{3/2}J^{-24})P_{\rm block}
                         =o(\eta^{21})P_{\rm block}.
\]
Only blocks whose double cubes meet $Q$ are relevant on $Q$, and their total $P_{\rm block}$ is at most $P_j(Q)$.

For the remaining count let $U_{a'}$ denote its value at an offset in the full-symbol model, without the factor $b$. It vanishes on ordinary symbols. On type $l$ it is at most $34C_d W_l$ by the path bounds and integration over $z$. Also it is at most $B P_{a'}$, where $P_{a'}=\sum_v b_v\gamma_{a'v}$, since $b_v\ge1/B$. Set $\theta_r=(1+1/\eta)\theta$. Uniformly in $l$,
\[
  34C_d\theta_r b W_l
       \lesssim_d \frac{\log x}{\eta^5\sqrt D\log X_l} X_l
       \le X_l/2
\]
for large $N$. The model mean of $e^{\theta_r b U_{a'}}-1$ is therefore at most
\[
        \theta_r b B P_{a'}\sum_l e^{-X_l/2}\le P_{a'} .
\]
Indeed $e^y-1\le y e^y$, the linear factor uses $U_{a'}\le BP_{a'}$ and the exponential uses the path bound on each type. This retains the actual weight at the site, even when it is arbitrarily small. At each point of a fine transverse cell, contributions from different blocks reading the same absolute horizontal offset must be combined before taking the model mean. For a block with lower vertex $k\in\mathbb Z^d$, this absolute offset is $mk_1+a'$ with $0\le a'\le m$. A fixed value allows at most two $k_1$, and at most $2^{d-1}$ transverse double cubes contain the point off boundaries. Thus the combined bounds are $34\cdot2^d C_d W_l$ on type $l$ and $B$ times the sum of the corresponding $P_{a'}$. The tilt inequality still holds with the factor $2^d$ for large $N$, because $\log x/\log X_l\le6$ and $\eta^5\sqrt D\to\infty$. In fact $B\le X_1^3$ and $\sum_l e^{-X_l/2}\le J e^{-X_1/2}$, so the bound by the sum of the corresponding $P_{a'}$ still has coefficient at most one. Products over the distinct absolute offsets bound the model exponential mean by $\exp(P_j(Q))$. The rounded count is constant on fine cubes off boundaries, since the normalized unit lattice and the horizontal mesh are aligned with the fine grid. Adding the deterministic bound for the separated contributions on each relevant coarse cube gives a fine majorant $Y^{\rm rare}$.

\smallskip\noindent\emph{Passage to the grid.}
The preceding exponential comparisons require only the stated finite-order tests. Indeed the actual ordinary and rare sums on $Q$ before the deterministic enlargement are bounded by $C_d(a+b) B P_j(Q)$, using $r_v\gtrsim B^{-1}$ and $b_v\ge B^{-1}$. Their exponential arguments at $\theta_o,\theta_r$ are at most $C_d B\eta^{-10}\log x=o(B^{12})$. For $0\le z\le B^{12}/4$, the series for $e^z-1$ is bounded by twice its truncation through order $B^{12}$. At fixed fine transverse cell and phase bin apply the local comparison to each nonconstant monomial of that truncation. Each factor is a nonnegative function of a single symbol and can be expanded in symbol indicators. Equal offsets read the same symbol. The uniform comparison factor, including the factor two, affects only the nonconstant terms. Use $1+C(e^z-1)\le e^{Cz}$ for $C\ge1$ and average the bins and transverse cells. Incorporating the deterministic enlargement for rare contributions, this gives
\[
 \av_Q e^{\theta_o Y^{\rm ord}}\le e^{C_d x^{1-50\eta} P_j(Q)},\qquad
 \av_Q e^{\theta_r Y^{\rm rare}}
             \le \exp\big((C_d+o(\theta_r\eta^{21}))P_j(Q)\big).
\]
Both exponents have coefficients $o(\theta\eta^{20})$. Apply H\"older with the conjugate exponents $1+\eta$ and $1+1/\eta$ to obtain the required estimate for $Y_j=Y^{\rm ord}+Y^{\rm rare}$ and $Z_j=Z^{\rm ord}+Z^{\rm rare}$. Boundary values can be set to zero in the charge without changing its integral. Scaling back replaces each assigned weight in the local envelope by the weight divided by $u^d$ and preserves the estimates.
\end{proof}

\subsection{Separating groups with almost full coverage}\label{highgroups}

Fix $t>1$, $0<|E|<\infty$ and a finite list of members of $\B_-$ active on $E$ at $1/t$, with union $U$. Fix one representation per member. Write $Q_i=y_i+(0,u_i)^d$ for the enclosing cube. For this selection, cube boundaries can be included. Use maximum-norm distances.

Consider groups taken from a single auxiliary occurrence satisfying \eqref{scalerange}, whose origins span at most $2\Delta$ in each coordinate. Process these occurrences in decreasing order of $u$. At each occurrence select such a group whenever the union of its actual members outside the cubes already selected has volume at least $(1-20\eta)u^d$. Continue until no such group remains. Each selected group, called a high packet $h$, gives the cube
\[
              Q_h=y+[-10\Delta,u+10\Delta]^d,\qquad V_h=|Q_h|,
\]
where $y$ is one origin in the group. The cube covers its group and $V_h\le(1+\epsilon_h)u^d$, where $\epsilon_h$ is the parameter of the occurrence. The procedure terminates for finite lists. Write $s_h$ for its scale parameter.

If $k$ is selected later than $h$, then $|Q_k\cap Q_h|\le(20\eta+\epsilon_k)u_k^d$, where $u_k$ denotes the group's physical side. In range, $\epsilon_k\le q_{s_k}^2=o(\eta)$. If the central half of either cube met the other, the intersection would have volume at least $(u_k/4)^d$, by considering each coordinate separately. Hence neither central half meets the other cube. The multiplicity of the cubes is at most $2^d$. Indeed from a common point two centers in the same orthant would give intersection at least $2^{-d}$ times the smaller volume. For each $h$ take $D_h$ to be the union of the coarse $H_j$-cells meeting the concentric quarter of $Q_h$. It lies in the central half and contains every translated common set from its group, since $\zeta_s^{1/d}=o(1)$ and $\Delta/u$ is small.

At one label the sweep of the full parent by all the origins of the group has volume at most $3^d u^d |R_l|$, by sweeping each grid cell. Since $|R_l|\le3q_s$ and $1-20\eta\ge1/2$, at least $L_s/(2\cdot3^{d+1})$ distinct labels occur. Take one active representative per distinct label, say $n_h$ in all, and let
\[
 F_h=\frac{v_s}{n_h}\sum_{i\ {\rm representative}}
                       \ind_{y_i+uR_{l_i}},\qquad s=s_h .
\]
Using \eqref{subsets21} and the bound for $V_h$ gives
\[
 \int_E F_h\ge v_s(1+50\epsilon_h)q_s u^d/t
               \ge(1+20\epsilon_h)(1+\alpha_t)p_t V_h .
\]

\smallskip\noindent\emph{The remaining weight.}
Assign $U\setminus\bigcup_h Q_h$ disjointly to its first covering members. Write $W_0$ for its volume, $w_i$ for the assigned volumes and $\beta_i=w_i/u_i^d$. Ignore zero weights. At any in-range auxiliary occurrence the sum of $\beta_i$ over origins spanning at most $2\Delta$ per coordinate is at most $1-20\eta$, by exhaustion at that occurrence. Also any such remaining origin is more than $8\Delta$ from the reference origin of each high packet at the same occurrence, hence more than $6\Delta$ from each of its representatives.

Prune in decreasing order of side as in Lemma~\ref{bandordinary}, now using $20Q_i$ and threshold $T=\eta^{-5}/2$. Here $cQ$ denotes concentric dilation. If $20Q_i$ meets an earlier $20Q_k$, then $Q_i\subset 50Q_k$. Integration gives discarded weight at most $50^d W_0/T$. For the retained sum $W$,
\begin{equation*}\tag{1.f}\label{retained21}
  W_0\le (1+\eta^3/2) W,\qquad
             \sum_{\rm retained}\beta_i\ind_{20Q_i}\le T+1 .
\end{equation*}
All subsequent low sums use just these retained assignments. On a coarse cube of stage $j$, let $P_j$ be the sum of $\beta_i$ of that occurrence with origins within distance $5u_i$ of the cube. Assign ordinary cubes to one additional last stage with a dyadic coarse length below all preceding fine lengths and all their own sides. Take its fine length half as large. Use the same definition of $P_j$ with each cube's own side. The support of each summand lies in $20Q_i$. Thus
\[
       P=\sum P_j\le\eta^{-5},\qquad \int P\le20^d W.
\]
Furthermore, if the support of a summand meets $D_h$, its origin is within $6u_i$ of $D_h$, and some assigned point is outside $Q_h$. The assigned point is within $u_i$ of that origin. Hence $u_h/4\le7u_i$ and $Q_h\subset80Q_i$ by the side bound $u_h+20\Delta\le(1+\epsilon_h)u_h$. By bounded multiplicity, for each $i$ the sum of the volumes of these $Q_h$ is $O_d(u_i^d)$. Multiplying by $\beta_i$ gives
\[
          \sum_h V_h\esssup_{D_h}P\le 2^d80^d W .
\]

For the additional ordinary cube stage put $Z_j=(1+\eta^3)q_t\sum_i\beta_i\ind_{Q_i}$ and $Y_j=(1+\eta^3)q_t P_j$. Then $Z_j\le Y_j$, $\int_E Z_j\ge (1+\eta^3)p_t\sum_i w_i$ and $\theta Y_j\le\lambda P_j$. Lemma~\ref{lem:maincharge} supplies the same integral and exponential estimates for the main occurrences, with the original assignments scaled as there.

\subsection{The auxiliary estimates and their interaction}

Take the retained assignments of one auxiliary occurrence $j$ at parameter $s$. Set
\[
 c_s=(1+2\eta^3)L_s/L_t,\qquad
 Z_j=c_s\sum_i\beta_i\ind_{y_i+uA_i},
\]
where $A_i=R_{l_i}$ except that $A_i=U_{l_i}$ for late $s$. For late $s$ the loss per member is at most $2p_s u^d$ before weighting, and $2p_s/(q_s/t)=2t/s\le2e^{-x}$. Thus in all cases
$\int_E Z_j\ge(1+\eta^3)p_t\sum_i w_i$ by \eqref{subsets21}. For early $s$ use $Y_j=c_sP_j$ since $c_s=o(\eta^{20})$.

For the other occurrences write a spatial point as $\Delta(z+y)$, $z\in\mathbb Z^d$, $y\in(0,1)^d$, ignoring faces. Subdivide this phase cube into bins of side $1/L_{\rm sub}$. On a coarse cube $Q$, use only the origins counted by $P_j(Q)$. For each such $i$ sum, with weight $c_s\beta_i$, the indicator of the required symbol set at $z-a$ over every possible vector
\[
                   a=\lceil y_i/\Delta-y\rceil
\]
in the current bin, with componentwise rounding. There are at most $2^d$ such vectors per origin. The resulting sum $Y_j$ dominates $Z_j$ and is constant on fine cells. Use zero extension as in \eqref{bandlocal}.

For one fixed bin, write $Y_j$ as the sum of the readings $f_a$ at distinct offsets. At a private symbol $l$ the value at any one offset is at most
\[
 A=c_s(2+1/L_{\rm sub})^d\max_l |R_l|.
\]
Indeed the contributing origins span at most $(1+1/L_{\rm sub})\Delta$ per coordinate, and disjoint assignments fit in the corresponding sweep. For large $N$,
\begin{equation*}\tag{1.g}\label{privatetilt}
                   \theta A\le (1-50\eta)\log x .
\end{equation*}
To check uniformity, $x_s\ge x/(\log x)^3$ gives $q_s+1/L_{\rm sub}=o(\eta^2)$. If $s\ge\eta^{-2}$ use the upper bound following \eqref{privatesizes} and
$2^d\theta/L_t\le(1+\eta)\log x/(1+100\eta)$. Otherwise $x/(\log x)^3\le x_s<N+2\log(1/\eta)$. Since $\log(1/\eta)=o(x/(\log x)^3)$, this gives $x/(\log x)^3\le2N$ and hence $x\le N^2$ for large $N$. Thus $\theta A\lesssim_d N^2 e^{-N}$ by $L_t\ge e^N$.

At the common symbol in the in-range case the entire reading is at most $c_s(1-20\eta)$ by the group bound in Section~\ref{highgroups}. Hence
\begin{equation*}\tag{1.h}\label{commontilt}
             \theta f_a(*)\le(1-10\eta)x_s
\end{equation*}
by the relative estimate following \eqref{scalerange}. For late $s$ this reading is zero.

\smallskip\noindent\emph{Local comparison with positive coefficients.}
For each reading put
\[
        D_a=\sum_{\omega}\pi_\omega
                   (\exp(\theta f_a(\omega))-1).
\]
The sum of the private first moments is at most $2^d c_s P_j/n\lesssim_d P_j/L_t$ and the common first moments sum to at most $2^d c_s\pi_*P_j$. Using $e^z-1\le ze^z$ and \eqref{privatetilt}--\eqref{commontilt} gives
\[
 \sum_a D_a\lesssim_d
 \left(\frac{\theta x^{1-50\eta}}{L_t}
       +\frac{\theta c_s}{\zeta_s}e^{-10\eta x_s}\right)P_j
                      =o(\lambda)P_j ,
\]
where the second term is omitted for late parameters. Indeed $p_s\le e^{-x_s}$, and $\eta\log x$ dominates $\log\log x$.

Here the upper weights need not add to one. To justify the product estimate, expand each nonconstant monomial of the exponential series using a single symbol at each distinct offset. Incompatible requests vanish. Summing the resulting upper products over the full nonconstant series gives precisely
$\prod_a(1+D_a)-1$. The comparison is needed only through order $K_s$. In fact $x\le C x_s(\log x_s)^4$ in the present cases, by monotonicity of $x/(\log x)^3$ for large $x$. Thus
\[
 \theta Y_j\le 2^d\theta c_s P_j
        \lesssim_d x L_s\eta^{-5}=o(K_s).
\]
For $0\le z\le K_s/4$, $e^z-1$ is bounded by twice its truncation through order $K_s-1$, by a geometric tail estimate. Averaging over the coarse cube with the bin fixed amounts to averaging over $M^d$ indices. Applying the comparison to this truncation gives, uniformly in the bin,
\begin{equation*}\tag{1.i}\label{binexp}
 \av_{z}(e^{\theta Y_j}-1)\le
          4\left(\prod_a(1+D_a)-1\right)\le e^{\lambda P_j}-1 .
\end{equation*}
With one additional common-symbol indicator at an offset distinct from all the low readings, the same bound holds for the product of that indicator with the exponential excess, with an extra factor $\pi_*$ on the right. This uses the one reserved order. A single such indicator has average at most $2\pi_*$.

\smallskip\noindent\emph{Controlling a split common set.}
For each packet $h$ at this occurrence call a phase bin bad if any of its $n_h$ representatives changes its rounded offset in the interior of the bin. Their total phase fraction is at most $2dn_h/L_{\rm sub}\le\epsilon_h p_s/100$. In a good bin, group the representatives by offset and let $A_a$ denote their fractions. There are at most $4^d$ offsets by the $2\Delta$ span. Set
\[
 m_a=\min(A_a,1/n_h),\quad m_0=\sum_a m_a\lesssim_d L_s^{-1},
 \qquad
 \chi_h=\sum_a\frac{A_a-m_a}{1-m_0}\ind_{\{*\}}(z-a)
\]
on good bins inside $D_h$. On bad bins in $D_h$ put $\chi_h=1$, and outside $D_h$ put it equal to zero. This function is constant on the fine grid and takes values in $[0,1]$.

At a private site at most one representative in the group can contribute because their labels are distinct. A common site contributes $A_a$. Consequently on good bins
\[
                  F_h/v_s\le m_0+(1-m_0)\chi_h .
\]
Outside $D_h$ there is no actual common contribution, and even in a bad bin the actual offsets number at most $4^d$ at each point. Inside $D_h$ on bad bins use $F_h\le v_s$. Thus $F_h\le R(1-\chi_h)+v_s\chi_h$ on $Q_h$ with $R=C_d/L_t$. The subtraction of $m_a$ is important because the error tolerated in the mass of $\chi_h$ tends to zero at fixed $s$.

In each good bin the coefficients defining $\chi_h$ sum to one and are independent of the index $z$. Each fixed offset over all space gives exactly $u^d|C|$ times the phase fraction of that bin. Including the bad bins therefore gives
\[
       \int\chi_h\le (1+\epsilon_h/10)p_s u^d
                 +(\epsilon_h p_s/100)|D_h|
                    \le(1+\epsilon_h)p_s V_h .
\]
The separation by $6\Delta$ makes each of the packet offsets distinct from every low reading at the same occurrence. Hence the extra-indicator version of \eqref{binexp} applies on good bins. On bad bins use \eqref{binexp} itself and their phase fraction. Because $D_h$ consists of entire coarse cells, averaging over bins gives both mixed hypotheses in Lemma~\ref{lem:mixedcharge} with $b_h=5/\zeta_s\lesssim_d\eta^{-5}$. Indeed the two coefficients on good bins are bounded by $2\pi_*$ and $\pi_*$ respectively, and bad bins add at most $\epsilon_h p_s/100$ to each.

\smallskip\noindent\emph{Conclusion of the upper estimate.}
With $Z=\sum_j Z_j$ all hypotheses of Lemma~\ref{lem:mixedcharge} now hold on one common ordered list. In particular the disjoint grid intervals give the required nesting even if physical sizes coincide. Thus by \eqref{retained21},
\[
 |U|\le W_0+\sum_h V_h\le (1+\eta^3/2)W+\sum_h V_h
                                  \le |E|/p_t .
\]
A countable exhaustion of the open superlevel set by finite unions proves the unrestricted upper bound. Together with the single-diameter lower bound and inclusion, this proves \eqref{sameprofile} simultaneously for all nonempty $I$.

\subsection{Differentiation and the other assertions of Theorem~\ref{allheights}}

The upper bound just proved gives density by the approximation argument of Appendix~\ref{dual}, and the native cost is globally comparable to $w$ with constants depending on $N,d$. All the auxiliary regions occur in all three families. For the main occurrences Lemma~\ref{bandrecover} preserves the observing point and diameter, giving \eqref{bandidentity}. The copying rules give recurrence of $\B_0,\B_-$.

For completeness we verify the modular estimate for the new auxiliary regions. If a member at parameter $s$ is active on $f\ge0$ at threshold one, either the private integral of its parent exceeds $q_su^d/2$, or the common integral exceeds $q_su^d/2$. In the latter case the portion where $f\le s/4$ contributes at most $(1+\epsilon/10)q_su^d/4$. On the rest, $L_s\lesssim_{N,d}\ell(f)$ by \eqref{profileformula} and the definition of $\ell$. Thus the average of $w(f)$ on the enclosing cube is bounded below by a positive constant depending only on $N,d$. The ordinary cube inequality sums this case over all stages.

For the private parts use the first conclusion of Lemma~\ref{bandordinary} in all $d$ coordinates. Here are the details of the change. The physical parent volumes lie between $q_su^d$ and $3q_su^d$. Use $B=\lceil L_s\rceil$, so $B^2\le K_s$, with private weights $1/n\lesssim q_s$ summing to one. Prune the disjoint parent assignments as there. On each coarse cube keep origins whose enclosing cubes meet it. Subdivide the phase in all coordinates, so a translate reads at most $2^d$ possible sites in one bin. At any fixed site only one private label contributes. Its assigned volume is at most $(2+1/L_{\rm sub})^d$ times the parent volume by the cell sweep in \eqref{privatetilt}. Thus in \eqref{bandcomp} one may take $A=(5/2)^d$, and the sum of first moments is bounded by a dimensional constant times $P$. The support bound \eqref{bandbudget} holds because $H_j\le u$. Expanding the polynomial on each bin and averaging on the coarse cubes gives \eqref{bandcomp}. Dyadic nesting now works in all coordinates. The bound \eqref{bandmoment} and the pointwise estimate for $B^2<p$ are unchanged. The modular conclusion follows for the ordinary threshold $1/6$ of parent volume. This proves the required bound for all the auxiliary members together.

On the main variants the two estimates of Lemmas~\ref{bandrare} and~\ref{bandordinary} apply exactly as in Appendix~\ref{bands}, using \eqref{bandgap} on the full parents. Ordinary cubes and full marked labels have a linear bound. We obtain
\[
 |\{M_{\B_0}f>1\}|\lesssim_{N,d,D_*}\int w(f)
\]
with the constant independent of marked depth when no full main labels are separately adjoined. The same holds for $\B_+$ below each fixed upper cutoff with a cutoff-dependent constant. Truncation gives the two differentiation conclusions. The fresh unmarked main stages still give the tiled inputs with $w$-cost $O(1)$ and averages $\gtrsim\sqrt D$ from the proof of Theorem~\ref{bandmain}. As in that proof, choose increasing depths so that a summable sequence of multipliers gives averages tending to infinity on shrinking parents. The supremum of the scaled inputs, augmented by the functions on the open covers of omitted faces, yields the everywhere divergent witness for $\B_-$ on the unit cube.

The same inputs have native cost $O_{N,d}(1)$, so the energy lower bound for every $a,\rho>0$ is $c\sqrt D-C_{N,d}/a$ in $\B_-$. Large copies transfer unrestricted energy to $\B_+$, and the positive modular estimates give the small-argument limits as in the proof of Theorem~\ref{bandmain}. Indeed, let $m$ be the minimum average of $h\ge0$ on a finite list with union $U$. If $m\ge\theta>0$, the corresponding modular bound gives $m|U|\lesssim_{\rho,\theta,N,d,D_*}\int_U\Phi(h)$ by applying it to $2h\ind_U/m$. The cutoff is unnecessary for $\B_0$. Thus the finite dual payoff is nonpositive for sufficiently small $a$ in this case, while for $m<\theta$ it is bounded above by $\theta$. Choose $D_*$ after fixing $N$ so that the exceptional set in the marked-label test of Appendix~\ref{bands} has measure less than $v^d/3$ at fresh side $v$. This is possible because the bound for the common variants and auxiliary regions, together with cubes, is uniform in $D_*$. The separation from smaller and larger main occurrences, and the completion and relative puncture arguments, apply unchanged. This proves all assertions of Theorem~\ref{allheights}.\hfill$\square$

\begin{corollary}\label{allheightsK}
For every $K\ge2^d$ the same simultaneous equality holds with common function $btL_{bt}$, $b=K/2^d$, of leading coefficient $K$.
\end{corollary}
\begin{proof}
For $b=1$ use Theorem~\ref{allheights} itself. For $b>1$ apply the diameter-preserving enlargement in Corollary~\ref{bandK} to the bases just constructed. Its exact identity replaces $t$ by $bt$ for every restriction. The modular, energy and multiplicity arguments there apply with this fixed $b$.
\end{proof}

\begin{remark}[Scope of the equality]\label{notautomatic}
The conclusion concerns halo constants. It does not assert that the output for a fixed input is independent of diameter. Nor is equality of the constants across restrictions a consequence of the sharp equivalent and recurrence alone. For example start with the recurrent pair above and fix $t_0>1$. Add to both bases, at all cube sides $2^k$ with $k\in\mathbb Z$, all translates of finite unions of open boxes in the cube having its diameter and more than $1/b$ of its volume, for $b>2t_0L_{t_0}$. These additions have linear cost by cube comparison, preserve both signs and are closed under the dyadic copying factors. In a band avoiding $\sqrt d\,2^{\mathbb Z}$ nothing changes. At side one take an input inside the cube of volume $2/b$. Subsets retaining almost all that input and tiny neighborhoods of any observation point and of opposite corners have average above $1/t_0$. The unrestricted constant is therefore at least $b/2>t_0L_{t_0}$. This also illustrates why a new upper bound is needed.
\end{remark}

\newpage
\section{A finite-height obstruction for the original masks}\label{origjump}

Return to the bases of Theorem~\ref{bandmain}, before the enlargement in Corollary~\ref{bandK}. Keep exactly the single-label auxiliary regions of \eqref{bandspan}, including their full parents. The halos in this section can be computed before the completion and puncture operations of Appendix~\ref{coincidence}, since those operations preserve the restricted indicator operators. Unlike \eqref{sameprofile}, equality between the restricted and unrestricted constants is \emph{false in general} for these bases. The obstruction occurs as $t\downarrow1$. It persists for the natural choice of grids with asymptotically the prescribed frequency.

For an original auxiliary entry $j$ write $B_j$ for its integer parameter and $X_j\subset(0,1)$ for its normalized horizontal mask. In this section the $X_j$ are sets. Put
\[
 \rho=\lim_{m\to\infty}\inf_{B_j\ge m} B_j|X_j|,\qquad
 J_A=\lim_{t\downarrow1}\inf_{r>0}\Phi_{[r,Ar]}(t)\quad(1\le A<\infty).
\]
Copies have unchanged parameters. These limits exist by monotonicity. In particular $J_1$ concerns singletons. The infimum over diameters is taken \emph{before} the limit in height. Write $\Phi$ for the unrestricted common halo.

\begin{theorem}[The original single-label construction]\label{jumpthm}
For every realization in Appendix~\ref{bands}, in every $d\ge1$, one has $1/2\le\rho\le1$ and
\begin{equation*}\tag{2.a}\label{jumpupper}
       1\le J_A\le 2/\rho-1\le3,\qquad
       \Phi(t)\ge\frac{D}{D-1}\,t\quad(t>1)
\end{equation*}
for each main depth $D$. Consequently, if there is a main depth satisfying
\begin{equation*}\tag{2.b}\label{jumpcriterion}
                        \rho>\frac{2(D-1)}{2D-1},
\end{equation*}
then for every $A\ge1$ finite there exist $r>0$ and $\delta>0$ with
\[
   \Phi_I(t)<\Phi(t)
   \quad\big(\varnothing\ne I\subseteq[r,Ar],\quad 1<t<1+\delta\big).
\]
The lower endpoint $r$ may be chosen arbitrarily small or arbitrarily large. In particular this holds when $B_j|X_j|\to1$ uniformly as $B_j\to\infty$, in which case $J_A=1$. Such grids exist within the original construction.
\end{theorem}

The proof first bounds the near-one halo for all auxiliary occurrences above a parameter cutoff together. No lower local product estimate is assumed. We then use the main gaps to remove finitely many auxiliary entries and all their copies from a band.

\subsection{What the upper grid tests force}
We allow comparison weights $q_j\asymp 1/B_j$ in \eqref{bandlocal} for the single winning label. In the theorem take $q_j=1/B_j$. The following proof works also with any such weights for which that upper test holds with a common constant through order $B_j^2$. In this more general formulation replace $\rho$ in the proof by $\lim_{m\to\infty}\inf_{B_j\ge m}|X_j|/q_j$, assumed positive. Suppress $j$ in a single occurrence and use the notation $m_0=u/\Delta$, $M=H/\Delta$, $h=\Delta/L$ and $I(z)$ for the winning indicator extended by zero.

\begin{lemma}[Local density from distinct offsets]\label{localsharp}
Fix a power of two $g\ge1$. For sufficiently large $B$, $M/g$ is integral. On every window of $M/g$ consecutive indices,
\[
                     \av_z I(z)\le(1+o(1))q
                     \quad(B\to\infty),
\]
uniformly over the occurrences. The same bound holds for the full frequency $|X|$.
\end{lemma}
\begin{proof}
There is a winning cell. The order-one test gives $M\ge1/(Cq)$. The difference conditions ensure at least two distinct winning cells. By aligning these at one index in the tested window we get $M\ge1/(Cq^2)$. Since there are at least $m_0/(2B)\ge M/(2B)$ winning cells, we may now align four of them for large $B$. Thus $M\gtrsim B^4$, and there are at least $B^2$ wins. Aligning $B^2$ distinct wins gives $M\ge q^{-B^2}/C$. Indeed for winning indices $w_i$ and a single site $z_*$ in the window use the distinct shifts $a_i=z_*-w_i$. The product at $z_*$ equals one, even with zero extension. In particular $g$ divides the dyadic integer $M$ eventually.

A subwindow of length $M/g$ satisfies the upper test with factor $gC$. At $n$ distinct integer offsets $a_i$ and each integer $1\le p\le B^2$ we have
\begin{equation*}\tag{2.c}\label{distinctmoment}
       \av_z\left(\sum_{i=1}^n I(z-a_i)\right)^p
                         \le gC(nq+p)^p .
\end{equation*}
Indeed a word in the expansion has comparison weight $q$ per distinct index. Extending a word of length $k$ multiplies the sum of its weights by at most $nq+k$, since there are at most $k$ repeated choices. The comparison constant occurs only once.

Take $n=B^5$ consecutive shifts starting at zero and $p=B$. The mean of the normalized sum differs from the mean of $I$ by at most $2gn/M=o(q)$ by shifting the window. By \eqref{distinctmoment} and the power mean inequality it is at most
$(gC)^{1/B}(q+B/n)=(1+o(1))q$. This proves the local assertion. For the full frequency the same smoothing works on the $m_0$ consecutive sites, since covering these by $\lceil m_0/M\rceil$ windows gives the comparison with factor at most $2C$. This proves the lemma.
\end{proof}

\subsection{A one-dimensional estimate uniform in the physical sides}
For $0<a<1$ set $C_{\rm int}(a)=2/a-1$. The uncentered interval halo at density $a$ has measure at most $C_{\rm int}(a)|E|$ on an input set $E$ of finite measure. Indeed each one-sided halo has measure at most $|E|/a$. For the right-sided estimate put $F(x)=\int_0^x(\ind_E-a)$. The open set where $F(x)<\sup_{y\ge x}F(y)$ consists of intervals on which the running supremum is constant, with equal endpoint values of $F$. They are bounded since $F$ tends to the opposite infinities at the two ends of the line. Integrate on each component and reflect for the left-sided estimate. The two one-sided halos both contain almost all of $E$, and an active interval splits at any interior point into two intervals, at least one of which is active.

\begin{lemma}[Auxiliary masks near density one]\label{tailjump}
Let $\mathcal T_m$ consist of the horizontal factors of all auxiliary members with $B_j\ge m$, including all translates, together with all intervals. For each fixed $0<\gamma<\rho/4$, all sufficiently large $m$ and sufficiently small $\delta>0$,
\begin{equation*}\tag{2.d}\label{tailineq}
 \big|\{M_{\mathcal T_m}\ind_E>1-\delta\}\big|
 \le\left[C_{\rm int}(\rho-\gamma)+C_\gamma(\delta+1/m)\right]|E| .
\end{equation*}
One may take $C_\gamma\le C_*\gamma^{-5}$ for $\rho\ge1/2$, with $C_*$ depending only on the uniform comparison constants, and $0<\delta\le\gamma/100$ after increasing the starting cutoff. For smaller positive lower limits the constant may also depend on $\rho$. The starting cutoff may also depend on the enumeration and on the convergence of the tail infima.
\end{lemma}
\begin{proof}
Take a finite active list. On each full horizontal parent $y+uX$ the missing mass is at most $(\delta+4/B)u|X|$, by the crop bound in Appendix~\ref{bands}. Any active member whose enclosing interval $y+(0,u)$ has $E$-density greater than $\rho-\gamma$ is covered by the interval halo just estimated. This also disposes of ordinary intervals for $\delta$ small. Call the remaining entries exceptional.

At each occurrence group the exceptional origins by the integer $\lfloor y/\Delta\rfloor$. Keep one representative per occupied bin. Fix one parity of bins throughout the following estimates, simultaneously at every occurrence. We prove, for either parity,
\begin{equation*}\tag{2.e}\label{sumweights}
              \sum_{\rm representatives} q_j u_j\lesssim \gamma^{-5}|E|.
\end{equation*}
In each bin the two extreme exceptional origins at that occurrence in the finite list suffice to cover, up to endpoints, all full translates in the bin. Indeed every cell has length $\Delta$ and the origins span less than $\Delta$. Since $|X|\lesssim q$, \eqref{sumweights} gives the required bound on the exceptional union outside $E$. Almost all of $E$ itself belongs to the interval halo.

\smallskip\noindent\emph{Rounding and local multiplicity.}
For each representative $i$ at occurrence $j$, round its origin down to a multiple of $h_j$, and denote the rounded full indicator by $f_i$. We use the original enclosing interval $I_i$ in the density test. Rounding costs at most $2u|X|/L$ in $L^1$. The minimum subdivision $L$ over $B\ge m$ tends to infinity by the enumeration and the copying rule. Increase $m$ until $|X|/q\ge\rho-\gamma/64$, $|X|/q\le2$ and $4/B+2/L\le\gamma/64$ throughout the tail. For $\delta\le\gamma/100$ we obtain
\begin{equation*}\tag{2.f}\label{roundtest}
 \int_E f_i\ge(\rho-\gamma/8)q u,\qquad
                 |E\cap I_i|\le(\rho-\gamma)u .
\end{equation*}
Here and in the next paragraph all representatives considered together at an occurrence have the same parity. Their rounded origins are separated by at least $\Delta$, since $\Delta/h=L$ is integral.

Suppose $n$ of these origins before rounding lie in an interval of length $\gamma u/32$. Their rounded parents have a common enclosing interval $J$ of length at most $2u$ with $|E\cap J|\le(\rho-3\gamma/4)u$, by comparison with any one $I_i$ and $h/u=o(1)$. On a dyadic interval of length $H$, write the integration point as $\Delta(z+y)$ with phase $0<y<1$. At fixed phase the rounded origins give distinct integer offsets by separation. Apply \eqref{distinctmoment} with $g=1$ and average the phases. Covering $J$ by such intervals of total length at most $4u$, we get
\[
 \int \left(\sum_{i=1}^n f_i\right)^p\le 4Cu(nq+p)^p .
\]
Consequently by H\"older and \eqref{roundtest},
\[
 (\rho-\gamma/8)nq
       \le(\rho-3\gamma/4)^{1-1/p}(4C)^{1/p}(nq+p).
\]
Write $a=\rho-3\gamma/4$. The right coefficient is $a\exp(\log(4C/a)/p)$. For $\rho\ge1/2$ we have $a\ge3/8$. Taking $p=\lceil K/\gamma\rceil$ for a sufficiently large fixed $K$ makes the coefficient at most $\rho-\gamma/2$. Increase $m$ so $p\le B^2$. Subtraction yields $nq\lesssim p/\gamma\lesssim\gamma^{-2}$. For smaller fixed $\rho>0$ one may let $K$ depend on $\rho$.

\smallskip\noindent\emph{Orthogonality across occurrences.}
Fix a power of two $g>64/\gamma$. Let $A_j$ average on the dyadic grid of length $H_j/g$. This grid lies between $h_j$ and $H_j$ for large $m$ by Lemma~\ref{localsharp}. At each phase the local density lemma gives $A_j f_i\le(1+o(1))q$. Its support lies in $I_i$ enlarged at each end by $H/g+h$. It follows that
\[
  \int_E A_j f_i\le(\rho-\gamma/2)q u,\qquad
               \int_E(f_i-A_j f_i)\ge(\gamma/4)q u .
\]
Set $F_j=\sum_{i\ {\rm at}\ j} f_i$. To estimate the square use the original $H_j$-grid, with averaging denoted by $A_j^0$. On each such interval include just the $n$ rounded enclosing intervals meeting it. Their original origins range over an interval of length at most $3u$. Subdivision into intervals of length $\gamma u/32$ gives $nq\lesssim\gamma^{-3}$. Expanding the square, the order-one and order-two tests at fixed phase now give
\[
       A_j^0 F_j^2\le C\big(nq+(nq)^2\big)\lesssim\gamma^{-3}nq .
\]
Every representative is counted over length at most $u+2H\le3u$. Hence $\|F_j-A_j F_j\|_2^2\le\|F_j\|_2^2\lesssim\gamma^{-3}\sum_{i\ {\rm at}\ j}q_j u_j$.

The centered functions are pairwise orthogonal. Each is constant on its fine cells, has mean zero on the refined coarse cells, and the original grid intervals are disjoint and dyadic. With $S$ denoting the sum in \eqref{sumweights}, Cauchy--Schwarz gives
\[
  (\gamma/4)S\le\int_E\sum_j(F_j-A_j F_j)
                         \lesssim\gamma^{-3/2}|E|^{1/2}S^{1/2}.
\]
This proves \eqref{sumweights}. The two extreme translates in each bin together have measure at most $2(\delta+4/B)u|X|$ outside $E$. Summing the two parities and using open exhaustion proves \eqref{tailineq}.
\end{proof}

\subsection{Proof of Theorem~\ref{jumpthm}}

Lemma~\ref{localsharp} and the lower frequency condition give $1/2\le\rho\le1$ for $q_j=1/B_j$. In dimension one Lemma~\ref{tailjump} already controls all auxiliary members with $B\ge m$ and all cubes. In higher dimensions take a finite list active at density $1-\delta$. In any active product, all but a fraction strictly less than $\sqrt\delta$ of the transverse points have horizontal density greater than $1-\sqrt\delta$. Use the union of the horizontal factors at these good transverse points, which is measurable for the finite list. By Fubini its volume is at most the bound in \eqref{tailineq} with $\sqrt\delta$ in place of $\delta$. The original union is covered up to null sets by taking an interval halo in each remaining coordinate at density $1-\delta^{1/(2(d-1))}$. Indeed at each step the fraction of bad sections is bounded by the preceding deficit divided by $\delta^{1/(2(d-1))}$. Writing $\beta=\delta^{1/(2(d-1))}$, the deficit after $k$ steps is strictly less than $\sqrt\delta/\beta^k$. At $k=d-2$ it is below $\beta$, so the final interval is covered. Iterate the one-dimensional interval estimate. The additional factor
\[
                   C_{\rm int}(1-\delta^{1/(2(d-1))})^{d-1}
\]
tends to one. This estimate holds on every finite active list, uniformly in the sizes.

\smallskip\noindent\emph{Gaps for all copies of an initial list.}
Fix $m$ and take a finite round containing all fresh auxiliary entries with $B<m$ and at least one main occurrence. There are only finitely many such fresh entries. Choose one main side in this round as a reference. There exist constants $0<c\le1$ and $C_0\ge\sqrt d$ such that the diameters of all the indicated auxiliary regions and their copies lie in
\[
                  \bigcup_{u\ {\rm main\ side}}[cu,C_0u].
\]
Indeed the ratios to the reference side at that round have a positive minimum bound and a finite maximum bound. Every subsequent copy carries along a copy of the reference occurrence. More precisely, pair each indicated occurrence in the finite round with the reference. Whenever an occurrence is copied, pair its image with the image of its partner. The ratio bounds are unchanged. No later fresh entry has $B<m$.

Take a main occurrence of side $v$ and normalized mesh $\Delta_v^{\,0}$, its shortest normalized box side in \eqref{bandgap}. Every smaller main side is less than $v\Delta_v^{\,0}/(32\sqrt d)$. At every larger main side $u$ the minimum main diameter is at least $u\Delta_u^{\,0}>32\sqrt d\,v$ by that same gap. Consequently none of the auxiliary entries with $B<m$, or their copies, meets the gap
\begin{equation*}\tag{2.g}\label{sizefree}
       \left(\frac{C_0 v\Delta_v^{\,0}}{32\sqrt d},\,cv\right).
\end{equation*}
Among main occurrences only the one at $v$ can contribute inside this gap, since smaller main diameters are at most $v\Delta_v^{\,0}/32$. In $d\ge2$ all its diameters are at least $v$ by the transverse factor. On the line all its diameters are at least $c_1v/B_v$ by the frequency lower bound $|G_{ir}|\gtrsim1/B_v$ at that main occurrence, since all variants preserve diameter. The number $B_v$ here is the \emph{main} parameter. Its mesh satisfies $B_v\Delta_v^{\,0}\to0$ along fresh depths. Indeed some symbol of type $1$ occurs, whereas the combined frequency of this type is at most $2e^{-X_1^{\rm main}}$ in the notation of Appendix~\ref{optimaltrans}, and $\log B_v\le6\log X_1^{\rm main}$. Thus in every dimension the subinterval of \eqref{sizefree} below $\min(c,c_1/B_v)v$ has arbitrarily large endpoint ratio. We can place $[r,Ar]$ inside it and use common contracted or enlarged copies of the chosen main occurrence to place such gaps arbitrarily low or high. The argument for \eqref{sizefree} uses the same $c,C_0$ throughout.

Only the auxiliary tail and ordinary cubes remain in this band. For fixed $\gamma$ first take the upper limit as $t\downarrow1$, then let $m\to\infty$ and $\gamma\downarrow0$ in the preceding estimates. This proves $J_A\le2/\rho-1$. Every diameter has a cube and hence its halo is at least one. The same proof of $J_A\le 2/\rho-1$ works for the alternative comparison weights specified before Lemma~\ref{localsharp}.

\smallskip\noindent\emph{The unrestricted lower bound.}
At a depth $D$ fix a main parent $R$ and take $1-1/D<b<1-1/(4D)$. Inside its ordinary part take a finite union of rational open boxes of volume arbitrarily close to $b|R|$ in normalized units, using \eqref{bandcaps}. Denote it by $V$. Choose a measurable $E\subset V$ of volume just above $|V|/t$. For each point of $R$ append tiny rational neighborhoods of that point and of a diametric pair of the closure, intersecting with $R$. These additions preserve every rare cap in \eqref{bandvariants}, the strict volume lower bound and activity at $1/t$. Their closures give the exact diameter. All of $R$ is therefore covered. Letting the excess input, the approximation error and then $b-(1-1/D)$ tend to zero proves the second assertion of \eqref{jumpupper}.

Under \eqref{jumpcriterion}, $2/\rho-1<D/(D-1)$. Fix $\gamma$ small, then $m$ large and $\delta$ small enough for the band estimate to lie strictly below $D/(D-1)$. One fixed band then works throughout a right neighborhood of one by monotonicity and inclusion. Finally, $|X_j|=(1+o(1))/B_j$ can be imposed uniformly by the same finite averaging as in Appendix~\ref{bands}, for example with relative error $1/B_j$ at each fresh entry. The copies preserve this condition. This completes the proof.\hfill$\square$

\smallskip\noindent\emph{Quantitative version.}
For the original weights and comparison constant two, uniformly in the realization and $1\le A<\infty$,
\begin{equation*}\tag{2.g$'$}\label{rate22}
   \inf_{r>0}\Phi_{[r,Ar]}((1-\delta)^{-1})
       \le 2/\rho-1+C_d\delta^{1/(d+5)}
                \quad(0<\delta<\delta_d).
\end{equation*}
Indeed let $h=\delta^{1/(d+5)}$, use horizontal deficit $h^6$ and transverse deficit $h$ at each of the $d-1$ steps, with $h^6 h^{d-1}=\delta$. In dimension one use just the horizontal estimate. Set $\gamma=h$ in Lemma~\ref{tailjump}. For sufficiently small $h$, $h^6\le h/100$. Choose the tail cutoff large enough for the lemma and $m^{-1}\le h^6$. The exceptional cost is $O(h)$, $C_{\rm int}(\rho-h)\le2/\rho-1+O(h)$ and the transverse factor is $1+O_d(h)$. Choose a band avoiding the finite initial entries and all main sides as above. Only the cutoff and the realizing band depend on the enumeration and frequencies.

\subsection{Sharpness and dependence on the choice of grids}

\begin{proposition}[Exact range at fixed limiting frequency]\label{jumpchoices}
Fix $1/2\le c\le1$. Among realizations of Appendix~\ref{bands} with $B_j|X_j|\to c$, the range of $J_A$ for every fixed finite $A\ge1$ is exactly
\[
                           [1,\,2/c-1].
\]
More precisely, for each $b\in[c,1]$ one realization gives simultaneously
\[
      J_A=2/b-1\quad(1\le A<\infty),\qquad
      \Phi_{\{r\}}(t)\ge 2t/b-1\quad(r>0,\ t>1).
\]
\end{proposition}
\begin{proof}
Theorem~\ref{jumpthm} confines the range to the stated interval. To attain each value, use two finite covers of $[1/B,B]$ by the interiors in \eqref{bandspan} at each $B$, with disjoint lists of sides. They can be chosen successively since deleting finitely many dyadic rational sides leaves a dense set. In the first cover concentrate the winning cells in the left interval of length $b$, in the second in the right interval of length $b$.

Set $a_B=\min\{1,c/b+1/B\}$ and $q_j=a_B/B$ at parameter $B$. On cells with centers in the indicated interval $K$ give the winning symbol weight $q_j$, elsewhere $q_j/B$. At fixed $B$ use the product of these weights and the complementary losing weights. This is only a means of selecting a deterministic array passing the original tests. The tuple averages for winning indicators are bounded by products of $q_j$, so we may impose \eqref{bandlocal} with this weight, implying the original test since $q_j\le1/B$. All difference tests still have a fixed positive lower weight per pair at fixed $B$. Require also that every interval of length $1/B$ in $(0,1)$ meet $X$ and that
\begin{equation*}\tag{2.h}\label{intervaldistribution}
 \sup_{J\subseteq(0,1)\ {\rm interval}}
 \left|\,\frac{|X\cap J|}{q_j}-|J\cap K|-B^{-1}|J\setminus K|\,\right|
                                      \le B^{-2}.
\end{equation*}
Indeed for intervals with grid endpoints there are only $O(m_0^2)$ tests, and a single change affects a normalized count by at most $2B/m_0$. Use tolerance $B^{-2}/2$ in the averaging argument and account for grid endpoints and the boundary of $K$ by $O(B/m_0)$. The no-gap condition follows by imposing a win in every block of $\lfloor m_0/(2B)\rfloor$ consecutive cells using the positive lower weight. All requirements are simultaneous for large $m_0$. We have
\[
    B|X|=a_B\big(b+(1-b)/B+O(B^{-2})\big)\longrightarrow c .
\]
At $c=1/2$, if $b=c$ the term $(1-b)/B$ keeps this above $1/2$. If $b>c$ the extra $1/B$ in $a_B$ does so for all sufficiently large $B$. Thus the original frequency bounds hold eventually. For any remaining initial parameters use ordinary admissible grids, with comparison weight $1/B$ there. Since $|X|/q_j\to b$, the alternative-weight bound in Theorem~\ref{jumpthm} gives $J_A\le 2/b-1$.

Fix $r>0$, $t>1$ and work in units $r/\sqrt d$. At every large $B$ choose a crop of exact diameter $\sqrt d$ in each cover. Both physical sides in these units tend to one, and the crop removes only $O(B^{-2})$ in length at the ends. Take $b/t<l<b$ and
\[
                        E=(0,l)\times(0,1)^{d-1}.
\]
Place the left crop with its parent cube starting at zero. Place the right crop with its parent cube ending at $l$ in the horizontal direction and with transverse origin zero. Allow both horizontal origins to increase by any amount from zero to $2u/B$, with the respective sides $u$. Uniformly in these shifts the averages on $E$ tend to $l/b$ by \eqref{intervaldistribution}. Indeed the intersection of the translated interval of concentration with $(0,l)$ tends in length to $l$, the normalized mass removed by cropping is $O(1/B)$ and the transverse fraction tends to one. All these translates are therefore active for large $B$.

The no-gap condition implies that these sweeps cover, up to volume tending to zero, the two boxes with horizontal intervals $(0,1)$ and $(l-1,l)$ and transverse factor $(0,1)^{d-1}$. Their union has volume $2-l$. It follows that $\Phi_{\{r\}}(t)\ge(2-l)/l$. Let $l\downarrow b/t$ to get the claimed lower bound. It holds for every $r$ at the same $t$. By inclusion this gives $J_A\ge 2/b-1$, completing the proof.
\end{proof}

\begin{corollary}[A local gain and strict separation]\label{insertgap}
In any original realization let $v$ be a main side at sufficiently large depth $D$, with horizontal mesh $\Delta_*$. Put
\[
 T=(0,\Delta_*)\times(0,v)^{d-1},\qquad
 T^*=(-5\Delta_*,6\Delta_*)\times(0,v)^{d-1}.
\]
Write $U_t(F)$ for the unrestricted indicator superlevel set at height $1/t$. For every $t>1$,
\begin{equation*}\tag{2.i}\label{localgain}
 \Phi(t)\ge\frac1{4D}+
     \sup_{\substack{F\subseteq T\ \mathrm{measurable}\\
               |F|>(1-1/(4D))|T|}}\frac{|U_t(F)\cap T^*|}{|F|}.
\end{equation*}
Each of the explicit choices in the proof of Proposition~\ref{jumpchoices}, including $b=1/2$, has a strict gap on some band $[r,Ar]$ for all $t$ sufficiently close to one, for every prescribed finite $A\ge1$.
\end{corollary}
\begin{proof}
Choose a label at level $D$ of weight $1/B_*$, where $B_*$ is the main parameter. Write $m_*=v/\Delta_*$, $R$ for its full parent and $n$ for its number of ordinary cells. Thus $n\asymp m_*/B_*$ by the frequency bound for the ordinary symbol, whose probability is $(1-\sum_j e^{-X_j})/B_*$. The rare part has relative measure $o(1/D)$ by the estimate after \eqref{bandcaps}.

For each integer displacement from 1 through 20 there are at most $4m_*/B_*^2$ pairs of ordinary cells of this label at that displacement, by \eqref{site17} applied to two requests for the ordinary symbol. Delete both ends of every such pair. This removes an $O(1/B_*)=o(1/D)$ fraction. Among the remaining cells set aside $\lceil n/(4D)\rceil$ more. This is possible for large $D$ since $n/D\to\infty$ by the mesh estimate following \eqref{sizefree}.

Translate a copy of $F$ into each of the other remaining ordinary cells, using the horizontal translation identifying $T$ with that cell. Let $E$ be their union and $k$ their number. Then
\[
             |E|=k|F|>(1-1/D)|R|,
\]
since $k/n=1-1/(4D)-o(1/D)$ and $n|T|/|R|=1-o(1/D)$. The entire parent belongs to the halo of $E$. Indeed approximate $E$ in measure inside the ordinary part by intersections with rational open boxes in normalized units, using finite unions. The volume inequality and activity are strict for sufficiently accurate approximation. Adjoin tiny neighborhoods of each observer and the diametric pair as before.

By translation invariance and monotonicity the output also contains all $k$ translates of $U_t(F)\cap T^*$. Their containing boxes are disjoint and miss all cells set aside, by the spacing above. The latter cells already belong to the output. Dividing the sum of their volumes and the translated output volumes by $k|F|$ gives \eqref{localgain}, since $\lceil n/(4D)\rceil|T|/(k|F|)\ge1/(4D)$.

For the explicit choices take $F=T$. Fix $1<t<2$ and $b/t<l<b$. Use both covers of Proposition~\ref{jumpchoices} with the physical target diameter $\sqrt d\,\Delta_*/l$. The horizontal test is the rescaling of $(0,l)$ to $(0,\Delta_*)$. In the transverse coordinates take all translates of the auxiliary cube contained in $(0,v)^{d-1}$. Their union fills it, and the transverse average has no loss. The auxiliary sides tend to $\Delta_*/l<4\Delta_*$, so the two sweeps are contained in $T^*$ for all sufficiently large auxiliary parameters. The output ratio there is at least $2/l-1$ in the limit. Sending $l\downarrow b/t$ in \eqref{localgain} gives
\[
                       \Phi(t)\ge 2t/b-1+1/(4D).
\]
The unrestricted limit at one is therefore strictly greater than $2/b-1=J_A$. Fix a sufficiently small height excess and choose a band near the infimum there. Monotonicity on that band and the uniform lower bound prove the assertion.
\end{proof}

\subsection{An obstruction independent of the continuation}

Regard the choices in Appendix~\ref{bands} as a space of constructions. A finite prefix specifies finitely many rounds, including their grids and copies, with at most finitely many additional side lists fixed in advance. We consider only prefixes admitting completion. Basic neighborhoods consist of all completions of such prefixes. We use the original comparison factor two in \eqref{bandlocal}.

\begin{theorem}[A finite obstruction]\label{finiteobstruction}
Fix $d\ge1$ and $\tau>0$. Every finite prefix admits a finite extension and a height $1<t_0<1+\tau$ such that every admissible continuation of that extension satisfies
\[
        \inf_{r>0}\Phi_{[r,Ar]}(t_0)<\Phi(t_0)
                          \qquad(1\le A<\infty).
\]
In fact there are $t_0<t_1<1+\tau$ and $\xi>0$, fixed before the continuation, such that for each continuation and $A$ a single band satisfies $\Phi_I(t)+\xi<\Phi(t)$ for every nonempty subset $I$ of that band and every $t\in[t_0,t_1]$. In particular the set of choices having exact coincidence at every diameter and height is nowhere dense in this topology.
\end{theorem}
\begin{proof}
For each $\xi>0$ choose $1<t_0<t_1<1+\tau$ so close to one that
\begin{equation*}\tag{2.j}\label{uniformthree}
        \inf_{r>0}\Phi_{[r,Ar]}(t_1)\le3+\xi
\end{equation*}
for every continuation and every finite $A$. Indeed use \eqref{rate22} with $2/\rho-1\le3$ and $C_d(1-1/t_1)^{1/(d+5)}\le\xi$. The cutoff and band can be chosen after the continuation. Both heights are fixed before it.

Choose an arbitrarily large fresh integer $B$ beyond all parameters prescribed so far. Set
\[
   \varepsilon=\frac{1}{8B^2},\qquad b=\frac12-\frac{\varepsilon}{4},\qquad
                  l=\frac12-\frac{\varepsilon}{8},\qquad q^+=\frac{1+\varepsilon}{B}.
\]
Then $b<l<1/2$ and $b(1+\varepsilon)>1/2$. Choose $\xi>0$ with $(2-l)/l>3+3\xi$ and take $t_0,t_1$ as in \eqref{uniformthree} for this $\xi$. We will force $\Phi(t_0)>3+2\xi$ using just two new full auxiliary parents.

Use two distinct dyadic rational sides $u_1=1$, $u_2>1$ arbitrarily close to one. Include them in a finite side list satisfying the covering requirement at $B$. Put $K_1=(0,b)$ and $K_2=(1-b,1)$. At the corresponding occurrences choose the winning weight $q^+$ on cells centered in $K_i$ and $\nu q^+$ elsewhere, where $0<\nu<1$ will be small. These weights only serve to realize the two deterministic masks. Despite $q^+>1/B$, for every $1\le k\le B^2$ the weighted mean of the normalized window average for a winning tuple at $k$ distinct sites is at most
\[
                (q^+)^k\le \exp(1/8) B^{-k}<2B^{-k}.
\]
Thus the original tests \eqref{bandlocal} with constant two have a strict margin at every order. Repetitions of an offset use only one factor. The margin is at least $(2-\exp(1/8))B^{-B^2}$ with $B$ fixed. The tests concern winning labels only.

For fixed $\nu$ and any prescribed tolerance $\omega>0$ we can ensure that each mask meets every subinterval of $(0,1)$ of length $\omega$ and that
\[
  \sup_{J\ {\rm interval\ in}\ (0,1)}
 \left|\frac{|X_i\cap J|}{q^+}-|J\cap K_i|-\nu|J\setminus K_i|\right|<\omega .
\]
Use the same finite averaging as for \eqref{intervaldistribution} and the positive lower weight $\nu q^+$ for the difference tests. For sufficiently small $\nu,\omega$, the strict inequality $b(1+\varepsilon)>1/2$ ensures the original lower frequency bound. The upper bound also holds. The grids can be chosen in consecutive fresh rounds below the previous fine lengths.

Test on $E=(0,l)\times(0,1)^{d-1}$. Place the left parent with its left edge at zero and the right parent with its right edge at $l$, with common transverse origin zero. Allow additional rightward shifts in $[0,2\omega u_i]$. Take $u_2b<l$ and $2\omega<l-b$. The translated intervals of concentration lie in $(0,l)$ except possibly for an end portion of length $2\omega u_i$. Uniformly in these shifts the input fraction is at least
\[
             u_i^{-(d-1)}
                \frac{b-3\omega}{b+\nu(1-b)+\omega}.
\]
As $u_2\downarrow1$ and $\nu,\omega\downarrow0$ this tends to one. The no-gap condition covers the horizontal intervals $(\omega,1)$ and $(l-u_2+\omega u_2,l)$ in the two sweeps, respectively, since a winning point within the preceding length $\omega u_i$ can be shifted to the observer. Their union has length at least $2-l-\omega u_2$ for small $\omega$, and the common transverse box has volume one. Choose these three parameters at finite precision so the displayed fraction exceeds $1/t_0$ and the union ratio exceeds $3+2\xi$. Only full parents have been used. Every continuation retains the strict lower bound. For each continuation and $A$ choose a band with value at $t_1$ below $3+\xi+\xi/4$, using \eqref{uniformthree}. Monotonicity and inclusion give the asserted simultaneous gap on $[t_0,t_1]$, with $\xi/2$ as the final gap constant. Each basic neighborhood contains a basic neighborhood disjoint from all choices giving exact coincidence, which is the asserted nowhere density.
\end{proof}

\begin{remark}[Quantifiers and the all-height question]\label{jumpopen}
For the asymptotically full-frequency choices the obstruction in \eqref{jumpupper} and the uniform equivalent at infinity of Appendix~\ref{bands} hold for the same bases. Thus even uniform asymptotic agreement across all bands need not give exact agreement at all heights. The original finite tests leave room for different distributions of the auxiliary cells. The proposition shows why a proof based only on a universal limit of one at the lower endpoint cannot dispose of all of them. Corollary~\ref{insertgap} separates the unrestricted constant even for the explicit choices attaining the largest value three. Section~\ref{strictsection} narrows the range left by the estimates at one. The distinct question of separation at large heights for every original realization is treated in \cite{paperfour}. The construction in Section~\ref{oneprofile} solves the existence problem with different auxiliary regions.
\end{remark}

\newpage
\section{How close can a singleton come to the upper bound?}\label{strictsection}
Write $C=\lim_{t\downarrow1}\Phi(t)$ for the unrestricted right limit in the original construction.

An almost extremal union of enclosing intervals for the bound $2/\rho-1$ must have a large set of almost full overlaps. We use all of these overlaps in translated copies of one main parent. This argument does not prescribe the distribution of the auxiliary cells.

\begin{theorem}[A quantitative obstruction to saturation]\label{strictsat}
In Appendix~\ref{bands} let $D=D_*$ be the sufficiently large fixed marked depth and $B_*$ its main parameter. Put $P=\lfloor B_*^{1/6}\rfloor$ and $H_0=2/\rho-1$. For each $1\le A\le P$, if $C=J_A$, then
\begin{equation*}\tag{3.a}\label{strictgap}
       1+\frac1{D-1}\le J_A=C\le H_0-\frac1{D-1}+\frac4P .
\end{equation*}
In particular if $C=J_1$, the same bounds hold for $J_A=C$ for every finite $A\ge1$. If $J_1>H_0-1/(D-1)+4/P$, each $1\le A\le P$ admits a band $[r,Ar]$ with a strict gap throughout some right neighborhood of one, uniformly for its nonempty subsets. If $J_1=H_0$, this holds for every finite $A\ge1$.
\end{theorem}
\begin{proof}
Fix $1\le A\le P$ and put
\[
 R=P^3,\qquad b=P^{-1},\qquad \mu=D^{-1}-2b,\qquad
                 \nu=\mu/(1-\mu).
\]
By the parameter choices in Appendix~\ref{optimaltrans}, $P$ grows faster than every power of $D$, so $\mu>0$. We prove the more general estimate
\begin{equation*}\tag{3.b}\label{mastergap}
 (1+\nu/b)(1-2A/R)J_A
 \le \max\left\{1+\nu,\ H_0-\nu\left(1-\frac{2}{P\rho}\right)\right\}
          +(\nu/b)C .
\end{equation*}

\smallskip\noindent\emph{A band adapted to a marked mesh.}
For any sufficiently large auxiliary cutoff $m$ there is a fresh marked occurrence of side $v$ and horizontal mesh $\Delta_*$ such that $[r,Ar]$, with $r=P\sqrt d\,\Delta_*$, admits only cubes and auxiliary entries with $B\ge m$. Indeed $u/H$ is bounded by a finite $C_m$ on the auxiliary entries with $B<m$ and all their copies. Write $[\Delta_*/L_*,H_*]$ for the marked grid range. By \eqref{bandlocal} with one occurring level-$D$ ordinary symbol of weight at most $1/B_*$, $H_*/\Delta_*\gtrsim B_*$. An old auxiliary entry below this range has diameter at most $\sqrt d\,C_m\Delta_*/L_*$, less than $r$ at a sufficiently late marked round since $L_*\to\infty$. Above the range the old entry has $u\ge H>H_*$. Its diameter is at least $\sqrt d\,u/2$ since the horizontal span is at least $u/2$, even for a crop. Hence it exceeds $P^2\sqrt d\,\Delta_*$ since $H_*/\Delta_*\gtrsim B_*$ and $P^2\le B_*^{1/3}$.

Smaller main sides give diameters at most $\Delta_*/32$ by \eqref{bandgap}. As in the mesh estimate following \eqref{sizefree}, $m_*=v/\Delta_*\ge e^{X_1^{\rm main}}/2$ and $\log B_*\le6\log X_1^{\rm main}$. Every parent at this marked occurrence has horizontal span at least $c_1 v/B_*$ for a fixed $0<c_1\le1$, by its volume fraction. Thus its diameter is at least $\sqrt d\,c_1v/B_*$ by the transverse product structure. For large $D$ this exceeds $Ar$, and all its variants preserve the diameter. Larger main sides are excluded by \eqref{bandgap}. These bounds are uniform over fresh marked occurrences.

\smallskip\noindent\emph{Reduction to a bounded interval.}
Take $\gamma\downarrow0$ in Lemma~\ref{tailjump}. Choose $m\to\infty$ and $\delta\downarrow0$ meeting its requirements at deficit $\sqrt\delta$ and satisfying $\gamma^{-5}(\sqrt\delta+1/m)\to0$. At each step use the band above. Its halo at $(1-\delta)^{-1}$ is at least $J_A$ by monotonicity and the definition of $J_A$. By open exhaustion take a finite active list there with ratio at least $J_A-o(1)$. The limits in this reduction are taken at fixed $D,A$. In dimensions $d\ge2$ use the good horizontal sections at density $1-\sqrt\delta$ as in the proof of Theorem~\ref{jumpthm}. The transverse loss tends to zero, so by integration some horizontal slice of positive finite input measure has ratio at least $J_A-o(1)$ for the factors active on that slice. In dimension one use the same relaxed density directly.

Call the slice input $E$. Delete the exceptional factors of Lemma~\ref{tailjump} and include $E$ itself in the output. The proof of \eqref{sumweights} bounds the deleted union outside $E$ by $O(\gamma^{-5}(\sqrt\delta+1/m))|E|$. The remaining factors $G_i$ have enclosing intervals $I_i$ of $E$-density at least $\rho-\gamma$. Use $r/\sqrt d=P\Delta_*$ as unit of length. Each $I_i$ has length in $[1,2A]$ by the cube and auxiliary span conditions for diameters in $[r,Ar]$.

Partition the line into windows of length $R$ and keep only factors whose entire enclosing interval lies in one window. Averaging the partition origin over $[0,R)$ loses at most a fraction $2A/R$ of the output, by assigning each covered point outside $E$ to one covering factor before averaging. For sufficiently large $m$ and small $\delta$, one window therefore has input $F$ of measure $a>0$ and
\[
        w=\frac{\left|F\cup\bigcup_i G_i\right|}{a}
                    \ge (1-2A/R)J_A-o(1) ,
\]
with the union now restricted to its retained factors. Each is still active on $F$. Translate the window to $(0,R)$.

\smallskip\noindent\emph{Overlaps with high density.}
Set $U=\bigcup_i I_i$. Reduce this interval cover to a minimal subcover of the same union. It has multiplicity at most two, since among three intervals meeting at a point the two outer extremes cover the third, or one contains another. Keep the original factors defining $w$. Let $O$ be the doubly covered set of the subcover and $\ell=a^{-1}\sum_{i\in\mathcal S}|I_i|$, where $\mathcal S$ indexes the minimal subcover. With $h=|O\setminus F|/a$, summing input and missing measures separately gives
\[
 (\rho-\gamma)\ell\le\frac{|F\cap U|+|F\cap O|}{a}
               \le\min\{2,1+|O|/a-h\},\qquad
 w\le1+(1-\rho+\gamma)\ell-h.
\]
Indeed $aw\le a+|U\setminus F|$ and the sum of the missing measures of the selected intervals is $|U\setminus F|+|O\setminus F|$. This counts missing points in double overlaps just once in the bound for $aw$. Tile each overlap from the left by disjoint intervals of length $1/P$, dropping the terminal remainder. There are at most $a\ell$ overlaps since only consecutive intervals in left-endpoint order overlap and each selected enclosing interval has length at least one. Call a tile dense if its missing fraction is less than $\mu$, and denote the sum of all dense lengths divided by $a$ by $g$. The remaining complete tiles each miss at least a fraction $\mu$, so
\[
 h\ge\mu\left(\frac{|O|}{a}-\frac{\ell}P-g\right)
       \ge\mu\left((\rho-\gamma)\ell-1+h-\frac{\ell}P-g\right).
\]
Moving $\mu h$ to the left gives $h\ge\nu((\rho-\gamma)\ell-1-\ell/P-g)$. Maximizing the resulting affine bound for $w$ at the endpoints $0,2/(\rho-\gamma)$ yields
\begin{equation*}\tag{3.c}\label{overcost}
       w\le\max\{1+\nu,H_0-\nu(1-2/(P\rho))\}+\nu g+o(1).
\end{equation*}

\smallskip\noindent\emph{Using the tiles simultaneously.}
Restore physical lengths by multiplying by $s=P\Delta_*$. Take one level-$D$ parent with $n$ ordinary sites as in Corollary~\ref{insertgap}. Delete both ends of every pair of these sites with displacement between $1$ and $2PR$ mesh units. Since $n\asymp m_*/B_*$, \eqref{site17} bounds the deleted fraction by $O(PR/B_*)=O(P^{-2})=o(b)$, and $1/n=o(b)$. Reserve a further $\lceil bn\rceil$ surviving sites. At each of the other $k$ surviving sites place a copy of
\[
                    s F\times(0,v)^{d-1}
\]
with horizontal origin at the site's left endpoint. The windows are disjoint. At height $t'=(1-\sqrt\delta)^{-1}$ the output contains, at each such site, the corresponding copy of $s(F\cup\bigcup_iG_i)\times(0,v)^{d-1}$ up to null sets. Indeed cubes recover the input almost everywhere and the original active factors recover the rest by sliding their transverse cubes inside $(0,v)^{d-1}$. Their sides are at most $2As<v$. The normalization here only expresses actual physical lengths in a different unit.

For each dense tile of left endpoint $z$, translate the main parent horizontally by $sz$. Its ordinary cells at the $k$ occupied sites now coincide with the corresponding tiles times the transverse cube, since $s/P=\Delta_*$. Their intersection with the input has measure greater than $(1-1/D)$ times the parent volume. Indeed $k/n=1-b-o(b)$, the relative rare volume is $O(B_*2^D e^{-X_1^{\rm main}})=o(b)$ by the proof of \eqref{bandcaps}, and
\[
              (1-b)(1-\mu)=1-1/D+b+b\mu .
\]
Here the asymptotics in $D$ justify the one initial choice of sufficiently large marked depth, uniformly in its fresh occurrences. Approximate just the occupied intersections inside the ordinary cells in measure by finite unions of rational boxes within that ordinary part in normalized coordinates. The strict mass and activity margins permit the small additions at the observer and a diametric pair as in Corollary~\ref{insertgap}. Thus variants cover the entire translated parent. Each reserved site therefore contributes all the dense tiles without any input there. They miss the occupied windows and are disjoint up to null sets. Dividing by the input measure $ksa v^{d-1}$ gives
\[
         \Phi(t')\ge w+\frac{\lceil bn\rceil}{k}g\ge w+bg .
\]
Use $g\le(\Phi(t')-w)/b$ in \eqref{overcost} and take the limit to obtain \eqref{mastergap}.

Suppose $C=J_A$ and put $\theta=1/(D-1)$. By \eqref{jumpupper}, $1+\theta\le C\le3$. Subtracting $(\nu/b)C$ in \eqref{mastergap} bounds $C$ by its maximum term plus at most $6(1+\nu/b)A/R\le6b(b+\nu)$. For sufficiently large $D$,
\[
  2b\le\theta-\nu=\frac{2b}{(1-1/D)(1-\mu)}\le3b,\qquad
  6b(b+\nu)\le b/2,\qquad 2\nu/(P\rho)\le4\nu b\le b/2 .
\]
The first endpoint plus the error is below $1+\theta$. The other endpoint gives \eqref{strictgap}.

For every finite $A\ge1$, $J_1\le J_A\le\min(C,H_0)$. Thus $C=J_1$ implies $J_A=C$ for all such $A$. If $J_1>H_0-\theta+4/P$, then $C>J_A$ for every $1\le A\le P$ by \eqref{strictgap}. For $J_1=H_0$ we have $C>H_0=J_A$ for all finite $A$. Whenever $C>J_A$, choose a height $t_*>1$ and a band of ratio $A$ with halo below $C$ there. Monotonicity and inclusion give a strict gap on every nonempty subrestriction throughout $1<t\le t_*$.
\end{proof}

\begin{remark}[Scope of the obstruction]\label{strictscope}
The argument applies also to the alternative admissible comparison weights preceding Lemma~\ref{localsharp} whenever their normalized lower limit is at least $1/2$. The tile count does not require interval-like input masks. The classification of attainable common values $C=J_1$ as the arrays vary, and the separation at large heights even for arrays with $C=J_1$, are studied in \cite{paperfour}. The argument above uses only the finite estimates for the original grids.
\end{remark}

\begin{corollary}[An intrinsic test on the arrays]\label{profileweight}
For an auxiliary entry $j$ and a fixed $K\ge2$, put
\[
 q_j(K)=\max_{1\le k\le B_j^2}
 \left(\frac1K\sup_{z_0,a_1,\ldots,a_k}
        \frac1{M_j}\sum_{z=z_0}^{z_0+M_j-1}
                  \prod_{i=1}^k I_j(z-a_i)\right)^{1/k},
 \qquad
 \rho_* = \sup_{K\ge2}\liminf_{B_j\to\infty}\frac{|X_j|}{q_j(K)} ,
\]
where the offsets in the supremum are distinct and $I_j$ is the winning indicator on integer sites, extended by zero. With the original comparison factor two, $\rho\le\rho_*\le1$. In \eqref{strictgap} one may replace $\rho$ by $\rho_*$. In particular, exact coincidence requires
\[
 \rho_*\le \frac{1}{1+1/(D-1)-2/P}.
\]
\end{corollary}
\begin{proof}
The inner supremum is a finite maximum after translating the window to start at zero and dropping vanishing products. The original comparison gives $q_j(K)\le1/B_j$. The first-order test and a cover of the whole array by windows give $q_j(K)\ge |X_j|/(2K)$. With these weights the comparison holds with factor $K$ by definition. Lemma~\ref{localsharp} yields $|X_j|\le(1+o(1))q_j(K)$ for each fixed $K$. The choice of marked grid in Theorem~\ref{strictsat} uses only the original main comparison. Its depth bound is independent of $K$, since only the auxiliary cutoff needs to increase. Apply the preceding argument at each fixed $K$ and pass to the supremum. Combining the two sides of \eqref{strictgap} gives the last display.
\end{proof}

\newpage
\section{Continuity at one and exact equality above a prescribed height}\label{continuous}

Consider recurrent translation-invariant pairs with opposite differentiation behavior in their common native class, the indicator identity \eqref{bandidentity} under every restriction, leading coefficient $2^d$, and equality of all singleton halos with the unrestricted halo at each $t>1$. Let $j_d$ be the infimum of $\Phi(1+)$ over these pairs. Here and below a right limit at one refers to the unrestricted halo. Theorem~\ref{allheights} gives a finite upper bound, but its particular profile has a large jump. We can attain the smallest possible right limit if the exact numerical identity is required above any prescribed threshold greater than one.

\begin{theorem}[An arbitrary lower threshold for equality]\label{continuousmain}
Fix $d\ge1$ and $T>1$. There exist recurrent translation-invariant Busemann--Feller density bases $\B_0\subset\B_-$ of finite unions of open boxes in $\R^d$, with equal indicator maximal functions at every point under every common diameter restriction. For the resulting common halos,
\begin{equation*}\tag{4.a}\label{continuousprofile}
 \lim_{t\downarrow1}\sup_{\varnothing\ne I\subseteq(0,\infty)}
                   |\Phi_I(t)-1|=0,\qquad
 \Phi_I(t)=\Phi(t)=tL_t\quad(t\ge T,\ I\ne\varnothing),
\end{equation*}
where $L_t$ is as in \eqref{profileformula}. In particular the coefficient is $2^d$. The unrestricted halo equals that for either one-sided cutoff for all $t>1$. The basis $\B_0$ differentiates the common native class, while a nonnegative compactly supported member of that class has infinite upper derivative for $\B_-$ throughout $[0,1]^d$.
\end{theorem}

The pair depends on $T$. We first prove an estimate at densities close to one, keeping the constants uniform in the number of labels and their individual sizes. We then restrict the shapes used in Section~\ref{oneprofile}. The sharp upper estimate will hold by inclusion.

\subsection{A grid estimate for many labels}
Use dimension $k\ge1$ and let $R\subset(0,1)^k$ be a fixed nonempty finite union of open boxes, possibly the unit cube. As in Section~\ref{origjump}, the union of all axis-parallel boxes of $E$-density above $1-a$ has measure at most
\begin{equation*}\tag{4.b}\label{boxnear}
                        C_{\rm int}(1-a^{1/k})^k |E|.
\end{equation*}
Here $0<a<1$. For clarity, put $b=a^{1/k}$ and start from a Borel representative of $E$. In coordinate order replace the current set on every coordinate line by its interval halo at density $1-b$. These sets are measurable since strict interval tests can be taken over rational endpoints. If the initial deficit on a box is below $a$, then after $j$ steps it is below $a/b^j$ there. In fact a line segment with deficit below $b$ becomes full, and the proportion of the other segments is bounded by the previous deficit divided by $b$. To see why the last step fills every such box, start the argument inside the box with $E$ intersected with it and at each step keep only the segments filled completely by that step, dropping all bad segments. The kept portion is a product of the first $j$ intervals with a set in the remaining coordinates and satisfies the same deficit bound. Thus the last step covers the box. Integration of the one-dimensional estimate at each step proves \eqref{boxnear}. In particular, translates and dilates of any fixed finite union of boxes add $o(|E|)$ outside $E$ as $a\downarrow0$, uniformly in $E$. Each constituent box has deficit at most $a$ times the ratio of total volume to smallest box volume.

\begin{lemma}[A uniform estimate at high density]\label{gridnear}
Use a common origin for the dyadic grids. At each occurrence take a physical cube of side $u$, a mesh $\Delta=u/m$ with $m$ a positive integer, a coarse length $H\le u$ and $h=\Delta/L$, where $\Delta,H,h$ are dyadic powers, $M=H/\Delta$ and $L$ are positive integers, and $[h,H]$ are pairwise disjoint. Group the occurrences by their fresh entries. Each copy inherits $H/u$, $L$ and $e$ from its fresh entry. Along the fresh sequence assume $H/u,1/L,e\to0$ for positive tolerances $e$.

For each label $v$ at one occurrence let $S_v\subset uR$ agree up to null sets with a union of mesh cells, and suppose there is a periodic zero-one array $W_v$ of period $m$ in each coordinate and a number $\kappa_v>0$ such that
\[
     uR\cap\{W_v=1\}\subset S_v\ \text{up to null sets},\qquad
     |S_v|\le A\kappa_v u^k,\qquad
     \sum_v\kappa_v\le A .
\]
Here $W_v$ is also read as a step function on the mesh. For every box of $M^k$ consecutive indices require
\begin{align*}
 |\av_z W_v(z)-\kappa_v|&\le e\kappa_v,\\
 \av_z W_v(z-a)W_w(z-b)&\le(1+e)\kappa_v\kappa_w
                 \quad(a\not\equiv b\bmod m).
\end{align*}
At a common site $W_v W_w=0$ for distinct labels. Assume $A$ is uniform and $uR$ is mesh aligned.

Given $\varepsilon>0$, one can omit a finite initial segment of fresh entries and all their copies, and choose $\alpha>0$, so that for $0<|E|<\infty$ and every finite list from the remaining occurrences,
\begin{equation*}\tag{4.c}\label{gridclaim}
 |(y_i+S_{v_i})\setminus E|\le\alpha\kappa_{v_i} u_i^k
 \quad\text{for all }i
 \quad\Longrightarrow\quad
 \left|\left(\bigcup_i(y_i+S_{v_i})\right)\setminus E\right|\le\varepsilon |E|.
\end{equation*}
More precisely, for all sufficiently small $r>0$ one can take $\varepsilon=C_{R,k}r$ and $\alpha=r^{k^2+2}$ on any tail satisfying
\[
        e\le c_k r^{2k},\qquad H/u\le c_{R,k}r^k,\qquad
                    L^{-1}\le c_k r^k .
\]
The constants $c_k,c_{R,k}>0$ are sufficiently small. The estimate requires no positive uniform lower bound on the $\kappa_v$.
\end{lemma}
\begin{proof}
Assume $0<|E|<\infty$. Set $\gamma=r^k<|R|$ and use the indicated tail. Members with $|(y_i+u_iR)\setminus E|<\gamma u_i^k$ together add at most $O_{R,k}(\gamma^{1/k})|E|$ outside $E$. Indeed each constituent box of the corresponding parent has deficit at most $\gamma$ divided by the smallest normalized box volume in a fixed description of $R$, so \eqref{boxnear} applies. For the others we use the following centered functions, writing $\kappa_i=\kappa_{v_i}$.

Round each origin down in each coordinate to $\widehat y_i\in h\mathbb Z^k$. Within one occurrence let $A_H$ average over the dyadic $H$-cubes and let $D_i$ be the union of all whole $H$-cubes contained, up to null sets, in $\widehat y_i+uR$. Put
\[
 f_i=\ind_{D_i} W_{v_i}(\,\cdot-\widehat y_i),\qquad
 g_i=f_i-A_H f_i .
\]
Averaging first at fixed phase in a mesh cell gives
$(1-e)\kappa_i\le A_H f_i\le(1+e)\kappa_i$ on $D_i$. The periodic array has one-set of measure at most $(1+e)\kappa_i u^k$ in its period cube by averaging the window tests over translations. The reserve restricted to $uR$ is a union of whole mesh cells up to null sets. Moving it by the rounding distance costs at most $C_k\kappa_i u^k/L$ in symmetric difference, by summing over these cells. The hypothesis on the missing measure thus gives $\int_{E^c} f_i\le(\alpha+C_k/L)\kappa_i u^k$. We also have
$|D_i\setminus E|\ge(\gamma-C_{R,k}H/u)u^k$ by the box boundaries and $h\le H$. Since
\[
        (1-e)(\gamma-C_{R,k}H/u)-\alpha-C_k/L\ge\gamma/2
\]
for the chosen constants and small $r$, the identity $\int g_i=0$ yields
\begin{equation*}\tag{4.d}\label{centerpos}
    \int_E g_i=\int_{E^c}(A_H f_i-f_i)
                  \ge (\gamma/2)\kappa_i u^k .
\end{equation*}

Partition origins at this occurrence into half-open lattice cubes of side $u/2$ and also into half-open bins of side $\Delta$ on the lattice anchored at zero. For each occupied pair of bin and label choose one representative, separately within each origin cube. Work in one such cube and one of the $2^k$ parities of bin indices. Distinct bins then give rounded origins separated in some coordinate by at least $\Delta$. At fixed phase their offsets are distinct modulo $m$, since coordinate differences are at most $u/2+h$ and $m\ge u/H$ is large. Indeed the offset differences in absolute value are at most $m/2+h/\Delta+1<m$ and at least one is nonzero. In a common bin distinct representatives have different labels, so that coincidences of offsets give product zero. The second test on each common coarse cube and subtraction of the two means give
\[
 \int g_i g_j\le3e\kappa_i\kappa_j u^k \quad(i\ne j),
              \qquad \int g_i^2\le2\kappa_i u^k.
\]
Indeed $D_i$ and $D_j$ are unions of whole coarse cubes. On each common cube the mean of $g_i g_j$ is the mean of $f_i f_j$ minus the product of the means. At every phase either the two offsets differ modulo $m$, or the labels are incompatible at the common site. The upper coefficient after averaging is $(1+e)-(1-e)^2\le3e$. With $B=\sum_i\kappa_i$ in this group, the supports have union measure at most $3^ku^k$. Cauchy--Schwarz and \eqref{centerpos} give
\[
              (\gamma^2/4) B^2\le 3^k(2B+3e B^2).
\]
Choose $c_k$ so that $3^{k+1}e\le\gamma^2/8$. It follows that $B\lesssim_k\gamma^{-2}$ and hence $eB\lesssim_k 1$. The squared norm of the group sum is therefore at most $(2B+3e B^2)u^k\lesssim_k Bu^k$, uniformly in $\gamma$.

Support enlargements of the origin cubes have bounded multiplicity within an occurrence, and there are finitely many parities. Sums at different occurrences are orthogonal since each is constant on its fine grid and has mean zero on its coarse grid, with disjoint dyadic ranges and a common grid origin. Consequently, over all chosen representatives, with $S=\sum_i\kappa_i u_i^k$,
\[
       (\gamma/2)S\le\int_E\sum_i g_i
                 \lesssim_k |E|^{1/2} S^{1/2},
             \qquad S\lesssim_k\gamma^{-2}|E|.
\]

\smallskip\noindent\emph{Covering in the last coordinate.}
Return to the actual origins. In dimension one take both extreme origins for each occupied bin and label within its origin cube. Since their separation is less than $\Delta$, the two translates of each mesh cell cover every intermediate translate up to null sets. Thus the exceptional members add at most $2\alpha S\lesssim r|E|$ outside $E$ when $k=1$.

For $k\ge2$ put $\lambda=r^{k-1}$. Subdivide each bin within its origin cube in just the first $k-1$ coordinates into at most $(2/\lambda)^{k-1}$ pieces of widths at most $\lambda\Delta$ in those coordinates. For each label present in each piece take the two actual members with extreme last coordinates of their origins. Their union over all choices, denoted by $F$, satisfies
\[
 |F\setminus E|\lesssim_k \alpha\lambda^{-(k-1)} S
     \lesssim_k \alpha\lambda^{-(k-1)}\gamma^{-2}|E|
     =r|E| .
\]
For each mesh cell of the label, the last-coordinate intervals of these two translates cover the last-coordinate interval of any intermediate translate. In the first $k-1$ coordinates each extreme origin differs from that intermediate origin by at most $\lambda\Delta$ per coordinate. Hence enlarging each selected mesh cell by $\lambda\Delta$ on each of its first $k-1$ pairs of faces covers the entire exceptional union up to null sets.

On almost every slice at fixed last coordinate, each nonempty enlarged box has $F$-density at least $(1+2\lambda)^{-(k-1)}$. Apply \eqref{boxnear} in dimension $k-1$ with $a=1-(1+3\lambda)^{-(k-1)}$ and integrate. The enlarged union contains $F$ up to null sets, so its excess outside $F$ is $O_k(\lambda^{1/(k-1)})|F|=O_k(r)|E|$ since $|F|\le(1+O_k(r))|E|$. Together with the parent estimate this proves \eqref{gridclaim}.
\end{proof}

\paragraph{Availability of the two tests.}
At a fixed entry take site weights with identical marginals $\kappa_v$ for the disjoint reserved symbols $W_v$, using the product of the site weights. This can be done simultaneously for finitely many separate systems of labels, with arbitrary dependence between systems at the same site. The means in the tests are $\kappa_v$ and $\kappa_v\kappa_w$, since incongruent offsets use distinct sites. A change at one site costs at most $2/M^k$ in an average, since $M\le m$. Thus the finite averaging argument in Appendix~\ref{bands} gives a total weight of failures at most a polynomial in $m$ times $2\exp(-c M^{2k}/m^k)$, with $c>0$ depending on the fixed entry and tolerance. Periodic indexing leaves only polynomially many tests. We choose $H/u$ before making $m$ large. This permits the additional tests alongside the original zero-extension tests on the actual symbols. The stages below use only deterministic arrays so obtained.

\subsection{Main variants with a positive density on each fixed parent}
Use one fresh main stage per sufficiently large depth and omit the optional marked stages. Take the side $u$ and the normalized mesh to be powers of two as in Section~\ref{oneprofile}. In particular keep the global main tests, the local full-symbol comparisons through order $B^{12}$, $H\le u/100$ and $L\ge B^{20}$. Impose, in dimension one, Lemma~\ref{gridnear}'s tests with $R=(0,1)$ and $W_v$ the ordinary single-label symbol at $v=(i,r)$, of weight
$\kappa_v=(1-\sum_j e^{-X_j})b_i$. The horizontal full label $G_{ir}$ contains this symbol and $|G_{ir}|\lesssim\kappa_v$. We use these tests at depths tending to infinity.

At any single depth a different issue arises. Retaining all variants in \eqref{bandvariants} forces a fixed jump by \eqref{jumpupper}. Instead, normalize a main parent to $R=R_v$, put $r=|R|$, and use the following countable family. Take the templates $V=R\cap O$ of \eqref{bandvariants} with dyadic endpoints for $O$ and with caps $3c_jr/4$ at the nondistinguished columns. Repeat every template infinitely often. For each repetition use a fresh mesh refining the boxes in $V,R$ and the $C_{vj}$. Such a mesh exists because all these normalized coordinates are dyadic. The templates form a countable family since each uses only finitely many endpoints. At the physical side of the parent use one reserved symbol $W$ with weight
\[
                         0<\kappa<\min_j c_j/10
\]
fixed for this normalized parent. In normalized coordinates take
\begin{equation*}\tag{4.e}\label{floormask}
                        S= V\cup(R\cap W)
\end{equation*}
with $W$ the open union of the reserved cells. Require $|W\cap C_{vj}|\le2\kappa r$ for every $j$, together with the two tests of Lemma~\ref{gridnear} in dimension $d$. For every $j$ the expected volume is $\kappa|C_{vj}|\le\kappa r$, with strict slack below $2\kappa r$. The finite averaging argument therefore applies to these finitely many tests as well. For a nondistinguished column the new mass is below $(3c_j/4+2\kappa)r<c_jr$. This is an admissible variant in \eqref{bandvariants}, with the original diameter since $V$ has that diameter. In particular $V$ is retained pointwise even on internal mesh faces.

For any $x\in R$ and measurable $E$ with $0<z=|E\cap R|/r<1$, one can choose a template through $x$ of density strictly greater than $z$. Indeed for $b=1-1/(2D)$ the selection in Lemma~\ref{bandrecover} captures at least $r\min\{b,(1-1/(4D))z\}>rbz$ since $0<z<1$. Its nondistinguished masses are at most $c_jr/2$. Dyadic approximation and small additions at $x$ and at a diametric pair preserve the strict margins. Along the repetitions of this template the indicators of $W$ tend weak-star to $\kappa$ on the unit cube by the first grid test, since $H/u\to0$. To see this, cover any fixed box from inside by whole coarse cells in normalized coordinates, bound the boundary error and then approximate an $L^1$ function by box step functions. Hence
\[
       \int_S(\ind_E-z)\ \longrightarrow\
           (1-\kappa)\int_V(\ind_E-z)>0 .
\]
Density one is immediate by containment and the observer requirement, and zero requires no recovery. This establishes the indicator identity for every threshold and every point at the original diameter.

\subsection{Finitely many choices per private label}
Keep $N$ in \eqref{profileformula} fixed as in Theorem~\ref{allheights}. Set $s_0=(1+T)/2$ and enumerate the rationals $s_i>s_0$. For $s=s_i$ keep a sequence of tolerances $\epsilon=\epsilon_{i,j}\downarrow0$ as in Section~\ref{oneprofile}, additionally $\epsilon_{i,j}<2^{-i-j}$. For each such pair choose finitely many positive dyadic rational sides $u$ whose intervals
\[
         \sqrt d\,u(1-2\sigma,1-\sigma),\qquad
                 \sigma=\epsilon q_s/(100d),
\]
cover $[1/j,j]$. Keep the order $K_s$, the lower bounds on $L$ and $m$ and the common-volume test of Section~\ref{oneprofile} at every occurrence. Thus the tolerances tend to zero along fresh auxiliary entries, and every fixed diameter is available for every sufficiently large $j$ at a given $s$.

Use the common set $C$ and private symbols $U_l$ of Section~\ref{oneprofile} with the same weights and tests. Write $a_s=(1-p_s)/n$, the target mass of one private symbol. Define
\[
        \lambda_s=\frac{(1+60\epsilon)q_s-p_s}{a_s},\qquad
        \lambda_0=\frac{1-1/s_0}{2}>0 .
\]
Here $a_s\ge(1+100\epsilon)q_s$ by the floor defining $n$, and $a_s\le2q_s$ for large $N$. Thus $\lambda_0\le\lambda_s<1$. Fix an integer $K\ge1/\lambda_0$. Subdivide the symbol for each private label into finitely many possibilities indexed by membership in the $K$ circular intervals
\[
                [j'/K,j'/K+\lambda_s)\pmod 1
                       \quad(0\le j'<K).
\]
Use the lengths of their joint atoms as the conditional weights. In particular every private cell belongs to some choice, and each choice retains the fraction $\lambda_s$ in the finite model. For a fixed choice $j'$ write $U_{l,j'}$ for its retained cells of label $l$. Define
\[
                    S_{l,j'}=C\cup U_{l,j'} .
\]
Impose for all labels and choices
\begin{equation*}\tag{4.f}\label{finitetrim}
           (1+59\epsilon)q_s < |S_{l,j'}| < (1+61\epsilon)q_s
\end{equation*}
in normalized units. The model mean is $(1+60\epsilon)q_s$ since $C$ has mean $p_s$. At each site the weight for $U_{l,j'}$ is at least $\lambda_0/(2n)$ since the local common weight is at most $2p_s/\zeta_s<1/2$. For this choice reserve a sub-symbol of constant weight
$\kappa_l=\lambda_0/(4n)$ inside $U_{l,j'}$. Concretely one further splits its site weight by the ratio of the desired weight to the available weight, taking all finite products of these splits conditional on the previously fixed symbol. There is no constraint between different choices. At a fixed choice the reserves for different labels are disjoint. Apply the tests of Lemma~\ref{gridnear} separately to each of the $K$ systems, with $R=(0,1)^d$. Their size constants are uniform since $nq_s\le1$.

Impose the diagonal displacement test of Section~\ref{oneprofile} on each $U_{l,j'}$ itself. The candidate pairs near opposite corners have positive weights bounded below at a fixed entry and number $\gtrsim_{\sigma,d} m^d$ for each prescribed displacement. A single replacement affects at most two such pairs per displacement and choice. The same finite averaging estimate proves simultaneous availability with \eqref{finitetrim}, the reserve tests and all the original tests, because forgetting the splits restores the original weights.

Include each $S_{l,j'}$ and the following crops, with physical scaling by $u$. For $1-2\sigma<z<1-\sigma$ choose points $a,b$ in two retained private cells with $b-a=z(1,\ldots,1)$, each coordinate in the closed middle half of its respective cell. This is possible by rounding $mz$ to the nearest integer and dividing the residual equally with opposite signs around the two cell centers. Include the intersection with $\prod_\nu(a_\nu,b_\nu)$ for every such pair. The crop contains $C$ and all of $S_{l,j'}$ in the middle cube $(2\sigma,1-2\sigma)^d$. It loses at most $4d\sigma$ in volume. Every nonempty constituent cell after cutting has each side at least $1/(4m)$ in normalized coordinates, and the two corners lie in the closure. The diameter is exactly $\sqrt d\,uz$. By \eqref{finitetrim} all these shapes obey \eqref{subsets21}.

\subsection{Assembly and proof of Theorem~\ref{continuousmain}}
Use the copying rule of Appendix~\ref{bands} with the strengthened grids of Section~\ref{oneprofile}. Interleave the fresh main and auxiliary entries with the choices \eqref{floormask} for main occurrences already present. A finite round contains finitely many grid descriptions, including for a continuum of crops of the same entry. At each round one can schedule one new task from a countable list by diagonal enumeration. For example, number the parent occurrences in order of creation, number the dyadic templates for each, and give a triple of parent, template and repetition its turn by increasing sum of the indices among available tasks. Alternate these tasks with the fresh main and auxiliary entries. Thus every fixed physical parent has every required repetition. At a new task use $H$ below all earlier fine lengths, choose $H/u$ and $e$ tending to zero and $L$ tending to infinity with the fresh round, and choose the mesh last. Dyadic alignment is possible at each assigned physical side. All tests needed at that entry are finite at fixed parameters and can be imposed with an arbitrarily small mesh. Append the two simultaneous copies of the enlarged finite list, including each variant together with its parent, taking the factors extreme enough to preserve disjoint grid ranges, the main gaps and the size conditions as before. In particular copies of old masks retain their original errors. All grids, including the grids of \eqref{floormask}, have disjoint physical ranges. The fixed-depth applications of Lemma~\ref{gridnear} below group copies with the fresh entry of the corresponding mask.

Both bases contain all ordinary cubes, all the auxiliary shapes just specified and the variants \eqref{floormask}, with all their translations. Adjoin the full main parents to $\B_-$. The recovery proof for \eqref{floormask} gives equality of the indicator operators for each restriction. The simultaneous contractions and enlargements give recurrence and the two one-sided halo equalities by finite exhaustion.

The unrestricted upper bound $\Phi(t)\le tL_t$ for $t>1$ follows from the finite-list proof of Theorem~\ref{allheights}. Indeed all main variants satisfy \eqref{bandvariants} and every auxiliary member satisfies \eqref{subsets21}. The proof uses the disjoint ranges for the parent and auxiliary grids only, and no lower requirement on the number of available levels, sides or subsets. For $t>s_0$, in particular for $t=T$, fix $s_0<s<t$ rational and a diameter $r>0$. The test on $uC$ at that diameter works for every sufficiently small tolerance of the sequence for $s$, since
\[
                  t(1-\epsilon/10)>s(1+61\epsilon).
\]
Every point of the middle cube off the grid faces lies in a private cell retained by some choice or in a common cell retained by every choice. The corresponding crop contains that point. Thus the ratio is at least $(1-4\sigma)^d/((1+\epsilon/10)p_s)$. Letting the tolerance decrease to zero and $s$ increase to $t$ proves \eqref{continuousprofile} at these heights. The unrestricted estimate and the cubes give density. The native cost is comparable to $w$ globally by the formula at infinity and monotonicity. The modular bound in Section~\ref{oneprofile} applies unchanged to the reduced common family. The unmarked full parents at shrinking fresh sides still supply the tiled divergence witness there. This proves the two differentiation assertions.

\smallskip\noindent\emph{The right limit.}
We estimate the union outside $E$ on finite lists active at density $1-\delta$, uniformly for $0<|E|<\infty$. Cubes are covered by \eqref{boxnear}. On the auxiliary tail pass to the uncropped $uS_{l,j'}$. Its missing measure is at most
\[
             \big((1+61\epsilon)\delta q_s+4d\sigma\big)u^d
                       \lesssim_T(\delta+\epsilon)\kappa_l u^d .
\]
For each of the fixed $K$ choices use Lemma~\ref{gridnear} in dimension $d$, first taking the tail late enough and then $\delta$ small. For the finitely many earlier entries and all their copies the lower bound $1/(4m)$ on every constituent side gives a finite uniform box comparison even over the continuum of crops. Thus the auxiliary excess is $o(|E|)$.

For the main tail at depths $D\ge D_0$, pass to the full parents at deficit $\delta+1/D_0$ by \eqref{bandvariants}. In dimension one use Lemma~\ref{gridnear} directly with the ordinary reserves inside the full labels. In higher dimensions take good horizontal sections at deficit $\sqrt{\delta+1/D_0}$ as in the proof of Theorem~\ref{jumpthm}. Lemma~\ref{gridnear} and $|G_{ir}|\lesssim\kappa_v$ control the excess on these sections. Include the slice input itself before integrating, then use the transverse interval estimates of that proof. Consequently any prescribed excess tolerance can be met by taking $D_0$ large and then $\delta$ small. The grid errors tend to zero with the fresh depth, uniformly over copies.

Below $D_0$ there are only finitely many normalized main parents, since there are no extra marked grids. The full parents are handled by \eqref{boxnear}. For each fixed normalized parent $R$ apply Lemma~\ref{gridnear} in dimension $d$ with the positive weight $\kappa$ of \eqref{floormask} and $A=1/\kappa$. The tail of its masks has arbitrarily small excess, and the finite initial masks are again fixed finite unions of boxes up to scaling. Summing the finite number of estimates and exhausting the open output proves $\Phi(1+)=1$. Finally, for each nonempty restriction the cube of any one permitted diameter gives $\Phi_I(t)\ge1$, and $\Phi_I\le\Phi$. This proves the asserted uniform limit.\hfill$\square$

\begin{remark}[The order of the quantifiers]\label{limitquant}
For the minimum problem with equality required only on $[T,\infty)$ the minimum is one and is attained for every $T>1$. This remains true for any set of required heights bounded away from one. This argument alone leaves the all-height minimum undecided. In fact these particular witnesses have no uniform continuity estimate at one as $T\downarrow1$. With $N$ fixed, their values at $t=T$ equal $TL_T\to L_1>1$. Also $\lambda_0$ tends to zero. An exhaustion by height intervals alone cannot pass the right-limit estimate to a single pair. Sections~\ref{allcontinuous}--\ref{assemblysection} use a different common profile near one.
\end{remark}

\newpage
\section{Interpolation and a necessary lower bound at one}\label{heightobstruction}

Pairs of translates force an infinite right derivative at one for the continuous profile of Theorem~\ref{everycontinuous}. We first interpolate between prescribed heights.

\subsection{Changing the density on a finite list}

\begin{proposition}[Interpolation of reciprocal halos]\label{recipinterp}
Let $\mathcal A$ be a nonempty family of bounded nonempty open subsets of $\R^d$ with finite halo at every $t>1$. Put
\[
                 P(\alpha)=1/\Phi_{\mathcal A}(1/\alpha)
                              \qquad(0<\alpha<1).
\]
For $0<\beta<\alpha<1$,
\begin{equation*}\tag{5.a}\label{recipslope}
 \frac{\alpha-\beta}{\alpha}P(\alpha)
 \le P(\alpha)-P(\beta)
 \le \frac{\alpha-\beta}{1-\beta}\big(1-P(\beta)\big).
\end{equation*}
Both $P$ and $\Phi_{\mathcal A}$ are locally Lipschitz on their respective open intervals, uniformly over all nonempty subfamilies of $\mathcal A$.
\end{proposition}
\begin{proof}
At density $\alpha$, $P(\alpha)$ is the infimum of $|E|/|U|$ over nonempty finite lists of active members with union $U$ and measurable $E\subset U$. Indeed the open output can be exhausted by finite subunions, and restriction to each subunion preserves the listed averages. Testing subsets of a single member of relative measure tending to $\alpha$ from above gives $P(\alpha)\le\alpha$.

On a list active at $\alpha$, retain a fraction $\beta/\alpha$ of $E$ on each atom of the finite partition of $U$ by membership in the listed sets. This is possible by nonatomicity. Each new average strictly exceeds $\beta$, giving $P(\beta)\le(\beta/\alpha)P(\alpha)$. Conversely start from a list active at $\beta$. On each atom add to $E$ the fraction $q=(\alpha-\beta)/(1-\beta)$ of its complement in that atom. Each original average $a>\beta$ becomes $a+q(1-a)>\alpha$. Taking infima gives $P(\alpha)\le P(\beta)+q(1-P(\beta))$, proving \eqref{recipslope}. Its upper bound gives a common Lipschitz constant on compact density intervals. For any nonempty subfamily with halo $\Psi$ and $1<a\le s<t\le b$, it also gives
\[
 0\le\Psi(t)-\Psi(s)
 \le \frac{t-s}{s(t-1)}\Psi(s)(\Psi(t)-1)
 \le \frac{\Phi_{\mathcal A}(b)^2}{a(a-1)}(t-s).
\]
\end{proof}

For the pair in Theorem~\ref{continuousmain}, the uniform limit in \eqref{continuousprofile} at $\Phi_I(1)=1$ gives equicontinuity up to one on compact intervals. Every nonempty restriction satisfies, for $1<t<T$,
\begin{equation*}\tag{5.b}\label{chordheight}
 \Phi_I(t)\ge
 \left[1-\frac{1-1/(T L_T)}{1-1/T}(1-1/t)\right]^{-1}.
\end{equation*}
Indeed insert $\alpha=1/t$ and $\beta=1/T$ in the upper bound of \eqref{recipslope} and use \eqref{continuousprofile} at $T$.

\subsection{A lower bound from pairs of translates}

\begin{theorem}[A necessary rate at the lower endpoint]\label{lowerrate}
Let $\mathcal A$ be a translation-invariant family of bounded nonempty open sets in $\R^d$ with finite halo at each $t>1$. Suppose $M_{\mathcal A}$ fails weak type $(1,1)$. Then for $0<\delta<\varepsilon<1$,
\begin{equation*}\tag{5.c}\label{ratetrans}
 \Phi_{\mathcal A}\big((1-\delta)^{-1}\big)
   \ge \frac{1-(\delta/\varepsilon)^{(1+\varepsilon)/(1-\varepsilon)}}
            {1-\delta/\varepsilon}.
\end{equation*}
Consequently
\begin{equation*}\tag{5.d}\label{rateinf}
 \liminf_{\delta\downarrow0}
  \frac{\Phi_{\mathcal A}((1-\delta)^{-1})-1}
       {\delta\log(1/\delta)}\ge2 .
\end{equation*}
No hypothesis about the presence of arbitrarily small sets is needed.
\end{theorem}

\begin{proof}
Write $c=1-\varepsilon$, $b=1+\varepsilon$, and fix
$\tau>c^{-1}\log(\varepsilon/\delta)$. For each $\eta>0$ choose $G_1,\ldots,G_m\in\mathcal A$ satisfying \eqref{translist}. We recall why the covering argument of Theorem~\ref{transgap} applies to this family. Write $c_G(z)=|G\cap(G+z)|$. A single set suffices if $\inf_G |G|^{-3}\int c_G^2=0$. Otherwise one can use arbitrarily long lists satisfying
\[
 \sup_z|G_i\cap(G_j+z)|\le\gamma\min(|G_i|,|G_j|)\quad(i\ne j)
\]
for any $0<\gamma<1$. Indeed if the lengths were bounded by $m_0$ for some $\gamma$, the sumset estimate there would give $|G+G-G|\lesssim |G|$ uniformly. Selection in decreasing volume would give multiplicity at most $m_0$ and the two halo estimates there would bound the volume charged to each retained $G$ by $C|G|$. This implies weak type $(1,1)$ by finite exhaustion, using no shrinking hypothesis. For the long lists the left side of \eqref{translist} is at most $\gamma+1/m$ by the squared intersection formula in that proof.

For each $i$ choose $z_i$ so that
\[
 H_i=G_i\cap(G_i+z_i),\qquad O_i=G_i\cup(G_i+z_i),\qquad
 |H_i|=c|G_i|,\quad |O_i|=b|G_i|.
\]
This follows from continuity of $c_{G_i}(z)=|G_i\cap(G_i+z)|$, its value at zero and its vanishing for large $|z|$. Only the two constituent translates must be members of the family. The input will use the intersections, and the output will include a union whenever both constituents are active.

\smallskip\noindent\emph{Finite integration over centers.}
Choose $D$ with $O_i\subset[-D,D]^d$ for all $i$. For $L>2D$ put
\[
 Q=[-L,L]^d,\quad Q_+=[-L-D,L+D]^d,\quad
 Q'=[-L+D,L-D]^d,\quad Q''=[-L+2D,L-2D]^d.
\]
Write $V=|Q_+|$ and take $n_i=\lfloor\tau V/(m|G_i|)\rfloor$ centers $y_{ia}$ of type $i$, $1\le a\le n_i$. Denote by $\langle\cdot\rangle$ integration in all these coordinates with the product of the measures $dy_{ia}/V$ on $Q_+$. All finite unions and tests below are measurable in the centers by Fubini. Set
\[
 E=Q\cap\bigcup_{i,a}(y_{ia}+H_i),\qquad
 U=\bigcup_{i,a:\,y_{ia}\in Q'}(y_{ia}+O_i).
\]
For $x\in Q$ the centers placing $x$ in $y+H_i$ form $x-H_i\subset Q_+$. Similarly $x-O_i\subset Q'$ when $x\in Q''$. Multiplying the elementary integrals of the uncovered indicators gives, with the finite list fixed,
\[
 \begin{aligned}
 \frac{\langle |E|\rangle}{|Q|}
 &=1-\prod_i(1-c|G_i|/V)^{n_i}\longrightarrow 1-e^{-\tau c},\\
 \frac{\langle |U|\rangle}{|Q|}
 &\ge \frac{|Q''|}{|Q|}
        \left[1-\prod_i(1-b|G_i|/V)^{n_i}\right]
                  \longrightarrow 1-e^{-\tau b}
 \end{aligned}
\]
as $L\to\infty$, where the second limit refers to the lower bound.

\smallskip\noindent\emph{Controlling the missing fraction on each constituent.}
Take $L$ large enough that every $n_i\ge1$. Fix one center $y_{ia}=y\in Q'$ and integrate in all other coordinates, writing $\langle\cdot\rangle_*$ for this integral. For either $A=y+G_i$ or $A=y+z_i+G_i$ put $F=|A\setminus E|/|G_i|$. Since $A\subset Q$ and $y+H_i$ is included, only $A\setminus(y+H_i)$ can contribute. Its measure is $\varepsilon|G_i|$. Thus
\[
 \langle F\rangle_*=
 \varepsilon\prod_j(1-c|G_j|/V)^{n_j-\ind_{\{j=i\}}}
                         \longrightarrow\varepsilon e^{-\tau c}<\delta .
\]
For $x,x'$ in this remaining portion, the integral of the indicator that a single other center of type $j$ misses both points with its translate of $H_j$ is
\[
       1-2|H_j|/V+c_{H_j}(x-x')/V .
\]
Subtracting the product $(1-|H_j|/V)^2$ gives
\[
 \frac{c_{H_j}(x-x')}{V}-\frac{|H_j|^2}{V^2}
 \le \frac{c_{G_j}(x-x')}{V}.
\]
The difference may be negative.

\pagebreak[4]\noindent\emph{Variance bound.}
Telescoping the products over all other centers multiplies each difference by a number in $[0,1]$. The covariance of the two uncovered indicators is therefore at most $\sum_j n_j c_{G_j}(x-x')/V$. Integrate this nonnegative upper bound over the larger set $A\times A$. Since $A$ is a translate of $G_i$, we have
\[
 \int_{A\times A} c_{G_j}(x-x')\,dx\,dx'
 =\int_{\R^d} c_{G_i}(z)c_{G_j}(z)\,dz.
\]
Using $n_j/V\le\tau/(m|G_j|)$ and \eqref{translist} gives
\[
 \begin{aligned}
 \left\langle(F-\langle F\rangle_*)^2\right\rangle_*
 &\le \sum_j\frac{n_j}{V|G_i|^2}
          \int_{\R^d} c_{G_i}(z)c_{G_j}(z)\,dz\\
 &\le\frac{\tau}{m}\sum_j
  \frac{\int_{\R^d} c_{G_i}(z)c_{G_j}(z)\,dz}{|G_i|^2|G_j|}
 \le\tau\eta .
 \end{aligned}
\]
The estimate is uniform in the fixed interior center.

\smallskip\noindent\emph{Recovering the union.}
Put $h=(\delta-\varepsilon e^{-\tau c})/2>0$. For $L$ sufficiently large, all the finitely many means above are at most $\delta-h$. On $\{F\ge\delta\}$ the squared deviation is at least $h^2$. Thus the integral of the failure indicator for either constituent is at most $\tau\eta/h^2$, and for failure of at least one it is at most $2\tau\eta/h^2$. Keep the union of the pairs with centers in $Q'$ for which both constituents succeed. Its loss relative to $U$ is bounded by the sum of the volumes of the discarded pairs. The integral of this sum is at most
\[
    (2\tau\eta/h^2)\sum_i n_i b|G_i|
                             \le 2b\tau^2\eta V/h^2 .
\]
For every choice of centers the union of the remaining pairs lies in the output at density $1-\delta$. If $|E|=0$, no pair can be active. Applying the halo inequality to the retained union and integrating gives
\[
 \langle |U|\rangle-2b\tau^2\eta V/h^2
     \le\Phi_{\mathcal A}((1-\delta)^{-1})\langle |E|\rangle .
\]
Divide by $|Q|$ and let $L\to\infty$ with the list fixed, so $V/|Q|\to1$. Next let $\eta\downarrow0$, keeping $\tau$ and hence $h>0$ fixed. This gives $\Phi_{\mathcal A}((1-\delta)^{-1})\ge(1-e^{-\tau b})/(1-e^{-\tau c})$. Finally decrease $\tau$ to $c^{-1}\log(\varepsilon/\delta)$ to obtain \eqref{ratetrans}.

For \eqref{rateinf} set $x=\log(1/\delta)$, $\varepsilon=x^{-2}$ and $a=\delta/\varepsilon$. These choices give $\delta<\varepsilon<1$ for all sufficiently large $x$. Then $\log(1/a)=x-2\log x\sim x$ and $y=2\varepsilon\log(1/a)/(1-\varepsilon)\to0$. The right side of \eqref{ratetrans} minus one equals
\[
                  \frac{a(1-e^{-y})}{1-a}\sim2\delta x .
\]
This proves the asserted lower limit.
\end{proof}

\begin{corollary}[Uniformity in the diameter restriction]\label{uniformlowerrate}
For the pair of Theorem~\ref{continuousmain} one has
\[
 \liminf_{t\downarrow1}\inf_{\varnothing\ne I\subseteq(0,\infty)}
             \frac{\Phi_I(t)-1}{(t-1)\log(1/(t-1))}\ge2 .
\]
The same bound holds whenever all nonempty restrictions are translation-invariant with finite halos and $\Phi_I(t)/t\to\infty$ for each $I$. In particular no continuous solution of the all-height problem can have $\Phi(t)-1=O(t-1)$ near one.
\end{corollary}
\begin{proof}
The pair satisfies the more general hypotheses by \eqref{continuousprofile}. For each fixed restriction a weak type $(1,1)$ bound would force $\Phi_I(t)\le C_I t$ by testing indicators. Thus \eqref{ratetrans} applies separately to each $I$. Its right side and the choice $\varepsilon=(\log(1/\delta))^{-2}$ are independent of $I$. Take the infimum before passing to the lower limit, using $\delta=1-1/t\sim t-1$.
\end{proof}

\newpage
\section{A continuous common halo at every height and diameter}\label{allcontinuous}

We use $\delta=1-1/t$ to measure the deficit from density one. In this section $p^*(\delta)=1/(tL_t)$ and $q^*(\delta)=1/L_t$ denote the old profile parameters from \eqref{profileformula}, even at $\delta=0$. Subscripts on the starred functions indicate heights, so $p_s^*=p^*(1-1/s)$ and $q_s^*=q^*(1-1/s)$. Outside a short interval of deficits we keep that formula. Inside it we will choose the inverse $\delta=g(r)$, where $r=1-p(\delta)$, with a small derivative and a large logarithmic derivative.

\begin{theorem}[Continuous coincidence]\label{everycontinuous}
In each finite dimension $d\ge1$ there are two recurrent translation-invariant Busemann--Feller density bases $\B_0\subset\B_-$ of finite unions of open boxes, satisfying the indicator identity \eqref{bandidentity} for this pair at every point and every diameter restriction. There is a single increasing continuous function $\Psi$ on $[1,\infty)$ such that
\[
 \Phi_{\B_0,I}(t)=\Phi_{\B_-,I}(t)=\Psi(t)
      \quad(t>1,\ \varnothing\ne I\subseteq(0,\infty)),\qquad
 \Psi(1)=1,\qquad
 \Psi(t)\sim 2^d\,\frac{t\log t}{\log\log t}.
\]
Moreover $\Psi(t)=tL_t$ above a fixed height greater than one. The first basis differentiates the common native class. For the second there is a compactly supported nonnegative function in this class with infinite upper derivative everywhere on $[0,1]^d$. Consequently $j_d=1$ and the value is attained.
\end{theorem}

The test giving the lower bound uses a common set of relative volume $p$ in a cube. Each member adds a small private part to this set. By varying the label we cover almost the whole cube at a prescribed diameter. The difficulty in the reverse inequality is that several translated cubes may use the same input. A bound by a constant times $1/p$, even with constant tending to one, would lose the exact identity.

We account for this reuse in two steps. At large heights we preserve the margins of the dual estimate in Section~\ref{oneprofile}. Near one, we first select groups with many distinct labels. Section~\ref{packetsection} proves that the input inside their union $V$ exceeds $p|V|$ by enough to control both the omitted groups and the members crossing its boundary. Groups with few labels are then handled by the quantitative grid estimate. Section~\ref{assemblysection} chooses the inverse curve and the grids together, so that these arguments apply at every positive deficit to the same pair.

\subsection{The two parts of the profile}
Fix $N$ sufficiently large in terms of $d$ as in Section~\ref{oneprofile}. In estimates near one constants may depend on this fixed $N$. Put
\[
 a_*=\sqrt{p^*(0)},\qquad \kappa=\exp(-N^5),\qquad
 p_{\min}=p^*(1/2)>0.
\]
Use a small $\delta_0\in(0,1/10)$ and put
\begin{equation*}\tag{6.a}\label{gluedprofile}
 p(\delta)=1-r(\delta),\quad q(\delta)=p(\delta)/(1-\delta),
 \qquad p=p^*\ \text{on }[\delta_0,1),\quad p(0)=1 .
\end{equation*}
We will have $p\ge p^*$, $r$ strictly increasing and continuous, and $r(z)\ge 4z$ for $0<z\le\delta_0$. These conditions will follow from the inverse construction in Section~\ref{assemblysection}. The desired halo is $1/p(1-1/t)$. The symbol $\Psi$ in Theorem~\ref{everycontinuous} names this halo. Its use for a conjugate function in Appendix~\ref{dual} is local to that appendix and the energy formulas. The profile is defined successively using the earlier grids. It replaces the jump in the old formula by a continuous increase from one. The old large-height formula is retained exactly for $t\ge(1-\delta_0)^{-1}$.

Use the main stages, variants, unmarked parents and cubes of Section~\ref{continuous}, with the same placement and copying rules. Keep the auxiliary stages of that section for rational $s\ge2$, using a fixed positive lower bound for the fractions of private symbols retained there (one can use $\lambda_0=1/4$). Call these families together the old members. For the remaining auxiliary stages take a countable dense set of parameters $0<z<1/2$, with $s=(1-z)^{-1}$. We describe an entry with $p_s=p(z)$, $q_s=q(z)$, $r_s=1-p_s$. In particular $q_s-p_s=zq_s$, $q_s<1$ and $p_s\ge p_{\min}$. Write $\ell_s=p_s/p_s^*=q_s/q_s^*\ge1$.

\subsection{Arrays at the new entries}\label{newarrays}
Use tolerances $\epsilon\downarrow0$ at each parameter, always smaller than $10^{-6}$, $z/1000$ and $(q_s^*)^2$. Use finitely many dyadic rational sides per tolerance as in Section~\ref{continuous}, covering increasing compact diameter ranges by the intervals with $\sigma=\epsilon q_s/(100d)$. All estimates below allow further decreases in the tolerance before choosing the sides. The grid notation is that of Section~\ref{oneprofile}, with coarse length $H$, physical side $u$, mesh $\Delta=u/m$, fine length $h=\Delta/L$ and dyadic powers $H,\Delta,h$. We may make $H/u$ arbitrarily small, $L$ arbitrarily large and then $\Delta$ arbitrarily small. The physical intervals $[h,H]$ of distinct occurrences are disjoint, including after copying. We take $H/u\le1/100$ and $L\ge100$. Require $(1+22/m)^d\le1+\epsilon$ and $1/m<\sigma/10$ as well.

In the unit cube choose a common symbol of mean mass $p_s$. When $p_s\ge a_*$ give it that weight everywhere. For $p_s<a_*$ give it weight $\kappa$ outside the central cube of volume $\zeta_s=\eta_s^4$ of Section~\ref{oneprofile}, and weight
\[
          \kappa+(p_s-\kappa)/\zeta'
\]
on the cells wholly inside that central cube, of total volume $\zeta'$. Take the mesh small enough that $\zeta'\ge\zeta_s/2$. Since $x_s=N+O(1)$, we have $\kappa\ll p_{\min}$ and $a_*/\zeta_s=o(1)$ as $N$ increases. Thus all common weights are at least $\kappa$, at most $1-c r_s$ for an absolute $c>0$, and in the latter case at most $2p_s/\zeta_s$. In the case $p_s<a_*$ the boundary cells not wholly inside the central cube also receive weight $\kappa$. Write $C$ for the open union of the common cells, and denote the common weight at a site $k$ by $\pi(k)$.

For the other cells use
\[
            w_s=(z+60\epsilon)q_s,\qquad n_s=\lceil r_s/w_s\rceil .
\]
For $z\le\delta_0$ we have $z+60\epsilon\le 1.06z\le 1.06r_s/4$ and $q_s<1$. For $z>\delta_0$ we have $q_s=q_s^*\ll1$ and $r_s\ge1/2$. Thus $w_s<r_s$ and $w_s/r_s\lesssim q_s$ throughout. As in the circular construction of Section~\ref{continuous}, use $n_s$ equally spaced arcs of length $w_s/r_s$ on the unit circle. Give the joint membership patterns the lengths of their atoms, conditional on the cell being private. Since $1\le n_s w_s/r_s<2$, every private cell carries one or two labels, and the private set $U_l$ of each label has mean volume $w_s$. Let $R_l=C\cup U_l$. Impose
\begin{equation*}\tag{6.b}\label{newmass}
  \big||C|-p_s\big|\le e p_s,\qquad
    (1+59\epsilon)q_s<|R_l|<(1+61\epsilon)q_s ,
\end{equation*}
where $e>0$ can be arbitrarily small. Include these full regions and their crops exactly as in Section~\ref{continuous}, using the diagonal displacement tests on $U_l$, with endpoints in the closed middle halves of their cells. All members have volume above $(1+58\epsilon)q_s$ in normalized coordinates. In particular the coefficient of $\epsilon$ leaves room for enlargements of enclosing cubes. All members contain $C$ except possibly for its part in the exterior strip of volume at most $4d\sigma$. We will account for that strip explicitly since $C$ can meet the boundary.

Write $M=H/\Delta$. Impose the following additional finite comparisons. In the nonperiodic tests the common symbol is read without its reserve refinement. The other symbols are the joint private patterns. In particular a request for a private label is the sum of the distinct pattern indicators carrying it.
\begin{enumerate}
\item Inside the common symbol reserve a sub-symbol of constant weight $\kappa/2$ and impose the periodic tests of Lemma~\ref{gridnear} on this one symbol.
\item On windows of $(H/\Delta)^d$ sites, with arbitrary distinct offsets and zero extension, impose the upper product comparisons of Section~\ref{oneprofile} through order $\lceil(1+x_s+L_s+n_s)^{12}\rceil$ on the full symbol (including the private membership pattern). Use comparison factor two and a separate upper weight for each symbol, equal to its largest site weight or an upper bound for it. For the common symbol on windows outside the central cube in the case $p_s<a_*$ we may use $\kappa$ instead. Here the latter test requires that the translated window for this request miss the central cells. For a private pattern of conditional length $\tau$, use $\tau$ as upper weight since its actual weight is $(1-\pi(k))\tau$. The sum of the upper weights for patterns containing any one label is $w_s/r_s$.
\item On every such window contained in the grid impose absolute errors at most $e$ from the finite model means for common and noncommon indicators and for any pair of these indicators at distinct offsets whose two windows lie inside the grid. In particular a common request at one offset and a noncommon request at another have mean at least $c\kappa r_s$ before the error. Use $e$ as small as needed in terms of the entry.
\end{enumerate}
Take the product of the finite site weights and split the common weight to obtain the reserve. This preserves every previous marginal. In particular the periodic extension is used only for the reserve tests. In a nonperiodic product we extend the indicator of each requested symbol by zero. Outside the physical array this applies also to the noncommon indicator. The mean of $|R_l|$ is $p_s+w_s=(1+60\epsilon)q_s$. At distinct sites the joint mean is the product of the corresponding local weights. In the periodic reserve tests incongruent offsets use distinct sites. The model means in the last test are averages of these local weights, allowing them to vary across the window.

Fix the entry, $e,L,H/u$ and the order of comparison before increasing $m$. The number of nontrivial tests is polynomial in $m$, since a nonzero request must meet the grid, or is indexed modulo $m$ in a periodic test. Positive upper products are bounded below at this fixed entry, and zero ones are automatic. Each normalized window count changes by $O(M^{-d})$ when one site is changed, with the constant allowed to depend on the order. The finite exponential estimate of Appendix~\ref{bands} then gives failure bounds $2\exp(-c M^{2d}/m^d)$ for any fixed positive errors, with $M/m=H/u$ fixed. For the displacement tests there are $\gtrsim_{\sigma,d}m^d$ candidate pairs for each displacement. Each site's weight for a specified private label is at least $c r_s w_s/r_s=cw_s$, and changing a site affects at most two pairs. These tests and the volume tests have failure bounds exponentially small in $m^d$. This proves the availability assertion.

For later use we record two elementary grid facts. In normalized volume estimates $O_d(\Delta/u)$ covers a fixed number of mesh layers along cube faces. A common indicator evaluated at an arbitrary translate can be integrated by fixing the phase $y$ in $x=\Delta(k+y)$ and using integer offsets in $k$. At a fixed phase every window of physical length $H$ in each coordinate reads $M^d$ sites, $M=H/\Delta$. If the window is not aligned to the mesh, the starting site can depend on the phase. The same observations hold for two readings at once.

\subsection{A geometric estimate for cube boundaries}\label{cubeedge}
Inside a cube $Q$ of side $u$, a union of cubes of side at least $u$ cuts out a union of at most $2^d$ coordinatewise monotone sets, one per corner. Indeed each interval of intersection reaches at least one end in its coordinate. The portion of $Q$ within distance $a$ of the relative boundary has volume $O_d(a u^{d-1})$ for $0<a\le u$. For a single monotone set this follows by translation by $2a$ in the inward and outward diagonal directions, bounding each successive coordinate difference by $4a u^{d-1}$ by sections and including the boundary strips of $Q$. The same estimate holds for the portion covered at least twice. Within each corner orientation the multiplicity superlevel sets are monotone. Across orientations use the union of the pairwise intersections of the one-fold sets and the two-fold sets of each orientation.

We apply these boundary estimates to finite cube families, assigning a cube that reaches several corners to just one of them. We can take the cubes open when testing membership and ignore faces in integrals. A point in the boundary layer of a Boolean combination belongs to a boundary layer of at least one of its constituent sets.

If cubes meeting $Q$ need only have side at least $b u$, $0<b<1$, subdivide $Q$ into equal cubes of side between $bu/2$ and $bu$. The corresponding bound is $O_d((a/(bu))|Q|)$, including subdivision boundaries. In particular if no cube of a family is contained in $Q$, the boundary layer in $Q$ of their union costs
\begin{equation*}\tag{6.c}\label{exposededge}
                       O_d(\sqrt{a/u})|Q| .
\end{equation*}
Take $b=\sqrt{a/u}$. Cubes of smaller side which meet $Q$ lie there in the outer strip of width $bu$. All these bounds remain true for finite Boolean combinations of a bounded number of the indicated sets, by adding boundary costs.

\subsection{Averaging representatives with nearly equal origins}\label{fractionsplit}
At one new occurrence choose $n$ distinct labels and one active member per label, with origins spanning at most $2\Delta$ in each coordinate. Choose one of their origins as reference. Round it down to the fine grid for the construction of the cube only, and pad the rounded side-$u$ cube by $11\Delta$ on each face. Separation tests always refer to the original, unrounded origins. The resulting cube $Q$ is fine-grid aligned, contains all the translated full parents and has volume $V\le(1+\epsilon)u^d$. Let $G$ be the mean of their full parent indicators, including the parts removed in any crops. For $n>C_d=2\cdot4^d$ there is a function $0\le\chi\le1$, supported in $Q$ and constant on fine cells, satisfying almost everywhere
\begin{equation*}\tag{6.d}\label{fracmajor}
 G\le a+(1-a)\chi\ \text{ on }Q,\qquad
 a=C_d/n<1,\qquad
 \left|\int_Q\chi-p_sV\right|\le\epsilon p_sV/10 .
\end{equation*}
We use the smallness conditions in \eqref{tiny} below, which are available before fixing the mesh.

Partition the phase cube in $x=\Delta(k+y)$ into bins of side $1/L$. The offset for origin $y_i$ is $\lceil y_i/\Delta-y\rceil$ componentwise. Bins where any offset changes in the interior have total phase fraction $\tau\le2dn/L$. Put $\chi=1$ on these bins within $Q$. In any other bin group the representatives by offset $b$, with fractions $A_b$. There are at most $4^d$ offsets. Write
\[
 m_b=\min(A_b,2/n),\qquad m_0=\sum_bm_b\le a,\qquad
 \chi=\sum_b\frac{A_b-m_b}{1-m_0}\ind_{\{*\}}(k-b)
\]
on this bin in $Q$, using zero extension and the common symbol $*$. A private site carries at most two labels, so the contribution at offset $b$ is at most $m_b$ there. A common site contributes $A_b$. This gives $G\le m_0+(1-m_0)\chi\le a+(1-a)\chi$. On bad bins the assertion follows from $G\le1$.

On each good bin the coefficients of $\chi$ sum to one and are independent of $k$. At fixed phase each offset contributes exactly $u^d|C|$ after summation with volume factor $\Delta^d$, since the translated parent is in $Q$. Thus the good-bin integral is $(1-\tau)u^d|C|$. The bad-bin integral lies between zero and $O_d(\tau)V$, by covering $Q$ with whole mesh cells. In particular
\[
 \left|V^{-1}\int_Q\chi-p_s\right|
 \le e p_s+C_d'\big(p_s\Delta/u+n_s/L\big).
\]
By \eqref{tiny}, the displayed error divided by $p_s$ is $O_d(\epsilon e^{-N^6}/p_{\min})$, since $\Delta\le H\le u$ and $r_s\le1$. This implies \eqref{fracmajor} since $p_s\ge p_{\min}\ge e^{-2N}$ for large $N$. The error here can be further decreased at fixed $\epsilon$.

Write $D=1-\chi$ on $Q$. On any side-$H$ cube inside $Q$ at distance at least $20\Delta$ from its faces, every reading lies in its own translated physical cube. The means of $\chi,D$ are at least $\kappa/2,c r_s/2$, respectively. In the uniform case they equal $p_s,r_s$ up to $O_d(e+n_s/L)$. For a second group at the same occurrence with reference origin separated from the first by more than $5\Delta$ in maximum norm, the mean of $D$ times its $\chi$ is at least $c\kappa r_s/2$ on a window having both clearances. The same lower bound holds for $D$ times one translated common indicator if its origin has that separation and the window lies in its physical cube.

Indeed, on phases good for both groups, $D$ is a convex combination of noncommon readings and the second $\chi$ of common readings. Every pair uses distinct offsets because the two representatives differ by more than $\Delta$ in some coordinate after allowing $2\Delta$ on either side. The tests in Section~\ref{newarrays} apply with the phase fixed. The omitted phase fraction is $O_d(n_s/L)$, and the errors are smaller than $c\kappa r_s/4$ in total by \eqref{tiny}. The one-indicator version uses just the first group's good phases. The same reasoning with one reading proves the mean bounds.

\subsection{The upper estimate away from one}\label{outsideupper}
We prove the unrestricted bound $tL_t$ whenever $\delta=1-1/t\ge\delta_0$. Use the parameters $x,\eta,\theta,\lambda,\alpha_t$ of Section~\ref{oneprofile} and its old target $p_t^*=q_t^*/t$. At each new entry require
\begin{equation*}\tag{6.e}\label{tiny}
      e+n_s/L+\sqrt{H/u}\le\epsilon r_s\exp(-N^6).
\end{equation*}
For a given $z$ and $\epsilon$ the number $n_s$ is fixed. We can first decrease $e,H/u$, increase $L$ and then decrease $\Delta$, retaining freedom to impose all subsequent grid requirements. All estimates as $N$ increases in this subsection are uniform in $\delta_0$ and in the list.

\smallskip\noindent\emph{Selection and assignment.}
Fix an input $E$ of positive finite measure and a finite list of active members, with union $U$. Use $Q_i=y_i+(0,u_i)^d$ for their physical cubes. Transfer new members with $p_s\ge a_*$ to the final ordinary cube stage. At the other new entries $p_s<a_*$, $x_s=N+O(1)$ and $q_s\ge q_s^*$. These entries are early or in range as defined in \eqref{scalerange}. In range, $x/(\log x)^3\le N+\log 2$ forces $x\le N^2$, so $p_t^*\ge e^{-2N^2}$.

Use the high selection of Section~\ref{highgroups} jointly for the old in-range auxiliary entries and the remaining in-range new ones. In decreasing physical side, exhaust the groups of span at most $2\Delta$ whose actual union outside the previously selected cubes has volume at least $(1-20\eta)u^d$. For new packets use the padding of Section~\ref{fractionsplit}. Each selected $Q_h$ contains its group and has $V_h=|Q_h|\le(1+\epsilon_h)u_h^d$. For a later packet $k$,
\[
 |Q_k\cap Q_h|\le (20\eta+\epsilon_k)u_k^d .
\]
Thus no central half meets another cube and multiplicity is at most $2^d$, by the intersection and orthant arguments in Section~\ref{highgroups}. Here $\epsilon_k\le(q_{s_k}^*)^2=o(\eta)$ in range. Let $D_h$ be the union of the coarse cells meeting the central quarter of $Q_h$. It lies in the central half. The sets $D_h$ are disjoint and each misses every other packet cube.

Assign $U\setminus\bigcup_h Q_h$ disjointly to its covering members, with total volume $W_0$, individual weights $w_i$ and fractions $\beta_i=w_i/u_i^d$. At a selected occurrence every positive-weight origin at that occurrence is farther than $8\Delta$ from the corresponding reference origin, hence farther than $6\Delta$ from every representative. Otherwise its physical cube was covered, even allowing the rounding by $h\le\Delta$. At each occurrence subject to selection, any group of remaining origins spanning at most $2\Delta$ has total fraction at most $1-20\eta$ by exhaustion.

Prune the low assignments with threshold $\eta^{-5}/2$ and dilates $20Q_i$ as in Section~\ref{highgroups}. Write $W$ for the retained weight. With $P_j$ the sum of retained fractions whose origins are within $5u_i$ of the current coarse cell of stage $j$, put $P=\sum_jP_j$ and $\mu_h=\esssup_{D_h}P$. We have
\[
 W_0-W\le 2\cdot50^d\eta^5 W_0,\qquad
 P\le\eta^{-5},\qquad \int P\le20^d W,\qquad
 \sum_h\mu_h V_h\lesssim_d W .
\]
Indeed each summand of $P$ is supported in $20Q_i$. If it meets $D_h$, the origin is within $6u_i$ of $D_h$ and some assigned point lies outside $Q_h$, so $u_h/4\le7u_i$ and $Q_h\subset80Q_i$. Bounded multiplicity gives the last bound. The extra ordinary stage has a dyadic coarse length below the preceding fine lengths and all its own sides.

\smallskip\noindent\emph{High charges and the two profile inequalities.}
Use Section~\ref{oneprofile} unchanged for the old packets. For each new packet the sweep of one full parent through a span $2\Delta$ has volume at most $3^d|R_l|u^d$. Hence there are $n\gtrsim_d1/q_s$ distinct labels by \eqref{newmass}. As $q_s=s p_s<2a_*$, we can use \eqref{fracmajor} on one representative per label. Set
\[
 v_s^*=(1+\alpha_t)q_t^*/q_s^*,\qquad
 v=v_s^*/\ell_s=(1+\alpha_t)q_t^*/q_s,\qquad F_h=vG .
\]
Then $va\lesssim_d q_t^*$, $v\le v_s^*\le1+O(1/N)<2$ since $s<2$, and
\[
 \int_E F_h\ge v(1+58\epsilon_h)q_s u_h^d/t
       \ge(1+20\epsilon_h)(1+\alpha_t)p_t^* V_h .
\]
Use $d_h=\lambda\mu_h/\theta$ for $v\ge1/2$ and zero otherwise. For these packets the profile bounds needed in the mixed estimate are
\begin{align*}
 p_s(v-1)_+ &\le\alpha_t p_t^*,\\
 p_s\exp\{-\theta(1-v)_+-\theta d_h+\lambda\mu_h\}
       &\lesssim p_t^* .
\end{align*}
The first follows from $p_sv=p_s^*v_s^*$ and $p_s\ge p_s^*$ by the tangent bound in Section~\ref{oneprofile}. For the second, first take $\ell_s\le4$. If $v\ge1/2$, compensation cancels $\lambda\mu_h$ and monotonicity in $v$ gives at most four times the old estimate. If $v_s^*<1/2$, the old saving $e^{-\eta x/4}$ absorbs $e^{\lambda\mu_h}$ since $\lambda\mu_h\le\theta\eta^{15}$. If $v<1/2\le v_s^*$, then $x_s/x\ge1/2-o(\eta)$ by the uniform comparison after \eqref{scalerange}. Consequently
\[
 \log(p_s/p_t^*)-\theta(1-v)_++\lambda\mu_h
 \le x-x_s+O(\log x)-\theta/2+\theta\eta^{15}
 \le -\eta x/4 .
\]
Finally for $\ell_s>4$, $p_s<a_*\le e^{-N/2}$ and
$v\le(1+o(1))x_s/(4x)$. The same logarithm is at most
\[
 -N/2+(1+o(1))x_s/4-(\eta-O(\eta^{15}))x+O(\log x),
\]
which is bounded above since $x_s=N+O(1)$ and $x\le N^2$. This proves both estimates.

\smallskip\noindent\emph{Low charges and the additional common request.}
We construct $0\le Z_j\le Y_j$ so that for $Z=\sum_j Z_j$, $Y=\sum_jY_j$,
\[
 \int_E Z\ge(1+\eta^3)p_t^* W,\qquad
 \langle e^{\theta Y_j}\rangle_j\le e^{\lambda P_j},
\]
with $Y_j$ constant on fine cells and $\langle\cdot\rangle_j$ denoting coarse-cell means. For old occurrences use Lemma~\ref{lem:maincharge} on the full main parents and their admissible variants, and the auxiliary estimates of Section~\ref{oneprofile} on the old auxiliary members. For a main variant this uses its parent grid. The independent mask grid is unnecessary here.

For transferred members add $(1+\eta^3)(q_t^*/a_*)\beta_i\ind_{Q_i}$ to the final ordinary charge, using the same coefficient times the corresponding summand of $P_j$ as majorant. Their actual volume is at least $a_*u_i^d$. The ordinary cubes use the coefficient $(1+\eta^3)q_t^*$. Both coefficients are $o(\eta^{20})$. Indeed $a_*^{-1}\le e^{N/2}N^{O(1)}$, and \eqref{profileformula} gives
\[
 q_t^*/a_*\lesssim_d
 e^{-N/2}N^{O(1)}\frac{(\log x)^2}{x\log N}=o(\eta^{20})
 \qquad(x\ge N),
\]
uniformly since $(\log x)^2(\log\log x)^{1/5}/x$ is eventually decreasing.

For the remaining new low members put
\[
 c_s=(1+2\eta^3)q_t^*/q_s,\qquad
 Z_j=c_s\sum_i\beta_i\ind_{y_i+uR_{l_i}} .
\]
The integral claim follows from activity and the cropped volume bound. At early entries $Y_j=c_sP_j$ suffices since $c_s\le(1+2\eta^3)L_s/L_t=o(\eta^{20})$.

For an in-range entry form $Y_j$ on each coarse cell by summing the readings at every possible offset in each phase bin as in \eqref{binexp}, keeping the origins counted by $P_j$ there. Each origin uses at most $2^d$ offsets. Denote the reading at offset $b$ on symbol $\omega$ by $f_b(\omega)$. At one offset the origins span at most $(1+1/L)\Delta$ per coordinate. For a single label their assigned fractions sum to at most $(2+1/L)^d|R_l|$ by the sweep. A private pattern carries at most two labels, so
\[
 \max_{b,\ \omega\ {\rm private}} f_b(\omega)\lesssim_d c_s q_s,\qquad
 \sum_b\sum_{\omega\ {\rm private}}\pi_\omega f_b(\omega)
 \le 2^dc_s (w_s/r_s)P_j\lesssim_d q_t^*P_j ,
\]
where $\pi_\omega$ are the upper weights. The first bound times $\theta$ is $O_d(N^2 e^{-N})$. For the common symbol the group bound gives
\[
 \theta f_b(*)\le \theta c_s(1-20\eta)\le(1-10\eta)x_s,
 \qquad
 c_s\pi_*=(1+2\eta^3)\frac{L_s}{L_t}\frac{2p_s^*}{\zeta_s},
 \quad \pi_*=\frac{2p_s}{\zeta_s}.
\]
Here $c_s$ equals the old coefficient divided by $\ell_s$. Using $e^z-1\le ze^z$ for $z\ge0$ and summing over offsets gives
\[
 \sum_b\sum_\omega\pi_\omega(e^{\theta f_b(\omega)}-1)
 \lesssim_d \theta\left(q_t^*+
            \frac{L_s}{L_t\zeta_s}e^{-10\eta x_s}\right)P_j
 =o(\lambda)P_j .
\]
The argument for \eqref{binexp} therefore applies with these weights. In detail, $\theta Y_j\le 2^d\theta c_sP_j=O_d(N^2\eta^{-5})$, smaller than a quarter of the test order for large $N$. Truncate one order short, merge equal offsets before expanding in symbols, and apply the positive product comparisons. The factor four from truncation and comparison is absorbed by the $o(\lambda)$ bound as in \eqref{binexp}. With one additional distinct common request the bound for the mean of $e^{\theta Y_j}-1$ becomes $\pi_*(e^{\lambda P_j}-1)$, and the request alone has mean at most $2\pi_*$. We can replace this extra $\pi_*$ by $\kappa$ when the extra window misses the central cells.

All representative offsets on good bins are distinct from the low offsets by the $6\Delta$ separation. Every translated central cell of a representative lies inside the central quarter of $Q_h$, even allowing a mesh of uncertainty, since $\zeta_s^{1/d}=o(1)$. Consequently on any coarse cell outside $D_h$ the extra request uses the weight $\kappa$. On $D_h$ convex averaging of the good-bin requests, and the ordinary estimate on the bad bins of fraction at most $2dn_s/L$, give
\[
 \langle\chi_h\rangle_j\le b_h p_s,\qquad
 \langle\chi_h(e^{\theta Y_j}-1)\rangle_j
 \le b_h p_s(e^{\lambda P_j}-1),\qquad b_h=5/\zeta_s\lesssim\eta^{-5}.
\]
Here and below $\chi_h$ is the function from \eqref{fracmajor} for new packets. The corresponding bounds for old packets use the old $\chi_h$ supported in $D_h$.

\smallskip\noindent\emph{Separating the mass outside the central sets.}
We adapt the proof of Lemma~\ref{lem:mixedcharge}, since the new $\chi_h$ need not be supported in $D_h$. Write $v_h=v$ for each new packet and $v_h=v_s^*$ for each old one, using the corresponding $d_h$ in both cases. Set
\[
 A_h=1-d_h/v_h,\qquad
 F=Z+\sum_h A_h F_h,\qquad
 \xi_h=\chi_h\ind_{Q_h\setminus D_h},\qquad
 O=\{x:\textstyle\sum_h\ind_{Q_h}(x)\ge2\}.
\]
Thus $\xi_h=0$ on old packets. Let $R_*$ be a bound $C_d q_t^*$ for the sum of the private endpoint bounds at any point, using bounded multiplicity. We have
\begin{align*}
 (F-1)_+\le {}&(Y+R_*-1)_+
   +\sum_h\chi_h(v_h-1)_+\\
 &+\sum_h\ind_{D_h}\chi_h\big(Y-(1-v_h)_+-d_h\big)_+
     +\mathcal R .
\end{align*}
Here each packet satisfies $F_h\le R_h(1-\chi_h)+v_h\chi_h$ on its cube, with $R_h\lesssim_d q_t^*$ by \eqref{fracmajor} or the old construction. On $D_h$ take $\mathcal R=0$ by the convexity argument in the lemma. On a uniquely covered point outside $D_h$ take $\mathcal R=\xi_h\min(Y,2)$. Indeed for a new packet the common endpoint satisfies both
\[
 (Y+v_h-1)_+\le(v_h-1)_++Y,\qquad
 (Y+v_h-1)_+\le (Y+R_*-1)_++2
\]
since $v_h\le2$. Interpolating with the private endpoint gives the stated remainder. For an old packet $\xi_h=0$. On $O$ take $\mathcal R=2\sum_h\xi_h$ by the Lipschitz bound, since the old packets have no common contribution there. Elsewhere take zero.

The attenuation costs $O_d(p_t^*\eta^{20}W)$ in the guaranteed integrals since $1/v_h\le2$ whenever $d_h>0$. For the constant terms use the \emph{whole} mass bound in \eqref{fracmajor} and the tangent inequality, giving at most $\sum_h(1+\epsilon_h)\alpha_t p_t^*V_h$ including the old packets. The stopped estimates in Lemma~\ref{lem:mixedcharge} use only $\chi_h\ind_{D_h}$. Indeed these functions are constant on the fine cells, the $D_h$ are disjoint unions of the respective coarse cells, and the preceding two local inequalities hold there. With the compensated exponential bounds proved above, the third term integrates to at most
\[
 C_d p_t^*\eta^{-5}\theta^{-1}
 \left(\sum_h B_h+\lambda\sum_h\mu_h V_h\right)
 \lesssim_d p_t^*\eta^{15}W ,
\]
where $\sum_h B_h\le\lambda\int P$ is the stopped bound of that lemma. Its ordinary exponential estimate bounds the first term by $o(\eta^3p_t^*W)$. Hence $|E|\ge\int_E F-\int(F-1)_+$ gives
\[
 |E|\ge p_t^*\left[(1+\eta^3/2)W+
          \sum_h(1+10\epsilon_h)V_h\right]-\int\mathcal R .
\]

\smallskip\noindent\emph{Estimating the remainder.}
If there is a new packet then $x\le N^2$ and $p_t^*\ge e^{-2N^2}$. In each such $Q_h$ retain only whole coarse cells outside $D_h$ at distance at least $b_h' u_h$ from its faces, where $b_h'=\epsilon_h e^{-N^4}$. On these cells keep only the good phase bins of $\xi_h$, writing $\widetilde\xi_h$ for the resulting function and taking $\widetilde\xi_h=0$ for old packets. The omitted contribution to $\int\mathcal R$ is at most
\[
 C_d\sum_{h\ {\rm new}}
 (b_h'+H_h/u_h+n_{s_h}/L)V_h
 =o(1)\sum_h\epsilon_h p_t^*V_h
\]
by \eqref{tiny}, since the pointwise cost per omitted packet is at most two. Here $H_h$ and $L$ refer to its own grid. On every coarse cell at this stage $j=j(h)$,
\[
 \langle\widetilde\xi_h\rangle_j\le2\kappa,\qquad
 \langle\widetilde\xi_h(e^{\theta Y_j}-1)\rangle_j
              \le\kappa(e^{\lambda P_j}-1).
\]
These follow from the extra request estimate and the whole-cell restriction. Also $\widetilde\xi_h$ is constant on fine cells.

Inside $Q_h$, $O$ is cut out by the other cubes. Earlier cubes have side at least half its side. A later cube cannot be contained in $Q_h$, by the positive fresh volume required for selection. The boundary estimate of Section~\ref{cubeedge} for the former and \eqref{exposededge} for the latter therefore give
\[
 \sum_h\int_O\widetilde\xi_h
 \lesssim_d\kappa |O|+\sum_{h\ {\rm new}}\sqrt{H_h/u_h}\,V_h .
\]
Indeed whole cells in $O$ cost at most $2\kappa$ times their volumes, summed with bounded multiplicity, and boundary cells cost at most their volumes.

For $\sum_h\int\widetilde\xi_hY$, split $Y$ in grid order separately at each $j(h)$. Earlier terms are constant on the current coarse cells, so their total costs $O_d(\kappa\int Y)\lesssim_d\kappa W$ by multiplicity and $\langle Y_j\rangle_j\le(\lambda/\theta)P_j$. At the same stage use $\theta Y_j\le e^{\theta Y_j}-1$ and $\lambda P_j\le2N^2$. The second local bound, summed with bounded multiplicity, gives at most
\[
 C_d\kappa e^{2N^2}(\lambda/\theta)\int P .
\]
For later stages $\widetilde\xi_h$ is constant on their coarse cells, so the same mean bound for $Y_j$ reduces their cost to at most $(\lambda/\theta)\sum_h\int\widetilde\xi_h P$.

To estimate the last sum, fix a retained low member $i$. Its summand in $P$ is bounded by $\beta_i\ind_{20Q_i}$, and some assigned point of $Q_i$ lies outside every high cube. If $20Q_i$ meets the retained support in $Q_h$, then $11u_i\ge b_h'u_h$, by comparison with this assigned point. Thus $H_h\ll u_i$ by \eqref{tiny}. The retained coarse cells meeting $20Q_i$ lie in $24Q_i\cap Q_h$. Their integrals are bounded by $2\kappa$ times their volumes, and over $h$ their multiplicity is bounded. Summing first for this $i$ and then over $i$ gives
\[
 \sum_h\int\widetilde\xi_h P\lesssim_d
                   \kappa\sum_i\beta_i u_i^d=O_d(\kappa W).
\]

Combining the estimates, using $\kappa=e^{-N^5}$, \eqref{tiny} and the lower bound on $p_t^*$ whenever a new packet occurs, gives
\[
 \int\mathcal R\le
 o(\eta^3p_t^*)W+o(p_t^*)|O|
          +o(1)\sum_h\epsilon_h p_t^*V_h .
\]
If there are no new packets the remainder vanishes. The pruning bound gives $W_0\le(1+\eta^3/4)W$ for large $N$, and counting the overlap once yields
\[
 |U|\le W_0+\sum_h V_h-|O| .
\]
The three errors are therefore absorbed in the low weight margin, the overlap and the individual packet margins, respectively. We obtain $p_t^*|U|\le |E|$ for every finite list. Exhausting the open superlevel set proves the unrestricted upper bound for $\delta\ge\delta_0$.

\newpage
\section{The estimate at small deficits}\label{packetsection}

In this section all constants may depend on $d,N$. We give uniform choices for each fixed range $r=r(\delta)\in[\rho,4\rho]$, $\rho>0$, truncated at $r(\delta_0)$ if necessary. These bounds will be used on successive ranges tending to zero. We write $p=1-r$, $0<\delta<\delta_0$ and take a finite active list, with input $E$ of positive finite measure. All ratios are independent of the list. Small constants chosen at fixed $\rho$ are allowed to tend to zero as $\rho\downarrow0$.

\subsection{Selecting groups and measuring their excess}
Fix $0<\beta<1/4$, specified below, and a large integer $m_0$. At each new occurrence partition the origins of the listed members into half-open lattice bins of side $\Delta$. Call a bin large if it contains at least $m_0$ distinct labels. In each large bin choose one representative for each of $m_0$ distinct labels and one of their origins as reference. Use the padded cube of Section~\ref{fractionsplit}. Write $u_i$ for the physical side, $\ell_i=u_i+22\Delta_i$ for the padded side and $V_i=\ell_i^d$ for the volume. All members from the bin lie in this cube. In fact, if the reference lies within $6\Delta$ in maximum norm of another reference at this occurrence, all these members lie in the other padded cube as well. Each origin differs from its reference by at most one mesh length per coordinate and rounding moves the other reference by at most one more.

Process the large bins in decreasing padded side, breaking ties arbitrarily. Ignore a bin if its reference is within $6\Delta$ of a previously selected reference at that occurrence. Select a remaining cube if its fresh part
\[
             X_i=Q_i\setminus\bigcup_{j<i}Q_j
\]
has measure at least $\beta V_i$. Here and in sums over the selection the indices refer only to selected cubes, in selection order. Call a large bin skipped if it reaches this volume test and fails it. Put $Y_i=Q_i\setminus X_i$, $V=\bigcup_iQ_i$, and $O=\{m_V\ge2\}$ for $m_V=\sum_i\ind_{Q_i}$. Thus $\sum_i\ind_{Y_i}=(m_V-1)_+$ and
\begin{equation*}\tag{7.a}\label{overincidence}
               \sum_i |Y_i|\le C_d\beta^{-1}|O|.
\end{equation*}
For $|Y_i|\ge 4^{-d}V_i$, the cube $Q_i$ lies in the cube halo of $O$ at density $4^{-d}/2$, since $Y_i\subset O$. The disjoint sets $X_i$ account for at least a fraction $\beta$ of each such cube, so the weak cube bound controls their total volume by $C_d\beta^{-1}|O|$. The remaining cubes have multiplicity at most $2^d$. At a common point, two centers in the same orthant give an intersection containing a box of side half the smaller padded side, extending from that point in the chosen directions, up to faces. This would force $|Y_i|\ge 2^{-d}V_i$ for the later cube. Integrating the bounded multiplicity over $O$ proves \eqref{overincidence}.

Let $H_i^o=1-\chi_i$ on $Q_i$ and zero elsewhere, using \eqref{fracmajor} for the chosen representatives. Write $F=E^c$, $p_i=p(z_i)$ and $q_i=q(z_i)$. Superscript $o$ distinguishes this function from the grid length $H_i$. Define
\[
     D_i=\frac{|E\cap Q_i|}{V_i}-p,\quad
     B_i=\frac1{V_i}\int_{E\cap Q_i}H_i^o,\qquad
                   a=C_d/m_0
\]
with $C_d$ as in \eqref{fracmajor}. By the volume bound after \eqref{newmass}, activity of the cropped or full representatives, and \eqref{fracmajor},
\begin{align*}
 D_i &\ge p_i-p+q_i(z_i-\delta)+(1-a)B_i+20\epsilon_i p_i,\\
 B_i &\ge D_i+p-p_i-\epsilon_i p_i/10 .
\end{align*}
Indeed $V_i^{-1}\int_E G_i\le p+D_i-(1-a)B_i$, while the lower bound is $(1-\delta)(1+58\epsilon_i)q_i/(1+\epsilon_i)$. Use $(1-\delta)q_i=p_i+q_i(z_i-\delta)$ and $\delta_0<1/10$. In particular, regardless of the sign of $p_i-p$, we have
\[
              a B_i\ge q_i(z_i-\delta)+19\epsilon_i p_i .
\]
Here the sign follows by substituting $D_i\le B_i+p_i-p+\epsilon_i p_i/10$ into the first lower bound on $D_i$. In particular one cannot discard the term $aB_i$ when $z_i>\delta$.

Let $0<\theta_0\ll \beta$ be another small constant. Require the two slope conditions
\begin{equation*}\tag{7.b}\label{twoslope}
 \begin{aligned}
  q_i(\delta-z_i)&\le(\beta/4)\min(p,p_i-p) &&(z_i<\delta),\\
  p-p_i&\le \theta_0 p_{\min}(z_i-\delta)/a &&(z_i>\delta).
 \end{aligned}
\end{equation*}
Since $q_i\ge p_{\min}$, the second condition and the bound on $aB_i$ give $(p-p_i)_+\le\theta_0 B_i$. The first pays at most a fraction $\beta/4$ of $p_i-p$. For a skipped bin we use these same one-cube inequalities in isolation, forming its own $G_i,\chi_i,D_i,B_i$ without placing it in $V$. The sums defining $V$ and $m_V$ still involve selected cubes only. We impose $\theta_0<\min(a_*/4,p_{\min}/100)$ and $a\le\theta_0$. In particular $p_i\ge p-\theta_0$ since $B_i\le1$. Write $D=|E\cap V|-p|V|$.

In both cases below we will obtain a function $0\le W\le1$ supported in $V$ and constants $c_\rho>0$ such that
\begin{equation*}\tag{7.c}\label{detector}
 D\ge0,\qquad
 \int_E W\le c_\rho^{-1}D,\qquad
              p|V'\setminus V|\le D/4 ,
\end{equation*}
where $V'$ is the union of the actual listed members in the skipped bins. The function $W$ will dominate $H_i^o$ on every selected cube and equal one on $O$, on the cubes with $r_i=1-p_i<r/2$ and in the inner boundary collars of width $b_i u_i$ with $b_i=\epsilon_i e^{-N^4}$. These collars contain any fixed number of mesh layers needed below. Indeed, uniformly in the entries, \eqref{tiny} and \eqref{profileformula} give
\[
 \Delta_i\le H_i,\qquad H_i/u_i=o(b_i),\qquad
 b_i=o(\epsilon_i p_{\min}),\qquad p_{\min}\ge e^{-N-O(\log N)} .
\]
Here little-oh refers to $N\to\infty$ at fixed $d$. Once chosen, $N$ will work for every range $[\rho,4\rho]$.

\subsection{When the selected common weights are uniform}
Suppose $p\ge 2a_*$. All selected and skipped groups now have $p_i\ge a_*$. Their common weights are spatially constant. The estimates in this paragraph hold with constants independent of $\beta$. On a full $H_i$-cube away from the outer $20\Delta_i$ layer the means of $\chi_i,H_i^o$ differ from $p_i,r_i$ by $O_d(e_i+n_i^{\rm tot}/L_i)$, where $n_i^{\rm tot}$ denotes the total number of labels. Here and below $L_i$ in a grid estimate denotes the fine subdivision integer. Applying the corner estimate of Section~\ref{cubeedge} on $Y_i$ gives
\[
                  \int_{Y_i}\chi_i\le p_i|Y_i|+\epsilon_i p_i V_i/10 .
\]
Indeed discard the $H_i$-cells meeting the boundary of $Y_i$ or the outer mesh layer, of total cost $O_d(H_i/u_i)V_i$, then use \eqref{tiny}. On subtracting $|E\cap Y_i|-p|Y_i|$ from $D_iV_i$ we use
\[
 |E\cap Y_i|=\int_{E\cap Y_i}H_i^o+\int_{Y_i}\chi_i-\int_{F\cap Y_i}\chi_i.
\]
The two terms with $p_i-p$ and $q_i(z_i-\delta)$ now contribute
$(p_i-p)|X_i|+q_i(z_i-\delta)V_i$. If $p_i\ge p$, this is at least $3(p_i-p)|X_i|/4$ by \eqref{twoslope} and freshness. Otherwise it is at least $-\theta_0 B_i V_i$. Splitting $B_i V_i$ over $X_i,Y_i$ and using $a\le\theta_0$ yields
\begin{align*}
 |E\cap X_i|-p|X_i|
 &\ge (1-2\theta_0)\int_{E\cap X_i}H_i^o
      +\int_{F\cap Y_i}\chi_i-2\theta_0 |Y_i|\\
 &\hspace{7mm}+\tfrac12(p_i-p)_+|X_i|+18\epsilon_i p_i V_i .
\end{align*}

\smallskip\noindent\emph{The first two cubes at a point.}
On $O$ denote the first and second indices by $i(x),j(x)$. We claim that
\begin{equation*}\tag{7.d}\label{firsttwo}
 \int_O H_{i(x)}^o\chi_{j(x)}
    \ge c_d\kappa\sum_i r_i |X_i\cap O|
                       -\sum_i\epsilon_i p_i V_i .
\end{equation*}
For fixed second index $j$, the domain is the part of $Q_j$ covered exactly once by preceding cubes. Use the one-fold and two-fold boundary estimates of Section~\ref{cubeedge} to retain whole dyadic $H_j$-cubes in this domain, away from the faces of $Q_j$ by $20\Delta_j$, at cost $O_d(H_j/u_j)V_j$. We use open padded cubes and discard cells meeting the relevant boundaries. The interior of each retained block $T$ is connected and covered by disjoint relatively open pieces, so its first index $i$ is constant there. The order of grid ranges may differ from the physical side ordering. We compare $\int_T H_i^o\chi_j$ with $\int_T H_i^o$ in all three cases.
\begin{itemize}
\item If $H_j\le h_i$, then $T$ is in a single fine cell of $i$ by dyadic nesting. The function $H_i^o$ is constant there and the mean of $\chi_j$ is at least $\kappa/2$.
\item If $H_i\le h_j$, partition $T$ into dyadic $H_i$-cubes on which $\chi_j$ is constant. Let $R_T$ be the union of those meeting the $20\Delta_i$ layer of $Q_i$. On every other cube the mean of $H_i^o$ lies between $r_i/2$ and $2r_i$ by \eqref{tiny}. Hence
\[
 \int_T H_i^o\chi_j\ge \tfrac{r_i}2\big(\kappa |T|/2-|R_T|\big),
 \qquad \int_T H_i^o\le 2r_i|T|+|R_T|.
\]
This yields the comparison with factor $c\kappa$ and additive loss $C|R_T|$.
\item At the same occurrence, on blocks clear also of the $20\Delta_i$ layer of $Q_i$, the separated pair estimate after \eqref{fracmajor} gives a lower bound $c\kappa r_i|T|$, whereas $\int_T H_i^o\le2r_i|T|$. Discard the blocks meeting that layer.
\end{itemize}
All losses at faces of the first cubes sum to $O_d(\sum_i(H_i/u_i)V_i)$. Indeed the charged pieces at fixed $i$ lie in its $O_d(H_i)$ layer and are disjoint even as $j$ varies. More explicitly, the domains with fixed second index are disjoint, as are the pieces $X_i\cap O$ with fixed first index. The comparisons therefore yield
\[
 \int_O H_{i(x)}^o\chi_{j(x)}
 \ge c_d\kappa\sum_i\int_{X_i\cap O}H_i^o
        -C_d\sum_i(H_i/u_i)V_i .
\]
There is no factor counting the possible second indices in the face error. Finally $X_i\cap O$ is cut out by the earlier union and the later union. No later selected cube is contained in $Q_i$. Thus \eqref{exposededge} and the earlier corner estimate give
\[
  \int_{X_i\cap O}H_i^o
      \ge (r_i/2)|X_i\cap O|-C_d\sqrt{H_i/u_i}\,V_i .
\]
These costs are absorbed by \eqref{tiny}, proving \eqref{firsttwo}.

Sum the fresh-part inequalities. On $O$ the first and second indices contribute respectively $\ind_E H_i^o$ and $\ind_F\chi_j$, whose sum dominates $H_i^o\chi_j$. Use one quarter of each of these integrals in \eqref{firsttwo}. Where the first index has $r_i\ge r/2$ this controls a constant times $\kappa\rho$ per unit volume, up to the summed errors. On the other first-index pieces use a quarter of $(p_i-p)_+|X_i|$, since $p_i-p>r/2$ there. Thus for a dimensional $c_d>0$,
\begin{align*}
 D\ge{}&\tfrac12\sum_i\int_{E\cap X_i} H_i^o
   +\tfrac14\sum_i(p_i-p)_+|X_i|+10\sum_i\epsilon_i p_i V_i\\
   &+c_d\kappa\rho |O|-2\theta_0\sum_i|Y_i|.
\end{align*}
By \eqref{overincidence} the last loss consumes at most half the overlap term if $\theta_0$ is sufficiently small compared with $\beta\kappa\rho$. On unique portions put $W=H_i^o$ and raise it to one as prescribed after \eqref{detector}, also setting $W=1$ on $O$ and $W=0$ off $V$. The collars cost at most $C_d\sum_i b_iV_i$, and the unique portions with $r_i<r/2$ are paid for by the retained surplus. More explicitly, the integral of $\ind_E W$ is at most
\[
 \sum_i\int_{E\cap X_i}H_i^o+|O|
    +\frac{2}{\rho}\sum_i(p_i-p)_+|X_i|
    + C_d\sum_i b_i V_i .
\]
Indeed the unique points of $Q_i$ are in $X_i$ and $r_i<r/2$ implies $p_i-p>r/2\ge\rho/2$. The preceding lower bound for $D$ controls this expression with a constant independent of $\beta$, giving the first two assertions in \eqref{detector}. We choose $\beta$ in this range after the estimate for skipped bins in Section~\ref{crossing}.

\subsection{When the target input fraction is small}
Suppose $p<2a_*$. In this range set $\eta_*=(\log\log N)^{-1/100}$, $\beta=\eta_*^{40d}$ and $M=C_d\eta_*^{-5}$ with a sufficiently large dimensional factor. Since $a_*\le e^{-N/2}$, we have $M\beta=o(1)$ and $M^2p\beta^{-2}=o(1)$ uniformly here as $N\to\infty$. Define
\[
       \lambda_i=\min(1,2p/p_i),\qquad s_i=\min(p,(p_i-p)_+).
\]
On both selected and skipped cubes use $f_i=\lambda_i\chi_i$ restricted to whole fine cells at distance at least $b_i u_i/2$ from the boundary, extended by zero elsewhere. Every dyadic $H_i$-cell meeting this support lies inside $Q_i$ beyond the outer $20\Delta_i$ layer. On it $f_i$ has mean at most $Mp$. Indeed $x_s=N+O(1)$ for the parameters $s=(1-z_i)^{-1}$ here, so the common weights are bounded by $C\eta_*^{-4}p_i$ in both models. Apply the good-phase convex combinations, $\lambda_i p_i\le2p$, and \eqref{tiny} for the absolute errors and bad phases. We also have
\begin{equation*}\tag{7.e}\label{cliplower}
              \int_E f_i\ge
  \big[p+s_i/2+10\epsilon_i\lambda_i p_i-2\theta_0 B_i\big]V_i .
\end{equation*}
In fact the bound for $D_i$ gives directly
\[
 V_i^{-1}\int_{E\cap Q_i}\chi_i=p+D_i-B_i
   \ge p_i+q_i(z_i-\delta)-aB_i+20\epsilon_i p_i .
\]
Subtracting from the upper mass in \eqref{fracmajor} also gives
\[
 V_i^{-1}\int_{F\cap Q_i}\chi_i\le aB_i+q_i(\delta-z_i)-19\epsilon_i p_i .
\]
Retaining only the whole fine cells above costs at most $C_db_iV_i$ before scaling, since $h_i\ll b_i u_i$. Use
\[
 \lambda_i p_i=p+s_i-(p-p_i)_+,\qquad
 \lambda_i q_i(\delta-z_i)_+\le(\beta/4)s_i
\]
and $(p-p_i)_+\le\theta_0 B_i$, $a\le\theta_0$. The loss $C_db_i$ is smaller than $\epsilon_i p_i$, which proves \eqref{cliplower}.

\smallskip\noindent\emph{Pairs and multiplicity.}
For distinct selected cubes,
\begin{equation*}\tag{7.f}\label{clippair}
              \int f_i f_j\le C_d M^2p^2 |Q_i\cap Q_j| .
\end{equation*}
Write $I=Q_i\cap Q_j$, $t_i=b_i u_i/2$ and similarly for $t_j$. If the supports meet, each width of $I$ is at least
$\min(\ell_i,\ell_j,t_i+t_j)$. In each coordinate either one interval contains the other or the common point has the two clearances on opposite sides. Suppose $i$ is earlier, so $\ell_j\le\ell_i$. Since $Q_j$ has a fresh point outside $Q_i$, its side is at least $t_i$, and certainly at least $t_j$. Thus all widths are at least $\max(t_i,t_j)$. We will also use the proof with widths at least $\max(t_i,t_j)/2$.

For distinct occurrences suppose $H_i\le h_j$, interchanging the indices if necessary. Cover $I$ by the union $I_1$ of the dyadic $H_i$-cells meeting it, then $I_1$ by the union $I_2$ of the dyadic $H_j$-cells meeting $I_1$. The function $f_j$ is constant on each cell of the first cover. Consequently
\[
 \int f_i f_j\le Mp\int_{I_1} f_j\le M^2p^2 |I_2| .
\]
Each end of each coordinate interval has moved by at most $H_i+H_j=o(\max(t_i,t_j))$, so $|I_2|\le C_d|I|$. At the same occurrence take the coarse cells meeting the common support. These lie well inside both cubes, and their total volume is at most $C_d|I|$. At phases good for both groups the common offsets are distinct by the $6\Delta$ separation. The pair tests bound the mean of the scaled product there by $C_d\eta_*^{-8}(\lambda_i p_i)(\lambda_j p_j)+O_d(e_i)$. Bad phases contribute at most $O_d(n_i^{\rm tot}/L_i)$, and both errors are $o(p_{\min}^2)$ by \eqref{tiny}. This proves \eqref{clippair} for every pair satisfying the stated width and separation conditions.

We will use
\[
        \sum_{i<j}|Q_i\cap Q_j|\le C_d\beta^{-2}\sum_i |Y_i|.
\]
For $|Y_i|<4^{-d}V_i$ the multiplicity is bounded by $2^d$ as in \eqref{overincidence}, so pairs within this class cost $O_d(\sum |Y_i|)$. The other cubes have total volume at most $4^d\sum |Y_i|$, which handles the mixed terms. For their multiplicity $m$, disjointness of $X_i$ and the cube maximal inequality give
\[
   \int m^2\le\beta^{-1}\sum_{i\ {\rm other}}\int_{X_i}M_{\rm cube}m
     \le C_d\beta^{-1}\Big(\sum_{i\ {\rm other}}V_i\Big)^{1/2}\|m\|_2 .
\]
For the first inequality write $\int m^2=\sum_{i\ {\rm other}}\int_{Q_i}m$ and use $M_{\rm cube}m\ge\av_{Q_i}m$ on $X_i$. Squaring the resulting norm bound controls the remaining pairs. The $L^2$ estimate follows also by integrating the weak $(1,1)$ bound applied above level $v$ to $m\ind_{\{m>v/2\}}$ at level $v/2$.

Let $Z=(1-\sum_i f_i)_+$ on $V$, zero off it, with the sum over selected indices. We have
\[
             \ind_V\ge Z+\sum_i f_i-\sum_{i<j} f_i f_j .
\]
For $\sum_i f_i\le1$ this is immediate. Otherwise the first two inclusion--exclusion terms are at most $1-\prod_i(1-f_i)\le1$. On uniquely covered points $Z\ge H_i^o$, and $\int_O m_V\le 2\sum_i |Y_i|$. Thus $\sum_i B_i V_i\le\int_E Z+2\sum_i |Y_i|$. Integrate over $E$ and insert \eqref{cliplower} and \eqref{clippair}. Since $\sum_iV_i-|V|=\sum_i |Y_i|$, the coefficients left on $\int_E Z$ and $\sum_i |Y_i|$ are at least
\[
  1-2\theta_0,\qquad p-4\theta_0-C_d M^2p^2\beta^{-2},
\]
respectively. Hence for $\theta_0\le p_{\min}/100$ and large $N$,
\begin{equation*}\tag{7.g}\label{clipgain}
 D\ge \tfrac p2\sum |Y_i|+\tfrac12\int_E Z+
       \sum_i(s_i/2+10\epsilon_i\lambda_i p_i)V_i .
\end{equation*}
Raise $Z$ to one on $O$, in the prescribed collars and on the cubes with $r_i<r/2$. This gives the first two bounds of \eqref{detector} with $W$ so obtained. Indeed $|O|\le\sum_i |Y_i|$, the collars cost $C_d\sum_i b_iV_i$, and $s_i\ge\min(p_{\min},\rho/2)$ on the last cubes and $\lambda_i p_i\ge p_{\min}$.

\smallskip\noindent\emph{Skipped cubes in this range.}
Keep only skipped cubes having an actual member reaching outside $V$, disregarding null boundaries. Their reference origins are separated from all selected references at the same occurrence by more than $6\Delta$ since otherwise all their members are covered. Greedily take a disjoint sublist in decreasing side, indexed by $j$ below. Its triple dilates cover all the remaining skipped cubes. Write $A_j$ for the union inside $Q_j$ of the selected cubes already present when it was skipped. Then $|Q_j\setminus A_j|<\beta V_j$. Using the corner estimate and the coarse mean bound we have
\[
       \int_{Q_j\setminus A_j} f_j
         \le Mp(\beta+C_d H_j/u_j)V_j,\qquad
       \int_{E\cap A_j} f_j\ge 3p V_j/4
\]
where the first estimate follows by taking all $H_j$-cells meeting the difference. The selected cubes defining $A_j$ have side at least $\ell_j$, so the corner bound for this cover is uniform in their number. For the second use \eqref{cliplower}, $B_j\le1$, $2\theta_0\le p/50$ and $M(\beta+C_dH_j/u_j)=o(1)$.

On $A_j$ split $f_j=f_jZ+f_j(1-Z)$ and use $1-Z\le\min(1,\sum_i f_i)$. For earlier selected $i$ the width condition of \eqref{clippair} holds whenever the supports meet, since $Q_j$ protrudes. For later selected $i$ with $\ell_i\ge b_j u_j/4=t_j/2$ it still holds with the allowed factor $1/2$, even if $Q_i\subset Q_j$. For the width assertion, $\ell_j\ge\ell_i\ge t_j/2$ and $\ell_i\ge t_i$, so the minimum in the proof of \eqref{clippair} is at least $\max(t_i,t_j)/2$. Every smaller later cube has a fresh point outside the union used to define $A_j$. Thus its part in $A_j$ is within $b_j u_j$ in maximum norm of the relative boundary of that union or of a face of $Q_j$. Bound $f_j(1-Z)$ by one on this entire layer. Its cost is $O_d(b_j)V_j$ by the corner estimate, independently of multiplicity. Off the layer sum \eqref{clippair} for the remaining pairs. Since the chosen $Q_j$ are disjoint, integrating $m_V=\ind_V+\sum_i\ind_{Y_i}$ on their union gives
\[
 \sum_j\sum_{i\ {\rm selected}} |Q_j\cap Q_i|
            \le\sum_j V_j+\sum_i |Y_i|.
\]
Consequently
\[
 \frac{3p}4\sum_j V_j
 \le \int_E Z+C_d\sum_j b_j V_j+
                 C_d M^2 p^2\Big(\sum_j V_j+\sum_i|Y_i|\Big).
\]
The terms with $\sum_j V_j$ on the right can be absorbed on the left since $\sup_j b_j=o(p_{\min})$ and $M^2p=o(1)$. Also $p\sum_i|Y_i|\le 2D$ by \eqref{clipgain}. Together these facts give $p\sum_j V_j\le C_d D$ with a dimensional constant. Let $U'$ be the union of all the skipped cubes kept before passing to the disjoint sublist. Then $|U'|\le 3^d\sum_j V_j$. Apply \eqref{boxnear} to $V\cap U'$ using deficit $2\beta$ on each such cube, and subtract $|V\cap U'|$. Since $C_{\rm int}(1-a)=1+O(a)$,
\[
       p|V'\setminus V|\le C_d\beta^{1/d}p|U'|
                    \le C_d'\beta^{1/d}D\le D/4
\]
for large $N$. This completes \eqref{detector} in this range.

\subsection{Members crossing the selected union}\label{crossing}
Consider an actual member $S$ such that
\[
                 |S\cap V|\ge |S|/3,\qquad |S\setminus V|>0 .
\]
The fraction $1/3$ allows us to replace certain variants by their parents below. For ordinary cubes, all auxiliary members, full main parents and main variants up to a fixed depth, we claim
\begin{equation*}\tag{7.h}\label{contactineq}
                           \int_S W\ge c_\rho |S|.
\end{equation*}
The constant may depend on the depth bound for variants only. It is independent of $\beta$, of the templates and of the physical grids. We take $L\ge100$ and all relative errors in the reserve tests at most $1/2$ from the outset. At depth $D$ fix the mask reserve weight $\kappa_D=(\min_j c_j)/20$ in \eqref{floormask}.

Consider the points $x\in S\cap V$ covered by a unique $Q_i$, with $r_i\ge r/2$ and distance at least $b_i u_i$ from its faces. At every other point of $S\cap V$ we have $W=1$. For almost every point under consideration let $B$ be the open cube of radius $4H_i$ about $x$ in maximum norm. We prove
\[
                  \int_{S\cap B} H_i^o\ge c_\rho |S\cap 3B| .
\]
If the points in question have measure at least $|S|/6$, cover a compact subset of measure at least $|S|/12$ by finitely many such cubes. Greedily retain disjoint ones in decreasing side. Their triples cover the compact set. Sum the local bounds using $W\ge H_i^o$ to obtain \eqref{contactineq}. Otherwise the part where $W=1$ already suffices.

By \eqref{tiny}, $b_i u_i>100H_i$, so $B$ has clearance at least $20\Delta_i$ inside $Q_i$. The enclosing physical side of $S$ exceeds $b_i u_i$ since $S$ protrudes from $V$. For an auxiliary crop the outer cutting box has side at least nine tenths of the physical side. This estimate concerns the cutting box. A single cut mesh cell will instead use the quarter-mesh bound below. An axis-parallel box through $x$ with all sides at least $4H_i$ intersects $B$ in lengths at least $4H_i$ in each coordinate. This intersection therefore contains a whole dyadic $H_i$-cube $P$ up to faces. On any such cube, by Section~\ref{fractionsplit},
\[
                         \int_P H_i^o\ge c\rho H_i^d .
\]
This proves the local bound if the box is contained in $S$, since $|3B|=(24H_i)^d$. It covers ordinary cubes and members whose last grid is coarser than $i$ (the mask grid for a variant). Indeed the mesh of that grid is at least $100H_i$ by disjointness of the dyadic ranges. Even a cropped cell has minimum side at least a quarter mesh. In a variant the mask grid refines both the template and the parent, so away from its grid faces an occupied mask cell lies in the variant. All cell descriptions here may disregard null faces.

At the same occurrence as $i$, the physical origin of $S$ must be separated from the selected reference by more than $6\Delta_i$ in maximum norm. Otherwise the padding of $Q_i$ would contain the entire translated physical cube. Choose $P$ inside the physical crop box, or the full physical cube for an uncropped member. The translated common cells within $P$ belong to $S$. The distinct-offset test after \eqref{fracmajor} bounds their integral of $H_i^o$ below by $c\kappa\rho H_i^d$.

For a finer occurrence the function $H_i^o$ is constant on the dyadic $h_i$-cells $T$ of $P$. It suffices to find a factor $w>0$ such that
\[
             |T\cap S|\ge c w |T|\quad\text{for all such }T,
             \qquad |S\cap3B|\le C w H_i^d .
\]
Indeed summing the first bound against the values of $H_i^o$ cancels the factor $w$ in the second. Both $h_i$ and $24H_i$ are multiples of the finer coarse length. Thus the local window tests apply by tiling and integration at fixed phase, even with arbitrary physical translations. In detail, if the finer coarse length is $H'$ and its mesh is $\Delta'$, an interval of length $H'$ contains exactly $H'/\Delta'$ consecutive points of $\Delta'(\mathbb Z+y)$ for almost every phase $y$. Translation only changes the starting index. Taking products gives the required windows in all coordinates. For the upper tests we use zero extension outside the physical cube. For a lower bound using a periodic reserve we use only windows inside the translated domain on which the reserve belongs to the member.

For a finer auxiliary occurrence choose $P$ inside the full or cropped box as above. For a new entry use $w=1$, since the common reserve occupies at least the fraction $\kappa/4$ on each $T$. For an old entry take $w=q_s^*$. The reserve of its particular choice has weight $\lambda_0/(4n)\asymp q_s^*$. The upper estimate follows by summing the single private label and common upper tests, since $1/n\lesssim q_s^*$ and
$2p_s^*/\zeta_s\le C_N q_s^*$ by $\sup_{s\ge2}1/(s\zeta_s)<\infty$.

For a finer full main parent of label $v=(l,r')$ take $P$ inside its physical cube and $w=b_v$, writing $b_v$ for the ordinary weight parameter $b_l$. On horizontal intervals the ordinary reserve gives the lower fraction $c b_v$. The sum of weights of all full symbols carrying $v$ is at most $b_v+\sum_j e^{-X_j}\lesssim b_v$ by the rare mass estimate in Appendix~\ref{bands}. The horizontal upper tests give the desired upper bound uniformly in depth.

Finally consider a bounded-depth variant with a finer mask. If the parent grid is coarser than $i$, take $P$ in the parent cell through $x$ and use $w=1$ with the lower fraction $\kappa_D/2$ of the mask reserve there. If the parent grid is finer than $i$, take $P$ inside the physical cube and $w=b_v$. The preceding parent upper estimate still applies. In $T$ retain only whole horizontal parent mesh intervals belonging to the parent. The fraction lost is at most $2\Delta_{\rm par}/h_i\le 2\Delta_{\rm par}/H_{\rm par}$. At creation of each parent grid require the latter quantity to be below $c b_v/2$ for all its finitely many labels, with $c$ from the parent lower bound. Each retained box has sides $\Delta_{\rm par}$ and, in the transverse directions, $h_i$. These are multiples of the mask coarse length by the order of insertion, also in simultaneous copies. Hence the mask reserve occupies at least the fraction $\kappa_D/2$ in each. This proves the local bound and \eqref{contactineq}.

\smallskip\noindent\emph{Skipped cubes for $p\ge2a_*$.}
Let $U'$ be the union of skipped cubes $Q_j$ having an actual member $S$ protruding from $V$ in positive measure. If $\beta<p_{\min}/10$, then $|S|\ge p_{\min}V_j/2$ and $|S\setminus V|<\beta V_j$, so \eqref{contactineq} applies. For $\delta<c_\rho/2$ activity implies
\[
 \int_{Q_j}\ind_E W\ge (c_\rho-\delta)|S|\ge c_\rho p_{\min} V_j/4 .
\]
The weak cube estimate and the integral bound in \eqref{detector} give $|U'|\le C_\rho D$, independently of $\beta$. Each such cube has deficit less than $2\beta$ on $V\cap U'$. Applying \eqref{boxnear} gives
$p|V'\setminus V|\le C_d\beta^{1/d}|U'|\le C_\rho\beta^{1/d}D$.
Choose $\beta$ sufficiently small, then $\theta_0$ as required above. This completes \eqref{detector}.

\subsection{Small bins and old members}\label{smallbins}
Let $U$ denote the union of the old active members and the actual active members from bins with fewer than $m_0$ labels, omitting those contained in $V$ up to null sets. First we have
\begin{equation*}\tag{7.i}\label{lowvolume}
               |U|\le C_\rho\big(D+|U\setminus V|\big)
\end{equation*}
for sufficiently small $\delta$. Members meeting $V$ in less than half their volume lie in the output on $U\setminus V$ at density $1/3$. For the rest we use \eqref{contactineq}, with a preliminary replacement for deep main variants. If $S$ is such a variant at depth $D_{\rm dep}\ge3$, its full parent $R$ still protrudes and
\[
 \frac{|R\cap V|}{|R|}\ge(1-1/D_{\rm dep})/2\ge1/3,\qquad
 \frac{|R\setminus E|}{|R|}\le\delta+1/D_{\rm dep}.
\]
Choose the replacement cutoff so that $1/D_{\rm dep}$ is below a quarter of the contact constant for full parents. Then take the contact constant for the remaining bounded depths. For $\delta$ sufficiently small, every set $S$ in this second class, using the full parent when replaced, satisfies
\[
                     \int_S \ind_E W\ge c_\rho |S|
\]
with a possibly smaller $0<c_\rho<1$. Consequently these sets have density greater than $c_\rho/4$ on $\{\ind_E W>c_\rho/2\}$, whose measure is at most $C_\rho D$ by \eqref{detector}. Both output estimates use only Section~\ref{outsideupper} at fixed densities at most $1/3$, since full parents are available in $\B_-$. This proves \eqref{lowvolume}. Its constants require only $d,N,\rho$ and the predetermined depth weights. This cutoff serves only the contact estimate and can stay fixed when larger depth cutoffs are used below.

Next, for any prescribed $\xi>0$, we arrange
\begin{equation*}\tag{7.j}\label{lowmissing}
              |U\setminus E|\le \xi |U|,\qquad
                       m_0=\lfloor A_\rho/\delta\rfloor ,
\end{equation*}
for a sufficiently small fixed $A_\rho>0$ and sufficiently small $\delta$. Here $A_\rho$ may depend on $\xi$. The precise order of choices is given in Section~\ref{assemblysection}. For this estimate alone put $E_U=E\cap U$. It has positive measure unless the list defining $U$ is empty and preserves activity on that list. The proof of Theorem~\ref{continuousmain} applies to the old members with an arbitrarily small prescribed excess over $E_U$. We describe the small bins.

Set aside finitely many fresh entries and their copies. At these entries \eqref{boxnear} applies once the fixed minimum normalized constituent sides are known. On the tail use the proof of Lemma~\ref{gridnear} with the unit cube as parent and the one reserve of weight $\kappa/2$ shared by all labels at an occurrence. For any member of this list, passing to its uncropped version gives missing volume on $E_U$ at most $C_d(\delta+\epsilon_i)u_i^d$ by the crop loss. Choose the small parameter $v$ of that proof, set $\gamma=v^d$, impose the lemma's tail bounds, and require
\[
           C_d(\delta+\epsilon_i)\le v^{d^2+2}\kappa/2 .
\]
Members whose translated physical cube $P$ satisfies $|P\setminus E_U|<\gamma u_i^d$ together add only $O_d(v)|E_U|$ outside $E_U$ by \eqref{boxnear}.

Among the remaining members choose one representative per occupied bin within each origin cube of side $u_i/2$, using the same $\Delta_i$-bins as in the selection. Only the chosen representative's reserve is needed in \eqref{centerpos}. In particular the centered function is formed from the common reserve alone, which has the same weight $\kappa/2$ for every label. No disjointness between reserves of different labels in this bin is used. In a fixed parity and origin cube there is no same-bin pair, and the distinct bins give incongruent offsets as in Lemma~\ref{gridnear}. Thus the covariance and orthogonality estimates there give
\[
       \sum_{\rm representatives}u_i^d
                \le C_{d,\kappa}\gamma^{-2}|E_U| .
\]
For covering, return to all the remaining members of each represented bin and origin cube. Subdivide as in that lemma with $\lambda=v^{d-1}$ for $d\ge2$, with no subdivision when $d=1$. Use the two extreme last coordinates separately for each label present in each piece and take the corresponding uncropped sets. There are at most $\min(m_0,n_i^{\rm tot})$ labels per piece. The missing volume of the union before enlargement is therefore at most
\[
 C_{d,\kappa}\gamma^{-2}v^{-(d-1)^2}
        \left(m_0\delta+\sup_{\rm tail}n_i^{\rm tot}\epsilon_i\right)|E_U|.
\]
Since $2d+(d-1)^2=d^2+1$ and $m_0\delta\le A_\rho$, it suffices to make both $A_\rho$ and the displayed supremum at most $c_{d,\kappa}v^{d^2+2}$ to obtain $v|E_U|$. Enlargement adds $O_d(v)|E_U|$ by the same slice estimate, and in dimension one the extremes already cover up to null sets. The tail requirements can be imposed at creation since $n_i^{\rm tot}\le1+1/(z_i p_{\min})$ independently of $\epsilon_i$. Choosing $v$ for the allocated tolerance and combining the estimates proves \eqref{lowmissing} since $|E_U|\le|U|$.

Choose $\xi$ so that $\xi C_\rho\le\min(1/4,\rho/2)$ in \eqref{lowvolume}. In passing from the three separate estimates to the union, we have
\[
 |E|\ge |E\cap V|+|U\setminus V|-|U\setminus E|,
 \qquad
 |V\cup V'\cup U|\le |V|+|U\setminus V|+|V'\setminus V|.
\]
Thus \eqref{detector}, \eqref{lowvolume} and \eqref{lowmissing} give
\begin{align*}
 |E|-p|V\cup V'\cup U|
 &\ge D+r|U\setminus V|-|U\setminus E|-p|V'\setminus V|\\
 &\ge D/2+(r/2)|U\setminus V|\ge0 .
\end{align*}
All actual outputs in the list are covered by this union up to null sets. In particular the bound does not require a lower estimate on the size of the overlap gain $D$.

\newpage
\section{A single sequence of grids and heights}\label{assemblysection}

We verify that the preceding estimates give one pair. There are two different smallness requirements. The inverse curve must have small ordinary slope and large logarithmic slope. Its values must also be small enough for each finite collection of arrays constructed so far. Choosing only an upper bound at each successive step leaves this freedom.

\subsection{The inverse function}
Let $r_0=1-p^*(\delta_0)$, so $1/2<r_0<1$, and put $r_k=2^{-k}r_0$. For the range $r_{k+1}\le r\le r_k$ use $\rho_k=2^{-k-2}$, so $\rho_k\le r\le4\rho_k$. Work uniformly over $1/2<r_0<1$ until $\delta_0$ is fixed. First choose the constants for that range in the order just proved. Use the smaller of the two values of $\beta$ for the slope condition only, denoting it by $\beta_k$. Use a common smaller $\theta_k$ for $\theta_0$. Choose $\xi$ as at the end of Section~\ref{smallbins}, then $v$ and $A_k=A_{\rho_k}$ for \eqref{lowmissing}, allocating $\xi/5$ to the new tail. These choices depend on $k,d,N$ and the fixed depth parameters, independently of the actual values of $r_0,\delta_0$ and the grids. The depth weights can be fixed initially as in Section~\ref{crossing}. Shrink $A_k$ if necessary to have $0<A_k<1$.

Choose $J_k\ge1$ so large that
\[
            J_k\ge 2C_d/(\theta_k p_{\min} A_k),
\]
where $C_d$ is the constant in $a=C_d/m_0$. We use an increasing inverse $\delta=g(r)$ on $[0,r_0]$, with $g(0)=0$ and $g(r_k)=b_k'$ (the prime distinguishes these heights from the collars of Section~\ref{packetsection}). Thus $b_0'=\delta_0$. On $[r_{k+1},r_k]$ require
\[
 0<g'\le \tfrac18 p_{\min}\min_{j\le k}\beta_j,\qquad
       (\log g)'\ge\max(J_k,J_{k+1})
\]
in the interior. Require also
\[
 2J_0\delta_0\le1,\qquad
 b_k'\le \frac{b_{k-1}'}{1+J_k}\quad(k\ge1),\qquad
 b_k'\le\min\left\{\frac{A_k}{2},\frac{\theta_k A_k}{2C_d}\right\}\quad(k\ge0).
\]
Thus in range $k$, $m_0=\lfloor A_k/\delta\rfloor\ge A_k/(2\delta)$ and $a\le 2C_d\delta/A_k\le\theta_k$.

To obtain the inverse, fix integers $M_k\ge 2\max(J_k,J_{k+1})$ in advance and on the $k$th interval put
\[
 g(r)=b_k'\left(c_k+(1-c_k)\frac{r-r_{k+1}}{r_k-r_{k+1}}\right)^{M_k},
          \qquad c_k=(b_{k+1}'/b_k')^{1/M_k}\le1/2 .
\]
The endpoint values agree between intervals. Since $2^{-k-2}<r_k-r_{k+1}<1$, differentiation gives
\[
              (\log g)'\ge M_k/2,\qquad
                      0<g'\le 2^{k+2}M_k b_k' .
\]
Hence we can meet the ordinary derivative bound by making $b_k'$ small, independently of $b_{k+1}'$. The restriction on $c_k$ is just the upper bound $b_{k+1}'\le2^{-M_k}b_k'$. In particular $b_k'\to0$, giving a continuous strictly increasing inverse on the whole interval. Each height can be decreased as needed when chosen.

\smallskip\noindent\emph{Checking the two slopes.}
By \eqref{profileformula}, $-(p^*)'(z)=q^*(z)(1+\alpha_t)\le2$ for $0\le z\le1/2$ and $t=(1-z)^{-1}$. Since $g'\le1/4$, integration from zero gives $r(z)\ge4z$ on $[0,\delta_0]$. Integration up to $r_0$ gives $r_0-r(z)\ge4(\delta_0-z)$, so $p(z)\ge p^*(z)$. At zero use continuity, or sum the bounds over the successive intervals. This proves the profile comparisons, in particular $p\ge p_{\min}$ and $q_i\le1$ where used near one.

Write $\widehat r_i=1-p_i$ for an entry to distinguish it from the range endpoints. Suppose $r\in[r_{k+1},r_k]$. If $z_i<\delta$, integrate from $\widehat r_i$ to $r$. All crossed intervals have index at least $k$, so
\[
 q_i(\delta-z_i)\le (\beta_k/8)p_{\min}(r-\widehat r_i)
       \le(\beta_k/8)\min(p,p_i-p).
\]
If $z_i>\delta$, we claim
\[
                    z_i-\delta\ge J_k\delta(\widehat r_i-r).
\]
Within the current interval or the adjacent one towards larger $r$, integrate the logarithmic bound and use $e^x-1\ge x$. For $k=0$ and $z_i>\delta_0$, add the continuation estimate
$z_i-\delta_0\ge(\widehat r_i-r_0)/2\ge J_0\delta_0(\widehat r_i-r_0)$.
Beyond the adjacent interval for $k\ge1$, we have $z_i\ge b_{k-1}'\ge(1+J_k)\delta$ and $\widehat r_i-r\le1$. This proves the claim. Since $a/(\theta_k p_{\min})\le J_k\delta$, it gives the second inequality of \eqref{twoslope}. Both checks allow either range at a shared endpoint. For $z_i=\delta$ we have $p_i=p$ and the comparison terms vanish.

\subsection{Order of construction}
Here are details ensuring that the estimates for fixed grids do not require a uniform bound on their mesh counts. Each step involves finite work, with no bound on its length.

\begin{enumerate}
\item Before choosing $b_k'$, prepare for the estimate \eqref{lowmissing} at tolerance $\xi$ of this range. Use the corresponding $v$ and tail bounds for new entries from Section~\ref{smallbins}. Impose them on every future new entry, in addition to the previous requirements. One can always decrease $\epsilon$ before choosing the finite covering by sides and then impose the grid errors at the chosen sides. There are only finitely many new entries already made, up to copying. They will be handled as fixed grids.
\item For the old members use the proof of Theorem~\ref{continuousmain}. Allocate $\xi/5$ each to the old auxiliary tail, the main tail at large depths, the future masks of the remaining parents, and all fixed grids together with ordinary cubes. Choose the first two tail tolerances, taking the depth cutoff large enough for the transverse argument and larger than all main depths so far. Construct any missing main depths below it, in order, before choosing $b_k'$. Impose the new large-depth grid bounds on all future main depths. Divide the mask allocation among the resulting finite collection of normalized parents below the cutoff. Impose Lemma~\ref{gridnear}'s bounds for each such parent on all its future masks, with its own fixed reserve. Existing masks and the full parents below the cutoff are fixed finite grids. For old auxiliary entries use four circular choices and impose the required bounds on all future tolerances and grids, keeping the earlier ones as fixed grids. All initial grids include their simultaneous scaled copies in these estimates. To make the large-depth choice independent of later mesh counts, first prescribe a horizontal excess tolerance and a transverse deficit tolerance small enough for the allocated bound. For $d>1$ a starting transverse deficit $v$ costs the factor $C_{\rm int}(1-v^{1/(d-1)})^{d-1}$, which tends to one. Let $\alpha>0$ be the resulting horizontal missing-mass threshold from Lemma~\ref{gridnear}, and let $C$ bound $|G_{ir}|/\kappa_v$ uniformly. Require $\sqrt{\delta+1/D_0}$ below both $\alpha/C$ and the transverse tolerance, first by increasing $D_0$ and then by decreasing the allowed $\delta$. In dimension one the same sufficient bound applies without a transverse condition.
\item Now choose $b_k'>0$ below all bounds required in the inverse construction, the contact estimates and the small-bin estimate. In the latter estimate this includes the thresholds from \eqref{boxnear} for the finite initial grids just identified. Each such threshold is positive, also for the continuum of crops by the uniform constituent side bound for a fixed grid. No future mesh count enters this choice. At $k=0$ this fixes $\delta_0$ and $r_0$ and hence the profile above $\delta_0$. All grids made before this first choice are old grids, independent of $\delta_0$. For $k\ge1$ it fixes the profile on $[b_k',b_{k-1}']$.
\item Between consecutive steps insert finite batches of the remaining tasks. Fix an enumeration interleaving the rational $z\in(0,1/2)$ and the old rational $s\ge2$. After choosing $b_k'$, take the first $k+1$ terms and omit for now those with $z<b_k'$. For each retained parameter the profile is known. Give it another tolerance, with all its finitely many sides at once. Every parameter eventually receives arbitrarily small tolerances and the side ranges tend to $(0,\infty)$. Schedule also the templates and repetitions on the existing physical main parents by the diagonal rule of Section~\ref{continuous}. Increase the depth cutoff by at least one at each preparation. Take fresh grid errors tending to zero in addition to all accumulated requirements, imposing the estimates of Sections~\ref{newarrays} and~\ref{crossing} from the outset.
\end{enumerate}

At every fresh insertion place the new dyadic range below the previous fine lengths. At a mask insertion also refine the parent and template as specified after \eqref{floormask}. Use the simultaneous copies of Section~\ref{continuous} after finite rounds, scaling all related grids together and preserving the main gaps and shrinking fresh main sides. This does not change any normalized bound. At any finite step both the number of previous requirements and the number of previous grid descriptions are finite. For a given range $k$ the fixed-grid estimate continues to cover all later copies of its initial grids, since normalized constituent side bounds are unchanged. Every fresh entry made after its preparation meets the range's tail bounds, as do all copies of that entry. The procedure realizes all the required tests and the countable repetitions. In particular the lower bound on $m_0$ in range $k$ concerns selection from a finite active list. It imposes no lower bound on the label count at an existing entry. A bin with fewer labels is covered by \eqref{lowmissing}, including when its entire occurrence has fewer than $m_0$ labels. A mask added later to an old parent is subject to the current mask bounds, whereas a copy of an earlier mask remains with its original grid.

\subsection{Proof of Theorem~\ref{everycontinuous}}
Take all translations of the cubes, auxiliary members and main variants for $\B_0$ and adjoin the full main parents for $\B_-$. Put
\[
               \Psi(t)=1/p(1-1/t)\quad(t\ge1).
\]
The construction and \eqref{profileformula} give strict increase, continuity, $\Psi(1)=1$ and the asserted formula and equivalent at infinity. Section~\ref{outsideupper} gives the unrestricted upper bound $\Psi(t)$ for $\delta\ge\delta_0$. For smaller positive deficits, choose the interval containing $r(\delta)$ and apply Section~\ref{packetsection}. The finite-list estimates extend to the open output by exhaustion.

For a prescribed diameter $R>0$ take a parameter $s<t$. For new entries test on the scaled common set. Its part in any one crop has normalized volume at least $(1-e)p_s-4d\sigma$, whereas the member has volume at most $(1+61\epsilon)q_s$. Thus it suffices for strict activity to have
\[
             t\big((1-e)p_s-4d\sigma\big)>(1+61\epsilon)q_s ,
\]
which holds for all sufficiently small tolerances since $q_s=s p_s$ and $s<t$. Choose the physical side admitting diameter $R$ and one such crop for each label, with the same origin. Every private cell has at least one label, and every common cell is available in all full shapes. The crops therefore cover the middle cube off grid faces, giving the ratio at least
\[
                         \frac{(1-4\sigma)^d}{(1+e)p_s}.
\]
For old parameters use the same test from Section~\ref{continuous}. Send the tolerance to zero, then $s\uparrow t$ through the available parameters from below, using the new entries also at $t=2$ for this limit. Continuity of $p$ now gives $1/p(1-1/t)$ at every singleton. Inclusion gives the identity for every nonempty restriction.

Indicator recovery at the same point and diameter and recurrence are unchanged from Section~\ref{continuous}. The new entries have volume at least $p_{\min}u^d$ in their enclosing cube of side $u$. For a locally integrable $f$, the average of $|f-f(x)|$ over such a member through $x$ is bounded by $p_{\min}^{-1}$ times its average over the enclosing cube. These cubes shrink with the member, because a set of maximum-norm diameter $a$ has volume at most $a^d$. Cube differentiation therefore handles the new entries. The old estimates and unmarked shrinking parents give density for both families and the two native-class conclusions, since the cost at infinity has not changed and the new cost is comparable to the old one globally. Every unrestricted halo is at least one at each $t>1$ by testing on a member itself. Thus $j_d=1$ and this pair attains it. This proves the theorem.\hfill$\square$

\clearpage
\appendix
\linespread{0.965}\selectfont
\section{Finite duality and local differentiation error}\label{dual}

The first seven appendices supply the background used in the main text. Appendix~\ref{dual} develops finite duality. Appendices~\ref{translation} and~\ref{optimaltranslower} establish the translation bounds. For the arrays in Appendix~\ref{bands}, the label selection and estimates are in Appendices~\ref{sharptranslation}--\ref{coincidence}. The same preliminary arguments are included in \cite{paperfour} for the study of exceptional diameters.

We give the finite mixture and error arguments of \cite{paperone} here for completeness. The cost throughout uses the unrestricted halo. We call it doubling if $\Phi(2t)\le D\Phi(t)$ for all $t>0$ with some finite $D$. Weak type $(1,1)$ means that $|\{Mf>\lambda\}|\le C\|f\|_1/\lambda$ for all $f\in L^1$ and $\lambda>0$ with one constant $C$.

Write $\Phi=\Phi_\B$ and assume $\Phi(t)<\infty$ at each finite argument.
Testing a single region on subsets of relative measure tending down to $1/t$ shows $\Phi(t)\ge t$. Finiteness implies density. Indeed, approximate a bounded measurable set in measure by a finite union of boxes. Off their boundaries and the symmetric difference, an error above $\eps$ requires a maximal average of the difference indicator above $\eps$. The halo bounds this exceptional measure by a constant times the approximation error. Localize to remove boundedness. Uniform simple approximation now gives differentiation of bounded functions. Conversely, a density basis closed under all translations and positive dilations has finite halo at each finite argument. If $\Phi(t)=\infty$ at some $t>1$, finite subunions give indicator tests above $1/t$ at arbitrarily small relative cost in measure. Restrict each input to its active union and contract each list, together with this input, into the unit cube at diameter below $1/j$. If the contracted active union has volume $u_j>0$, take $\lceil 2^d(j+1)/u_j\rceil$ independent translations uniform on $[-1,1]^d$. Each point of the unit cube is covered by each trial with probability $u_j/2^d$, so a choice misses measure at most $2e^{-j-1}$. The total measure of the corresponding translated inputs is bounded by $(2^d(j+1)+1)$ times the original input-to-output ratio. For $j\ge1$ choose these ratios small enough that the sum of these bounds is below $1/2$. Almost every point is covered eventually. The union of the input sets then contradicts density on a set of positive measure in its complement.

For a nonempty finite list $\F=(R_i)$ put
\[
 U=\bigcup_i R_i,\quad d\nu=\ind_U\,dx/|U|,\quad
 g_i=\frac{|U|}{|R_i|}\ind_{R_i},\qquad g_\pi=\sum_i\pi_i g_i ,
\]
where $\pi$ ranges over probability vectors. Thus $\int h g_i\,d\nu=\av_{R_i}h$.
Set $\Phi^*(v)=\sup_{t\ge0}(vt-\Phi(t))$ and, for $a>0$, define
\begin{equation}\label{energy}
 e_\F(a)=\min_\pi\frac1a\int\Phi^*(ag_\pi)\,d\nu,\qquad
 \en(a,\rho)=\sup_{\F:\,\max_i\diam R_i<\rho}e_\F(a),\qquad
 \en(a)=\en(a,\infty).
\end{equation}
The minimum exists by lower semicontinuity. The energies increase weakly with $a$ since $\Phi^*$ is convex with $\Phi^*(0)=0$. We allow infinite values.

\begin{lemma}[Exact finite duality]\label{finite}
Without convexity or continuity of $\Phi$,
\begin{equation}\label{identity}
 e_\F(a)=\sup_{h\ge0\ {\rm simple\ on}\ U}
 \left(\min_i\av_{R_i}h-\frac1a\int\Phi(h)\,d\nu\right).
\end{equation}
In particular, if $0<b<e_\F(a)$, there is such an $h$ with minimum average $b$ and $\int\Phi(h)\,d\nu<ab$.
\end{lemma}
\begin{proof}
For any $\pi$, the minimum average is bounded by $\int hg_\pi\,d\nu$, and $ahg_\pi-\Phi(h)\le\Phi^*(ag_\pi)$. This gives the upper bound on the supremum. On the finite partition by membership in the $R_i$, the integral on the left before minimization is a supremum of affine payoffs in $\pi$, one for each choice of a height on each atom. For $b<e_\F(a)$ the open sets where these payoffs exceed $b$ cover the simplex. Take a finite subcover.

There is a lottery over these choices whose expected payoff exceeds $b$ against each $i$. To see this, let $K$ be the convex hull of their vectors of payoffs against the pure indices. The maximum of the finitely many affine payoffs has minimum strictly above $b$ on the compact simplex. Choose $b'$ strictly between $b$ and this minimum. If $K$ missed the closed orthant $H=\{z:z_i\ge b'\}$, take nearest points $y\in K$, $z\in H$. Then $v=z-y$ is nonzero with $v_i=(b'-y_i)_+$, and $v\cdot(x-y)\le0$ for all $x\in K$ by varying $y$ along segments. Normalizing $v$ to have sum one would give a probability vector against which every payoff is below $b'$, a contradiction. A point in $K\cap H$ gives the lottery.

Split every atom in the lottery proportions and assign the corresponding heights. By nonatomicity this realizes all the expected averages and the expected cost exactly, proving \eqref{identity}. If $m$ is the resulting minimum average and $b>0$, retain a fraction $b/m$ of each height in each atom and put zero elsewhere. The new cost is less than $(b/m)a(m-b)<ab$.
\end{proof}

Call a translation-invariant basis \emph{recurrent} if each finite list can be contracted by a common arbitrarily small positive factor into the basis. Closure under all translations and positive dilations implies recurrence. In the next result the cost uses the global halo at every diameter cutoff.

\begin{theorem}[Local error and the gap at one]\label{gap}
Let $\B$ be translation invariant with finite halo at every finite argument. For $Q_0=(0,1)^d$,
\begin{equation}\label{error}
 L_\B:=\inf_{a,\rho>0}\en(a,\rho)=
 \max_{\substack{f\ge0\ {\rm compactly\ supported}\\ \int\Phi(f)<\infty}}
 \esssup_{x\in Q_0}\big(\oD_\B f(x)-f(x)\big).
\end{equation}
The basis is positive exactly when $L_\B=0$. For a doubling halo, $L_\B$ is zero or infinity. In the latter case one function has infinite upper derivative almost everywhere on $Q_0$.

Under recurrence, positivity is equivalent to $\en(a)<1$ at some $a>0$. In this case $\Phi$ is doubling, $\en(a)\to0$ as $a\downarrow0$, and
\begin{equation}\label{weak}
 |\{M_\B f>\lambda\}|\le C\int_{\R^d}\Phi(|f|/\lambda)\qquad(\lambda>0).
\end{equation}
If the basis is recurrent and negative, then $\en(a)\ge1$ for every $a>0$, and $\en(a)=\infty$ at every argument if $\Phi$ is doubling.
\end{theorem}
\begin{proof}
If $\en(a,\rho)<c<\theta$, pairing with a minimizing mixture on any list of regions of diameter below $\rho$ with averages of $h\ge0$ above $\theta$ gives
\begin{equation}\label{pair}
 a(\theta-c)|U|\le\int_U\Phi(h).
\end{equation}
Open superlevel sets can be exhausted in measure by finite subunions. Apply \eqref{pair} to $h=f\ind_{\{f>M\}}$. For $\theta>L_\B$ choose the indicated $a,\rho,c$. The exceptional measure tends to zero as $M\to\infty$. The bounded truncations differentiate, so the upper error is at most $\theta$ almost everywhere and the lower derivative is at least $f$. This proves the upper bound, even without compact support. For finite $L_\B$ take a countable sequence of $\theta$ decreasing to $L_\B$. When $L_\B=0$ split signed or complex inputs into their nonnegative parts.

For the reverse bound let $0<b_j\uparrow L_\B$ strictly, including the case $L_\B=\infty$. The zero case is immediate. For any $\eps_j>0$ choose $a_j>0$ with $a_jb_j<\eps_j$. Since $\en(a_j,1/(j+1))\ge L_\B>b_j$, some list of diameter bound $1/(j+1)$ has $e_\F(a_j)>b_j$. Lemma~\ref{finite} gives a simple input with minimum average $b_j$ and normalized cost below $\eps_j$. Assign each region to one half-open unit lattice cube meeting it. Their group unions lie in the respective triple cubes and have multiplicity at most $3^d$ almost everywhere. Thus the sum of the costs over group unions is at most $3^d\eps_j|U|$ and their volumes sum to at least $|U|$. Some group has cost per unit volume at most $3^d\eps_j$. Translate its cube to $[0,1)^d$ and restrict the input to its union $V\subset[-1,2]^d$. Write $u=|V|$. Erase values at most $1/j$. The averages lose at most $1/j$, and the nonzero set has measure at most $j3^d\eps_j u$.

Take $\lceil4^d(j+2)/u\rceil$ independent translations uniform on $[-2,2]^d$. Each point in $Q_0$ is hit by a given translate of $V$ with probability $u/4^d$. Some choice therefore misses measure at most $2e^{-j-2}$. The maximum of the translated inputs has cost $O_d((j+2)\eps_j)$ and nonzero set of measure $O_d(j(j+2)\eps_j)$. Choose $\eps_j$ so these costs are summable and the latter measures sum to less than $1/2$. The supremum $f$ of the maxima is supported in $[-3,4]^d$. Since $\Phi\ge{\rm id}$, the terms are summable almost everywhere and their positive supremum is attained there. Hence $\int\Phi(f)<\infty$ even for discontinuous $\Phi$, after a null modification. Almost every point of $Q_0$ is covered eventually, so $\oD_\B f\ge L_\B$ there, while $f=0$ on at least half the cube. This proves \eqref{error} and attainment.

Recurrence preserves every normalized incidence partition at arbitrarily small scales, giving $\en(a,\rho)=\en(a)$. If $\en(a)<c<1$, use \eqref{pair} with $\theta=1$ to obtain \eqref{weak}. With $c<\theta<1$ fixed, testing $t\ind_E$ gives
$\Phi(t/\theta)\le\Phi(t)/[a(\theta-c)]$ for $t>1$. Iterate to a factor at least two. For $1/2<t\le1$ use $\Phi(2t)/\Phi(t)\le2\Phi(2)$, and below this range the quotient is two. This gives doubling at all positive arguments. For any doubling constant $D>2$ we have
$2vt-D\Phi(t)\le v(2t)-\Phi(2t)$. Taking the supremum and using the normalization in \eqref{energy} yields
\[
 \Phi^*(2v/D)\le D^{-1}\Phi^*(v),\qquad
 \en(2a/D,\rho)\le\tfrac12\en(a,\rho).
\]
Iteration from any finite value of $\en(a,\rho)$ gives $L_\B=0$. Hence in the doubling case $L_\B>0$ forces all these energies to be infinite. Under recurrence iteration from a finite unrestricted value gives $\lim_{a\downarrow0}\en(a)=0$ by monotonicity. Conversely $L_\B=0$ under recurrence gives a global value below one.
\end{proof}

\section{Translation tests and the lower bound}\label{translation}

We give the lower estimates from \cite{papertwo}. The estimates for a maximal operator require translation invariance and do not require arbitrarily small sets. They therefore apply even to a subfamily at a single prescribed diameter. Write
\[
        \ell(t)=\frac{1+\log^+ t}{\log(e+\log^+ t)}\quad(t>0),\qquad \ell(0)=1.
\]
For a nonempty family of open regions the ratio $\Phi(t)/t$ is nondecreasing for $t>1$. Indeed, given $1<s<t$, fix a finite list active for $E$ at level $1/s$. Keep exactly the fraction $s/t$ of $E$ on each atom of membership in the listed regions, using nonatomicity. Every region is still strictly active at level $1/t$. Finite exhaustion of the open superlevel set proves the assertion. We can therefore interpolate lower bounds between consecutive test heights.

\subsection{A lower bound from random translations}

\begin{theorem}[The translation alternative]\label{transgap}
Let $\B$ be a translation-invariant Busemann--Feller basis in $\R^d$ with finite halo at every finite argument. Either $M_\B$ has weak type $(1,1)$ or
\[
 \Phi_\B(t)\gtrsim t\,\frac{\log t}{\log\log t}\qquad(t\ge e^e).
\]
The estimate in the second alternative has an absolute implied constant. In particular, if the basis fails to differentiate its native class, this lower bound holds even on every restriction to diameters below a fixed positive number.
\end{theorem}
\begin{proof}
Write $\Phi=\Phi_\B$ and
\[
 c_G(z)=|G\cap(G+z)|,\qquad e(G)=|G|^{-3}\int c_G^2 .
\]
Consider two ways to obtain a list $G_1,\ldots,G_m$ for which
\[
 \max_i\frac1m\sum_{j=1}^m
 \frac{\int c_{G_i}(z)c_{G_j}(z)\,dz}{|G_i|^2 |G_j|}\le\eta
 \tag{T}\label{translist}
\]
at arbitrarily small $\eta>0$. If $\inf e(G)=0$, take a single region. Alternatively suppose that for every $\eps>0$ there are arbitrarily long lists with
\[
 \sup_z|G_i\cap(G_j+z)|\le\eps\min(|G_i|,|G_j|)\qquad(i\ne j).
\]
By Fubini the numerator in \eqref{translist} equals $\int |G_i\cap(G_j+z)|^2\,dz$. Bounding one factor by its supremum gives $\eps+1/m$ in \eqref{translist}, since $e(G_i)\le1$.

\smallskip\noindent\emph{If neither list is available.}
Suppose $e(G)\ge 2c>0$ uniformly, and the lengths of the above lists are bounded by $m_0$ for some fixed $0<\eps<1$. We first verify
\[
 |G+G-G|\lesssim_{\B,c,d}|G|.
\]
Put $S=\{z:c_G(z)>c|G|\}$. From $\int c_G=|G|^2$ and $c_G\le|G|$ we obtain $c|G|\le |S|\le |G|/c$. Since every $G+z$ with $z\in S$ is active for $\ind_G$ at $c$, we have $|G+S|\le\Phi(1/c)|G|$.

Here are the details of the sumset step, using the minimum-growth argument of Petridis \cite[Proposition 2.1]{petridis}. Take the finite index sets $A,B$ of dyadic cubes of side $h$ whose closures are contained in $G,S$, respectively. Both sets being approximated are bounded and open, using translation continuity for $S$. For sufficiently small $h$,
$h^d\#(A+B)\le |G+S|$ and $h^d\#B\ge|S|/2$.
Choose $\varnothing\ne X\subset B$ minimizing $b_0=\#(X+A)/\#X\le 2\Phi(1/c)/c$. Then
\[
 \#(D+X+A)\le b_0\#(D+X)
\]
for every finite $D$. Indeed, insert $u+X$ in order for $u\in D$. If $u+Y$, $Y\subset X$, is its overlap with the preceding union, $u+Y+A$ is already present in the enlarged union. Hence the increase there is at most $\#(X+A)-\#(Y+A)\le b_0(\#X-\#Y)$. Take $D=A$. For each element of $A+A-A$ fix a representation $p-q$ with $p\in A+A$, $q\in A$. The injection $(p-q,x)\mapsto(p+x,q+x)$ gives
$\#(A+A-A)\#X\le\#(A+A+X)\#(A+X)\le b_0^3(\#X)^2$.
The triple sum of the inner approximations to $G$ is covered by $\#(A+A-A)$ cubes of side $3h$. The inner approximations by closed cubes increase to $G$ under dyadic refinement. Since $h^d\#X\le |S|\le |G|/c$, passage to their triple sums gives $|G+G-G|\le 3^d(2\Phi(1/c)/c)^3|G|/c$.

Write $\mathcal H_\alpha(E)=\{M_\B\ind_E>\alpha\}$, and use $\mathcal H^-_\alpha$ for the reflected basis, with the same halo. From a finite active list select by decreasing volume, skipping a region $R$ if it meets a retained $G$ and a translate $K$ of $R$ satisfies $|K\cap G|>\eps|K|$. The retained multiplicity is at most $m_0$. Indeed for a pair meeting at a common point, rejection of the later region would have followed from any translated overlap exceeding $\eps$ times its volume, which is the smaller of the two volumes. Every skipped $R$ charged to $G$ lies in
\[
 G+K-K\subset
 \mathcal H^-_\eps\big(\mathcal H_\eps(G+G-G)\big).
\]
Indeed $K+G-G$ lies in the inner halo by translating $K\cap G$. For $a\in K$ and $g\in G$, the region $a+g-K$ meets that halo on $a+g-(K\cap G)$. Its relative intersection exceeds $\eps$. The union charged to $G$ therefore has measure at most $\Phi(1/\eps)^2|G+G-G|$ by reflection and two applications of the halo estimate, independently of the skipped list. Summing over the retained regions for an input $|f|$ at height $\lambda$ gives the bound $C m_0\|f\|_1/\lambda$. Finite exhaustion proves weak type $(1,1)$.

\smallskip\noindent\emph{The consequence of \eqref{translist}.}
Let $a_k=\Prob\{\operatorname{Poisson}(1)\ge k\}$. For fixed $k\ge2$ choose $\eta\le a_{k-1}^2/16$ and a list satisfying \eqref{translist}. Put all shapes in $[-D,D]^d$. In $[-L-D,L+D]^d$ take independent Poisson processes of translation vectors, with intensity $1/(m|G_i|)$ for type $i$. Equivalently the count of each type is Poisson with mean its intensity times the box volume, and given the count its vectors are independent uniform points. For disjoint measurable center sets the counts of each type are independent Poisson variables with means equal to the intensity times the corresponding volumes. In fact, conditionally on the total count $r$ of that type, the joint generating function on sets of relative volumes $p_l$ is $(1+\sum_l p_l(z_l-1))^r$. Averaging in $r$ gives $\prod_l\exp((\E r)p_l(z_l-1))$. In $Q=[-L,L]^d$ the covering count $N(x)$ has the Poisson law of mean one. Put $E=Q\cap\{N\ge k\}$. Then $\E|E|=a_k|Q|$.

Insert a specified additional copy $u+G_i$, $u\in Q'=[-L+D,L-D]^d$. Recompute $E$ with count $N+\ind_{u+G_i}$. The inserted copy's average of $\ind_E$ has mean $a_{k-1}$. For two points of this copy the remaining counts are sums of their common Poisson count and two independent residual counts, all three independent by splitting the center sets. Conditional on the common count, the threshold events are independent. The residual counts have the same mean because both total counts have mean one. Thus, writing $C$ for the common count and $p(C)$ for the conditional probability of either event, their covariance is $\Var(p(C))\le\E(p(C)-p(0))^2\le\Prob(C>0)$. This probability is bounded by the mean
\[
 m^{-1}\sum_j c_{G_j}(x-y)/|G_j|.
\]
Averaging over two uniform points of the inserted copy gives variance at most $\eta$ by \eqref{translist}. Chebyshev gives activity above $a_{k-1}/2$ with probability at least $3/4$.

The expected sum of volumes of actual active copies with centers in $Q'$ is therefore at least $3|Q'|/4$. Indeed, for each type one may remove a distinguished point in the sum over centers and integrate it back against the intensity, by $r\Prob(Z=r)=(\E Z)\Prob(Z=r-1)$ for a Poisson count $Z$. This applies to the test recomputed with the distinguished point inserted. Let $V$ be the union of these active copies. This is a random finite union inside $Q$, and $|V|\le\Phi(2/a_{k-1})|E|$ whenever $|E|>0$. If $|E|=0$ then $V=\varnothing$. Cauchy--Schwarz on the product of space and probability gives
\[
 \frac34|Q'|\le \E\int_Q\ind_V N
 \le (\E|V|)^{1/2}\left(\int_Q\E N^2\right)^{1/2}.
\]
Since $\E N^2=2$ on $Q$, we obtain
\[
 \Phi(2/a_{k-1})a_k |Q|\ge 9|Q'|^2/(32|Q|).
\]
Let $L\to\infty$. Now $ka_k\le a_{k-1}$ by the Poisson identity, so for $t_k=2/a_{k-1}$ we have $\Phi(t_k)/t_k\ge9k/64$. Also $t_{k+1}=2/a_k\le2e\, k!$. Thinning on finite incidence atoms makes $\Phi(t)/t$ nondecreasing. Since $\log t/\log\log t\lesssim k$ on $[t_k,t_{k+1}]\cap[e^e,\infty)$ this proves the bound. We refine the coefficient below. If any small-diameter restriction had weak type $(1,1)$, every $f\in L^1$ would differentiate. Indeed for $g$ continuous of compact support the limiting error for $f$ is bounded by the restricted maximal function of $f-g$ plus $|f-g|$. At height $\delta>0$ the exceptional measure is $O(\|f-g\|_1/\delta)$ and can be made arbitrarily small. Recall $\Phi\ge{\rm id}$. This proves the last assertion.
\end{proof}

\section{The sharp constant in the translation estimate}\label{optimaltranslower}

An insertion of several translates uses their common intersection as input and measures their entire union as output.
\begin{theorem}[Sharp coefficient]\label{sharpcoefficient}
Let $d\ge1$. If a translation-invariant Busemann--Feller basis in $\R^d$ has finite halo at every finite argument and its maximal operator fails weak type $(1,1)$, then
\begin{equation*}\tag{C.a}\label{optimalbound}
              \liminf_{t\to\infty}\frac{\Phi_\B(t)}{t\ell(t)}\ge 2^d .
\end{equation*}
In particular the lower bound holds for a negative density basis with finite halo.
\end{theorem}
\subsection{From a common intersection to a lower bound}

\begin{lemma}[Insertion of several translates]\label{multicopy}
Suppose there are constants $b\ge1$, $0<c<1$ and an integer $n$ such that for every region $G$ one can choose a family of at most $n$ translates with common intersection of volume at least $c|G|$ and union of volume at least $b|G|$. Under the hypotheses of Theorem~\ref{sharpcoefficient}, the lower limit in \eqref{optimalbound} is at least $b$.
\end{lemma}
\begin{proof}
Use the arbitrarily small bounds $\eta$ in \eqref{translist} supplied by Theorem~\ref{transgap}. For every $G_i$ in the list choose such a union $O_i$ and a Borel subset $H_i$ of the common intersection of measure exactly $c|G_i|$. Translate each configuration as a whole so that one of its constituents is $G_i$. Thus $H_i\subset G_i$. In particular $c_{H_i}\le c_{G_i}$. Put
\[
 b_*=\frac1m\sum_i |O_i|/|G_i|\in[b,n].
\]
Fix $0<\tau,\eps<1$. Repeat the center construction of Theorem~\ref{transgap} with intensities $\tau/(m|G_i|)$, choosing the enclosing margin $D$ large enough for all the $O_i$. At each center of type $i$ place both $H_i$ and $O_i$ with that center. In $Q$ the respective counts $N_H,N_O$ have Poisson means $\tau c,\mu=\tau b_*$. They may be dependent.

For each fixed $k\ge2$ take $\eta$ sufficiently small as specified below before choosing the list and then the enclosing boxes. Let $a_k=\Prob\{\operatorname{Poisson}(\tau c)\ge k\}$, $E=Q\cap\{N_H\ge k\}$, and $t_k=((1-\eps)c a_{k-1})^{-1}$. Insert the whole configuration of type $i$ at $u\in Q'$ and recompute $E$. Then $|E\cap(u+H_i)|/|G_i|$ has mean $c a_{k-1}$ and variance at most
\[
 \frac{\tau}{m}\sum_j
       \frac{\int c_{H_i}c_{H_j}}{|G_i|^2|G_j|}\le\tau\eta .
\]
Indeed the two-point common center calculation uses $H_j$ for the remaining process, and both inserted test points range over $u+H_i$. The normalization uses $|G_i|$ throughout. Take $\tau\eta<\eps^3 c^2 a_{k-1}^2$. With probability at least $1-\eps$ the tested fraction exceeds $1/t_k$, so every constituent translate is active.

For the original process count $O_i$ once for each successful center in $Q'$. By the insertion identity of Theorem~\ref{transgap} the expected sum of these volumes is at least $(1-\eps)\mu|Q'|$. Their multiplicity is bounded by $N_O$ and their finite union lies in the halo of $E$. Its volume is therefore at most $\Phi_\B(t_k)|E|$ in each realization, also when $|E|=0$. Apply Cauchy--Schwarz in space and probability to the indicator of this finite union times $N_O$. Since $\E|E|=a_k|Q|$ and $\E N_O^2=\mu+\mu^2$,
\[
 (1-\eps)^2\mu^2 |Q'|^2\le
    \Phi_\B(t_k)a_k |Q|^2(\mu+\mu^2).
\]
Sending the box size to infinity gives
\[
 \Phi_\B(t_k)a_k\ge(1-\eps)^2\frac{\mu}{1+\mu},\qquad
 \frac{\Phi_\B(t_k)}{t_k}\ge(1-\eps)^3\frac{b}{1+\tau b}\,k .
\]
Here $ka_k\le\tau c a_{k-1}$ and $v/(1+\tau v)$ increases. The list may depend on $k$, but the test heights depend only on $k,\eps,\tau,c$. Since $a_k\sim e^{-\tau c}(\tau c)^k/k!$ at fixed $\tau,c$, Stirling gives $\ell(t_{k+1})\sim k$. Interpolate by thinning and then let $\eps,\tau\downarrow0$.
\end{proof}

Already two translates exclude coefficient one in every dimension. Indeed $c_G$ is continuous, equals $|G|$ at zero and vanishes sufficiently far away. Choose $z$ with $c_G(z)=c|G|$. Then $G$ and $G+z$ have union of measure $(2-c)|G|$. Apply Lemma~\ref{multicopy} and let $c\downarrow0$. For products of one-dimensional sets the coordinatewise construction gives $2^d$ by using all combinations. The next argument gives the same bound without any product assumption.

\subsection{A uniform common intersection for arbitrary shapes}

\begin{lemma}[Expected union of translates]\label{expected18}
Given $d$ and $\zeta>0$, for all sufficiently large $n=n(d,\zeta)$ the following holds. If measurable $A,B\subset\R^d$ satisfy $0<|B|\le|A|<\infty$ and $u_1,\ldots,u_n$ are independent and uniform on $A$, then
\[
                 \E\big|\textstyle\bigcup_{i=1}^n(B+u_i)\big|
                  \ge(2^d-\zeta)|B|.
\]
\end{lemma}
\begin{proof}
We derive the ball comparison of Balister, Bollob\'as, Leader and Tiba \cite[Theorem 1.1]{bblt}. For clarity, set $f=\ind_A*\ind_B/|A|$ and $P_n(s)=1-(1-s)^n$. The expectation equals $\int P_n(f)$. Let $f_0$ be the corresponding convolution for centered balls of the same volumes. For $v>0$ let $D_v=\{f>v\}$ and write $D_v^*$ for its centered rearrangement. The classical Riesz--Sobolev inequality \cite[(1)]{rieszsob} states that for finite-measure measurable sets $A,B,C$ in $\R^d$,
\[
     \int_C \ind_A*\ind_B\le\int_{C^*}\ind_{A^*}*\ind_{B^*},
\]
where the starred sets are centered balls of the respective measures. Here $C=D_v$ is measurable with $|D_v|\le |B|/v$ by Tonelli, since $f\ge0$ and $\int f=|B|$. Thus
\[
 \int(f-v)_+=\int_{D_v}(f-v)\le\int_{D_v^*}(f_0-v)\le\int(f_0-v)_+ .
\]
Also $\int f=\int f_0=|B|$. The direction for the concave function $P_n$ follows from
\[
  \int P_n(f)=n\int f+\int_0^1 P_n''(v)\int(f-v)_+\,dx\,dv
              \ge\int P_n(f_0).
\]

It suffices to treat $0<\zeta<1$. Write $L=2^d$, $h=\zeta/(dL)$, $\gamma=(h/2)^d/(2L)$ and take $n\ge\gamma^{-1}\log(2L/\zeta)$. For $r=|B|/|A|\le1/(2L)$ use $f\le r$ and the decrease of $P_n(s)/s$ to get $\int P_n(f)\ge 2L(1-e^{-n/(2L)})|B|$. Otherwise scale the comparison balls so that the $B$-ball has radius one. The $A$-ball has radius at least one and volume at most $2L$ times that of the unit ball. For $|x|<2-h$ the overlap in the convolution contains the ball of radius $h/2$ about $x/2$. Hence $f_0(x)\ge\gamma$ there, and the expectation divided by $|B|$ is at least
\[
 (2-h)^d(1-e^{-n\gamma})\ge(L-\zeta/2)(1-\zeta/(2L))\ge L-\zeta .
\]
\end{proof}

\begin{lemma}[Common intersection and large union]\label{common18}
For every $d$ and $0<\xi<1$ there are $n\in\N$ and $c>0$ depending only on $d,\xi$ such that every bounded nonempty open $G\subset\R^d$ admits translations $u_i$ with
\begin{equation*}\tag{C.b}\label{gain18}
 \big|\textstyle\bigcap_{i=1}^n(G+u_i)\big|\ge c|G|,\qquad
 \big|\textstyle\bigcup_{i=1}^n(G+u_i)\big|\ge(2^d-\xi)|G| .
\end{equation*}
\end{lemma}
\begin{proof}
Write $L=2^d$ and fix $n\ge2L$ large enough in Lemma~\ref{expected18} with $\zeta=\xi/4$. Normalize $|G|=1$ inside this geometric proof. Scaling the resulting translations back establishes the original statement. Set
\[
 h(v)=|G\cap(G+v)|,\quad S_a=\{v:h(v)>a\},\quad
 \beta=1/(2n),\quad V=|S_\beta|>0 .
\]
The following estimates must be uniform even for arbitrarily small $V$. Let
\[
 N_a(x)=G\cap(x+S_a),\qquad f_a(x)=|N_a(x)|,\qquad
 m_a=V^{-1}\int_G f_a,\qquad 0<a\le\beta.
\]

\smallskip\noindent\emph{A finite choice of thresholds.}
Choose
\[
 0<\rho<\min\left\{\frac{\beta}{4},
       \frac{\xi}{4\{L+n^2(1+16/\beta)\}}\right\},\qquad
 \Delta=\frac{\rho^2}{2n},\qquad m=1+\lceil(n+1)/\Delta\rceil .
\]
Starting at $a_1=\rho/2$, take
\[
 C_j=1+\left\lceil n(n-1)a_j^{-n}\right\rceil,\qquad
 a_{j+1}=\min\left\{a_j/2,\rho^2/(4C_j^2)\right\}
 \quad(1\le j<m),
\]
with $C_m$ defined by the same formula. Put $C=C_m$. The positive fraction we will use is
\[
 c=\min\left\{a_m^n/4,\ \rho^2/(4C^{n+2}),\
           \frac{\xi\rho}{4n}\left(\frac{\beta}{2C}\right)^n\right\}.
\]
Suppose to the contrary that \eqref{gain18} fails for these choices.

\smallskip\noindent\emph{The sizes of the neighborhoods.}
For each $a=a_j$ we have
\begin{equation*}\tag{C.c}\label{sizes18}
 |S_a|\le C_j V,\qquad
 |\{x\in G:f_a(x)>nV\}|\le c C_j^n,\qquad m_a\le n+1 .
\end{equation*}
Call shifts separated if their pairwise differences are outside $S_\beta$. Any $n$ separated shifts give union volume at least $n-\binom n2\beta>L$. If $S_a$ contains $C_j$ separated shifts, sample $n$ times from them independently with replacement. By Jensen's inequality on $G$, the expected common intersection inside $G$ is at least $a^n$. The contribution of repetitions is at most $\binom n2/C_j<a^n/2$, and that of distinct samples is at most $c\le a^n/4$ by the assumed failure. This contradiction gives the first bound by covering $S_a$ with translates of $S_\beta$ about a maximal separated family.

For $f_a(x)>nV$, choose successively $n$ separated shifts from $(x-G)\cap S_a$. Its measure is $f_a(x)$ by symmetry. At each step at most $(n-1)V$ is forbidden, so the measure of ordered choices is at least $V^n$. Each such tuple has common intersection of measure less than $c$. Fubini bounds the exceptional measure by $c|S_a|^n/V^n$. Since $f_a\le C_jV$ everywhere, $m_a\le n+c C_j^{n+1}\le n+1$.

\smallskip\noindent\emph{An almost transitive relation.}
The sequence $m_{a_j}$ is nondecreasing, so some consecutive $a=a_j$, $a'=a_{j+1}$ have $m_{a'}-m_a\le\Delta$. Write $S=S_a$ and join $x,y\in G$ when $x-y\in S$. The measure of ordered triples with two edges from $x$ and a missing edge between $y,z$ is
\[
 T=\int_G\int_{N_a(x)}\int_{N_a(x)}
                   \ind_{\{y-z\notin S\}}\,dz\,dy\,dx
 \le a'|S|^2+\int_G f_a(y)(f_{a'}(y)-f_a(y))\,dy .
\]
For the first term fix $y-x,z-x\in S$. If $h(y-z)\le a'$, the possible $x$ have measure at most $a'$. Otherwise the missing pair lies in the difference of the two neighborhoods of $y$, with at most $f_a(y)$ choices in measure for the center. Outside the exceptional set in \eqref{sizes18} use $f_a\le nV$. On that set both functions are at most $CV$. Hence
\[
 \frac{T}{V^2}\le a'C_j^2+n(m_{a'}-m_a)+cC^{n+2}
              \le \rho^2/4+\rho^2/2+\rho^2/4=\rho^2.
\]

\smallskip\noindent\emph{A partition cutting few edges.}
Choose a set $P\subset G$ of measure $\rho$ where $f_a$ takes its largest values, splitting a level set if necessary. For a threshold $s$ we have $f_a\ge sV$ on $P$ and $f_a\le sV$ on $G'=G\setminus P$, up to null sets. In fact $f_\beta\le V$, $f_\beta\le f_a$, and $\int_G f_\beta=\int_{S_\beta}h\ge\beta V$. Splitting this integral over $P$ and $G^\prime$ gives $\beta\le\rho+(1-\rho)s$, hence $s\ge\beta/2$.

Partition $G'$ into countably many pieces $B_i$ of measure at most $sV$ so that
\begin{equation*}\tag{C.d}\label{cut18}
 \sum_{i\ne j}\int_{B_i}\int_{B_j}\ind_S(y-z)\,dz\,dy\le 8\rho V.
\end{equation*}
To do so put $N(y)=G'\cap(y+S)$. Separate the points with $|N(y)|<\rho V$ into measurable pieces of measure at most $sV$. Ordered edges incident to them cost at most $2\rho V$. Draw independent uniform points from all of $G'$, including the low-degree set. Assign each remaining $y$ to the first sampled point in $N(y)$. For each such $y$ the probability of remaining unassigned after $l$ draws is at most $(1-\rho V/|G^\prime|)^l$. Thus almost surely the unassigned set is null by Fubini, and every sampled point satisfies $f_a\le sV$ by countable subadditivity. Each class lies in the neighborhood of its sampled point by symmetry of $S$, so its measure is at most $sV$. For two remaining points the first sample belonging to the union of their neighborhoods is uniformly distributed in that union. Hence the probability of separation is
\[
 \frac{|N(y)\triangle N(z)|}{|N(y)\cup N(z)|}
 \le\frac{|N(y)\triangle N(z)|}{\rho V}.
\]
The integral of the numerator over ordered edges in $G'$ is at most $2T$, by counting the third point in each of the two set differences. Thus the expected total cut is at most $2\rho V+2T/(\rho V)\le4\rho V$, proving \eqref{cut18} for some realization. One can assign the null remainder to the first piece without affecting any estimate. Measurable pieces can be taken Borel up to null sets since translating a null modification changes no translated volume.

\smallskip\noindent\emph{Sampling the shifts.}
Choose $x$ uniformly in $P$ and then $u_1,\ldots,u_n$ independently and uniformly in $A=(x-G)\cap S$, of measure $f_a(x)\ge sV$. For each such $x$, we have $|A|\ge|B_i|$ for every piece. Lemma~\ref{expected18} bounds from below the expected union of the $n$ translates of each $B_i$. To sum these inequalities put $g_i=\ind_{B_i}*\ind_A/|A|$. For different pieces, translates by the same shift are disjoint. For two distinct shift indices the expected pairwise intersection is $\int g_i g_j$. We have
\[
 \sum_{i\ne j}\int g_i g_j
 =\frac1{|A|^2}\sum_{i\ne j}\int_{B_i}\int_{B_j}c_A(y-z)\,dz\,dy
 \le a+\frac{8\rho V}{|A|}.
\]
Indeed off $S$ use $c_{G'}\le h\le a$ and $\int c_A=|A|^2$. On $S$ apply \eqref{cut18} and $c_A\le|A|$. The first two terms of inclusion-exclusion, or finite truncation followed by a limit, give
\[
 \E\big|\textstyle\bigcup_{k=1}^n(G+u_k)\big|
 \ge (L-\xi/4)(1-\rho)-n^2(a+16\rho/\beta)>L-\xi/2
\]
by the choice of $\rho$ and $a<\rho$.

Finally the probability that the common intersection has volume below $c$ is bounded by
\[
 \frac{c|S|^n}{\rho(sV)^n}\le \frac c\rho(2C/\beta)^n
       \le \xi/(4n).
\]
Indeed for each such tuple in $S^n$ the eligible conditioning points $x\in P$ lie in that intersection. The joint density of $x$ and the tuple is bounded by $1/(\rho(sV)^n)$ on its support. Integrate over $x$ and then over the tuples. The union always has volume at most $n$. On the complementary event it has volume less than $L-\xi$ by assumption. Thus its expectation is at most $L-3\xi/4$, a contradiction.
\end{proof}

Combining Lemmas~\ref{multicopy} and~\ref{common18} and sending $\xi\downarrow0$ proves \eqref{optimalbound}. A negative basis cannot have weak type $(1,1)$, since finite native integral implies $L^1$ integrability and a weak bound would give differentiation by continuous approximation.

\section{Labels, forests and finite grid comparisons}\label{sharptranslation}

We construct a family of finite sets of labels. A cell of a main array either carries a single ordinary label or carries a whole path of labels from one of several columns. The fraction of labels participating in a column decreases geometrically with depth. This allows us to discard labels below an already crowded part of a path at low cost. We will use the construction with the sizes specified in Appendix~\ref{optimaltrans}.

\subsection{Partitions and simultaneous selection}

For a sufficiently large integer $D$ set $J=2^D$. There are $J$ columns. Write
\[
 X_j=J^{32(J+j)},\qquad
 W_j=2^{\lfloor\log_2(X_j/\log X_j)\rfloor}\quad(1\le j\le J),
 \qquad M=W_J .
\]
At level $1\le i\le D$ use $M_i=4^iM$ labels $(i,r)$, $1\le r\le M_i$, each of weight $b_i=1/(D M_i)$. Thus their total weight over all levels is one. Put $B=D M_D$. We will use
\[
 W_{j-1}\le4J^{-32}W_j\ (j\ge2),\qquad
 \log(e+B^2)\le6\log X_1,\qquad
 DJ\log(M_D+1)=o(W_1).
\]
These follow from $X_J<X_1^2$ and $4^D=J^2$.

Only these three bounds, the integrality of the block sizes and the powers of two are used in the selection argument. Hence we may also use the smaller sizes of Appendix~\ref{optimaltrans} throughout that argument.

In column $j$ take as participants at level $i$ the indices
\[
 P_{ij}=\{1\le r\le M_i:r\equiv j\pmod {2^i}\}.
\]
Each label participates in exactly $J/2^i$ columns. Partition $P_{ij}$ into $n_{ij}=2^i M/W_j$ numbered blocks of $W_j$ labels each. This is integral since the $W_j$ are powers of two. In each column form a binary forest by giving block $v$ the children $2v-1,2v$ at the next level. A uniformly chosen leaf visits a uniformly distributed block at every level.

\begin{lemma}[Sparse selections]\label{partition17}
The partitions can be chosen so that for each $i$ and every set $A$ of $s\le M_i/J^8$ indices at that level,
\[
 \sum_{j=1}^J\ \sum_{\substack{V\text{ a block of }P_{ij}\\
                 |V\cap A|\ge W_j/D}} |V\cap A|\le 8s .
\]
Here vertical bars on finite sets denote cardinality.
\end{lemma}
\begin{proof}
For each pair $(i,j)$ independently permute its participants into the numbered slots uniformly. Fix $i$, put $m=M_i$ and take $s>0$. Call a block in the inner sum heavy. There are at most $\lfloor Ds/W_j\rfloor$ such blocks in column $j$. By listing their numbers with dummy entries, the total number of choices of candidate blocks is at most
\[
 \prod_j(m+1)^{\lfloor Ds/W_j\rfloor}
 \le\exp\big(DsJ\log(m+1)/W_1\big)\le e^s .
\]
If there are at least $8s$ incidences, specify $8s$ distinct pairs $(j,r)$ with $r\in A$, in at most $(eJ/8)^{8s}$ ways. For prescribed blocks and pairs, the probability of all these incidences is at most $(DJs/m)^{8s}$. Indeed in column $j$ at most $Ds$ of the $m/2^i$ slots are specified. For $k$ prescribed participants and $v$ specified slots, the probability is $\binom vk/\binom{m/2^i}k\le(v/(m/2^i))^k$, interpreted as zero for $v<k$. We count fixed candidate blocks before testing the incidences, without conditioning on their being heavy. A nonparticipant gives probability zero. Multiply over columns and include the at most $(em/s)^s$ choices of $A$. The failure probability for this $i,s$ is at most
\[
 \big[e^2(eDJ^2/8)^8(s/m)^7\big]^s\le (C J^{-32})^s .
\]
Here $D\le J$ and $(s/m)^7\le J^{-56}$. Summing gives at most $DCJ^{-32}/(1-CJ^{-32})<1$ for large $D$. Fix successful partitions.
\end{proof}

\begin{lemma}[Selection along paths]\label{prune17}
Let $A_i$ be arbitrary sets of indices at the respective levels, of total weight $w=\sum_i b_i|A_i|$. For any one designated column we can keep weight at least $31w/32$ so that every path in the column carries at most $34W_j$ kept labels. If $|A_i|\le M_i/J^8$ for every $i$, a single selection of weight at least $3w/4$ has this property in every column.
\end{lemma}
\begin{proof}
In a tested column $j$ let $q_i=|A_i\cap V_i|/W_j$ on a path visiting blocks $V_i$. Delete the selected labels of a block if $\sum_{h<i}q_h\ge33$. The decision depends only on its strict ancestors. Use the original $A_i$ for all decisions, taking the union of deletions over tested columns. Up to and including the first crossing the sum is at most $34$. This proves the path bound, also if no crossing occurs.

Write $\E_j$ for expectation over a uniform leaf. Then
\[
 (D2^i)^{-1}\E_j q_i=b_i|A_i\cap P_{ij}|
\]
since $\E_j q_i=|A_i\cap P_{ij}|/(n_{ij}W_j)$. The identity also holds on restricting the sum to any subcollection of blocks, with the expectation of $q_i$ times its indicator on the left. The strict ancestors with $q_h<1/D$ contribute less than one in total. On deletion those with $q_h\ge1/D$ therefore contribute at least $32$. The weight deleted by this column is at most
\[
 \frac1D\E_j\sum_i 2^{-i}q_i\ind_{\{\sum_{h<i}q_h\ge33\}}
 \le\frac1{32D}\E_j\sum_h2^{-h}q_h\ind_{\{q_h\ge1/D\}},
\]
using $q_i\le1$ and $\sum_{i>h}2^{-i}\le2^{-h}$. The last expression is one thirty-second of the weight of the selected incidences in heavy blocks. This costs at most $w/32$ for one column and at most $8w/32$ over all columns under the size hypothesis, by Lemma~\ref{partition17}.
\end{proof}

\subsection{Realizing all labels on one grid}

A random symbol is chosen by the following rule.
\begin{itemize}
\item With probability $1-\sum_j e^{-X_j}$ take an ordinary symbol. Choose a level uniformly and then an index uniformly at that level. Output just this label.
\item With probability $e^{-X_j}$ take a symbol of type $j$. Choose a uniform leaf of column $j$ and output all the labels of the blocks on its path.
\end{itemize}
The full symbol records the single label or the pair consisting of column and leaf. A participating label at level $i$ is present conditionally on type $j$ with probability $1/n_{ij}=2^iW_j/M_i$.

Use a grid of $m$ open intervals of length $\delta=1/m$ in $(0,1)$, indexed from zero. Assign independent symbols with this law. Let $G_{ir}$ be the union of cells carrying $(i,r)$ and $E_j$ the union of cells of type $j$. We choose $m$ and the symbols so that each full symbol has frequency between half and twice its probability. In particular,
\[
 |E_j|\asymp e^{-X_j},\qquad |G_{ir}|\asymp b_i,\qquad
 |G_{ir}\cap E_j|\asymp e^{-X_j}\frac{2^i W_j}{M_i}
 \quad(r\in P_{ij}),
\]
with zero intersection for nonparticipants. Indeed $DJ\sum_j W_j e^{-X_j}=o(1)$. The $E_j$ are disjoint, and the $G_{ir}$ together cover every open cell.

We also require a comparison uniform over shifts. For this purpose alone place independent symbols $\xi_v$ of the same law at all sites $-m\le v<2m$, including the original sites. For each list of $k\le 2B$ distinct integers $a_1,\ldots,a_k\in[0,m]$ and every nonnegative function $H$ of $k$ symbols, require
\begin{equation*}\tag{D.a}\label{site17}
 \int_0^2 H\big(\xi_{\lfloor mx\rfloor-a_1},\ldots,
                  \xi_{\lfloor mx\rfloor-a_k}\big)\,dx
 \le4\,\E H(\xi'_1,\ldots,\xi'_k)
\end{equation*}

for independent symbols $\xi'_l$. It suffices to check indicators of individual tuples. Their integrals have mean twice the product probability. Changing one symbol changes an integral by at most $2B/m$. The smallest positive product probability for this fixed $D$ is independent of $m$. The finite averaging bound proved under \emph{Local product comparisons} in Appendix~\ref{bands}, applied at the $3m$ sites, therefore gives failure probability $O_D(e^{-c_D m})$ per test. There are $O_D((m+1)^{2B})$ tests. The frequency requirements on the original cells hold with probability tending to one as well. This proves simultaneous existence for large $m$. The extra symbols may only increase the membership counts used below when compared with zero extension of the actual regions. Only nondecreasing functions of those counts will be used for this domination. The comparison \eqref{site17} itself concerns the padded symbols. All labels at a common shift read the \emph{same} symbol.

\subsection{The local estimate for arbitrary translations}

\begin{lemma}\label{block17}
Let $U$ be the union of any finite list of $u+G_{ir}$, $0\le u<1$, active at $1/t$ for $0\le f\le1$, $t>1$. Then uniformly in the stage,
\[
                         |U|\lesssim t\ell(t)\int_U f .
\]
\end{lemma}
\begin{proof}
Assume the list nonempty. First replace $f$ by $f\ind_U$ and put $I=\int f$. For each copy use one of the two lattice shifts $\lfloor mu\rfloor/m,(\lfloor mu\rfloor+1)/m$ which gives average greater than $1/(2t)$ on this restricted input. Such a shift exists since both lattice copies have the original measure and together cover the original copy up to endpoints. Keep each resulting pair of shift and label just once. If $W_0$ is the sum of the label weights of these pairs, then $|U|\lesssim\min(1,W_0)$. Indeed $U\subset(0,2)$ and each original copy is within $\delta$ of its chosen lattice copy. Enlarging a union of these grid cells by $\delta$ costs at most a factor three.

If $W_0>1$, stop the list at the first prefix of weight at least one. Otherwise keep the list. Its weight $W$ satisfies $\min(1,W_0)\le W\le2$, so $|U|\lesssim W$. The prefix need not cover $U$. The integral $I$ still refers to the full original union, so all comparisons of averages survive passage to this prefix. There are at most $2B$ pairs because $b_i\ge1/B$.

Write $p=\max(2,\lceil\log t\rceil)$ and $F_p=p/\log(e+p)\asymp\ell(t)$. If $p>B^2$, one active original copy gives $I\gtrsim1/(Bt)$ and $B\lesssim F_p$. Assume henceforth $p\le B^2$. On each rounded copy ignore the cells of types with $X_j>2p$. Their total length relative to $b_i$ is at most
\[
 2DJ\sum_{X_j>2p}W_j e^{-X_j}
 \le e^{-p}\,2DJ\sum_j W_j e^{-X_j/2}=o(e^{-p})
\]
uniformly in $p$ as $D\to\infty$. Since $e^{-p}\le1/t$, the remaining integral on each copy is at least $c b_i/t$.

At integer shift $a$ denote the selected indices by $A_i^a$, their total weight by $w_a=\sum_i b_i|A_i^a|$. Thus $\sum_a w_a=W$. Call a shift sparse if $|A_i^a|\le M_i/J^8$ at every level. There are at most $2DJ^8$ other shifts since each has weight greater than $1/(DJ^8)$. Apply Lemma~\ref{prune17} separately at each shift, testing all columns at sparse shifts and only the last column $j_*$ with $X_{j_*}\le2p$ at the other shifts. If there is no such column keep everything and count only ordinary symbols, with $Z_0=0$ below. At least $3W/4$ survives, and we keep $w_a$ and $W$ at their values before deletion.

Let $Z+Z_0$ count these remaining copies at a point, excluding the ignored cells. Put in $Z_0$ only the contributions of types $j<j_*$ at nonsparse shifts. Each such shift uses at most one type at a point, with at most $D W_j$ labels. Consequently
\[
 \|Z_0\|_\infty\le2D^2 J^8 W_{j_*-1}\lesssim F_p ,
\]
since $W_{j_*}\lesssim F_p$ and successive sizes are separated by a factor at least $J^{32}/4$. Take $Z_0=0$ if fewer than two columns remain.

For $Z$ use the independent model of \eqref{site17}. Let $Z_a$ count at shift $a$ according to the same rules in that model. For $\theta=\log(e+p)/1000$ we have $34\theta W_j\le X_j/2$ by the bound on $\log(e+B^2)$. An ordinary symbol contributes at most one with mean contribution at most $w_a$. Every type counted in $Z_a$ contributes at most $34W_j$ by the path bound. Thus at each nonempty shift
\[
 \E(e^{\theta Z_a}-1)
 \le e^\theta w_a+\sum_j e^{-X_j/2}\le C p w_a,
\]
since $J e^{-X_1/2}=o(1/B)$ and $w_a\ge1/B$. Independence across shifts gives
\[
 \E\big(e^{\theta\sum_a Z_a}-1\big)\le C p W e^{CpW}\le W e^{C'p}.
\]
The number of distinct offsets is at most $2B$. Apply \eqref{site17} to the nonnegative $p$th power after comparison with the padded array. The exponential series gives $\int_0^2 Z^p\le4p!\,\theta^{-p}W e^{C^\prime p}$, hence
$\|Z\|_{L^p(0,2)}\le C F_p W^{1/p}$. We have kept the factor $W$ by subtracting the constant term before estimating the exponential.

Finally sum the retained lower bounds and apply H\"older to get
\[
 c' W/t\le\int f(Z+Z_0)
       \le C F_p\big(W^{1/p} I^{1-1/p}+I\big).
\]
If $I\ge W$ the result follows directly. Otherwise the first term dominates the second. Since $(tF_p)^{1/(p-1)}$ is bounded, $|U|\lesssim W\lesssim t F_p I$, as required.
\end{proof}

\subsection{Transverse directions}

At main stage $D$ use all translates of the prototypes
$G_{ir}\times(0,1)^{d-1}$ at a common prescribed size. In normalized coordinates, a finite list active at $1/t$ for $\ind_E$, with union $U$, satisfies
\begin{equation*}\tag{D.b}\label{stage17}
                 |U|\le C_d t\ell(t)|E\cap U| .
\end{equation*}
Indeed group translation vectors in unit lattice cubes and restrict the input first to $E\cap U$. In a block all transverse coordinates lie in a common cube of side two. Integrate over it and divide by $2^{d-1}$, obtaining an input between zero and one on the line. Each projected translate is active at $1/(2^{d-1}t)$, and the output volume in the block is at most $2^{d-1}$ times the projected length. Apply Lemma~\ref{block17}, use $\ell(2^{d-1}t)\lesssim_d\ell(t)$ and sum using bounded overlap of the enclosing cubes of side two. This proves \eqref{stage17} and scaling preserves it.

\section{The main parameters and the rare cells}\label{optimaltrans}

In Appendix~\ref{sharptranslation} we allowed some flexibility in the block sizes. For every main stage in the remainder of the construction take
\[
        W_j=2^{\lfloor\log_2(X_j/(\sqrt D\log X_j))\rfloor}
\]
and require \eqref{site17} through $B^2$ distinct offsets. All sizes $M,M_i,B$ and the partitions are formed using these new $W_j$. The three spacing bounds still hold. The counting argument of Lemma~\ref{partition17} needs only $DJ\log(M_D+1)=o(W_1)$, and Lemma~\ref{prune17} is unchanged. For the strengthened tests replace the bound $2B/m$ on a change by $B^2/m$ and the polynomial degree $2B$ by $B^2$. At fixed $D$ the same finite averaging proof applies. All uses of $W_j,M,M_i,B$ for the original arrays below refer to this choice. The rounding and moment argument of Lemma~\ref{block17} continues to apply because $W_j$ still obeys its upper bound and the three spacing estimates hold.

\begin{lemma}[Cost of the rare cells]\label{rarecost}
Put $G_{ir}^{\mathrm{rare}}=G_{ir}\cap\bigcup_j E_j$ for the rare part of a label in the modified stage. For a nonempty finite list of real shifts $0\le u<1$ of the full shapes on the line, with union $U$, suppose $0\le f\le1$ and
\[
              \int_{u+G_{ir}^{\mathrm{rare}}} f>|G_{ir}|/s,\qquad s>1
\]
for every member. Then, uniformly over large $D$ and all $s$,
\[
                 |U|\lesssim D^{-1/2}s\ell(s)\int_U f .
\]
\end{lemma}
\begin{proof}
Use the restriction, lattice rounding, deduplication and prefix selection of Lemma~\ref{block17}. Round using the integral on the rare cells, covered by the two adjacent translates of those same cells. The full copies still give $|U|\lesssim W$, where $W\le2$ is the prefix weight. Put $p=\max(2,\lceil\log s\rceil)$ and $F_p=p/\log(e+p)$. If $p>B^2$, then $B\lesssim F_p/\sqrt D$ since $\sqrt D\log(e+B^2)/B\to0$, so one original copy suffices.

For $p\le B^2$ the same tail estimate permits deletion of $X_j>2p$. If no type remains, activity is impossible. Otherwise $p\ge X_1/2$, so $F_p/\sqrt D\ge1$ for large $D$. Keep at least $3W/4$ by the same selection. The last remaining column satisfies $W_{j_*}\lesssim F_p/\sqrt D$. The earlier types at nonsparse shifts now contribute at most
\[
           2D^2J^8 W_{j_*-1}\lesssim F_p/\sqrt D ,
\]
with zero if $j_*=1$. At every other counted type the path bound is $34W_j$. Use $\theta=\sqrt D\log(e+p)/1000$. Then $34\theta W_j\le X_j/2$ since $\log(e+B^2)\le6\log X_1$. The ordinary contribution is absent. At every nonempty shift,
\[
   \E(e^{\theta Z_a}-1)\le\sum_j e^{-X_j/2}\le 1/B\le w_a.
\]
Therefore $\E(e^{\theta\sum Z_a}-1)\le We^W$ and \eqref{site17} gives $\|Z\|_p\lesssim (F_p/\sqrt D) W^{1/p}$. Set $I=\int_U f$. The retained translates each contribute at least a constant times $b_i/s$ on their remaining rare cells. Summing and applying H\"older gives
\[
 W/s\lesssim (F_p/\sqrt D)\big(W^{1/p}I^{1-1/p}+I\big).
\]
For $I\ge W$ use $F_p/\sqrt D\ge1$. Otherwise the first term dominates, and $(sF_p/\sqrt D)^{1/(p-1)}$ is bounded above. This proves the bound for the whole output union.
\end{proof}

\section{Subset tests, finite lists and energy transfer}\label{coincidence}

We give the elementary arguments used to pass from estimates on finite grid lists to statements about the resulting bases. Throughout, use
\[
     \ell(t)=\frac{1+\log^+t}{\log(e+\log^+t)}\quad(t>0),\qquad
     \ell(0)=1,\qquad w(t)=t\ell(t).
\]
In particular $w(\alpha t)\le\alpha w(t)$ for $0\le\alpha\le1$ and
$w(bt)\lesssim_b w(t)$ for fixed $b>0$.

\subsection{Recovering a strict test and bounding discarded copies}

Suppose $R$ is a finite union of open boxes, $a>1$, $t>1$ and $z=|E\cap R|/|R|>1/(at)$. Choose
\[
               1/a<c<\min(1,tz).
\]
Nonatomicity gives a measurable subset of $R$ of volume $c|R|$ meeting $E$ in volume $\min(c,z)|R|>c|R|/t$. Approximate it in measure by $R\cap O$ with $O$ a finite union of bounded rational open boxes. The strict volume lower bound $|R|/a$ and the strict average lower bound $1/t$ persist. If $x\in R$ is the observation point, choose also a pair in the compact closure of $R$ realizing the diameter. Adjoin to $O$ rational boxes about these three points, keeping their total volume below the tolerance allowed by both inequalities. The resulting intersection with $R$ contains $x$ and has both endpoints in its closure. This gives exactly the original diameter.

If $U$ is a finite union of open boxes, each with shortest side at least $\delta>0$, its enlargement by $q\delta$ in maximum norm has volume at most $(1+2q)^d|U|$. On each line parallel to a coordinate axis, every nonempty component of the section has length at least $\delta$. Enlarging in that coordinate therefore costs at most $1+2q$ by integration. The boxes retain their side bounds in the other coordinates, so iteration proves the assertion. In particular, a list of sets of coordinate spans less than $q\delta$ each meeting $U$ can be added to $U$ at this cost.

\subsection{A modular estimate from a single family of moments}
Put $F_p=p/\log(e+p)$. Suppose $Z\ge0$ satisfies $\int Z^p\le W(CF_p)^p$ for all integers $p\ge2$. For every $\epsilon>0$ and $h\ge0$,
\begin{equation*}\tag{M}\label{bandmod}
                  \int hZ\le\epsilon W+C_{C,\epsilon}\int w(h).
\end{equation*}
To see this, split space into $h<1$ and $e^{n-1}\le h<e^n$ for integers $n\ge1$, indexing the first set by $n=0$. Put $p_n=2n+2$ and $T_n=T F_{p_n}$. The sum of the contributions to $\int hZ$ from $Z>T_n$ on the respective sets is at most
\[
   \sum_{n\ge0}e^n T_n^{1-p_n}\int Z^{p_n}
    \le W\sum_{n\ge0} e^n T_n(C/T)^{p_n}\le\epsilon W
\]
for sufficiently large $T=T(C,\epsilon)$, by geometric summation. On the remainder $Z\le T_n\lesssim T\ell(h)$. The same $Z$ must work at every order.

\subsection{Energy transfer between three bases}

The following observation uses the unrestricted cost in \eqref{energy} even for lists subject to a diameter cutoff.

\begin{lemma}[Transfer of energy]\label{many19}
Suppose three translation-invariant bases $\B_0\subset\B_+\subset\B_-$ have a common unrestricted halo $\Phi\asymp w$. Assume
\[
 |\{M_{\B_0}h>1\}|\le C\int w(|h|),\qquad
 |\{M_{\B_+,(0,\rho)}h>1\}|\le C_\rho\int w(|h|)
\]
for every finite $\rho>0$. Suppose every finite list from $\B_-$ admits a common positive rescaling into $\B_+$. Assume further that for arbitrarily large $D$ there are lists in $\B_-$ whose maximum diameter tends to zero and nonnegative simple inputs on their unions $U$ with normalized $\Phi$-cost at most $C$ and minimum average at least $c\sqrt D$, where $c>0$ is fixed. Then, for every finite $\rho>0$,
\[
 \begin{gathered}
  \en_{\B_0}(a)\longrightarrow0,\qquad
  \en_{\B_+}(a,\rho)\longrightarrow0\quad(a\downarrow0),\\
  \en_{\B_+}(a)=\en_{\B_-}(a,\rho)=\en_{\B_-}(a)=\infty
                      \qquad (a>0).
 \end{gathered}
\]
In particular, $L_{\B_0}=L_{\B_+}=0$, $L_{\B_-}=\infty$, and $\B_+$ cannot be recurrent.
\end{lemma}
\begin{proof}
Fix $a,\rho>0$. The witnessing lists lie below the cutoff for sufficiently large $D$. By \eqref{identity},
\[
           \en_{\B_-}(a,\rho)\ge c\sqrt D-C/a .
\]
Letting $D\to\infty$ gives $\en_{\B_-}(a,\rho)=\infty$ and thus $L_{\B_-}=\infty$. A common rescaling preserves all normalized incidence atom measures and the ratios $|U|/|R_i|$. Since the cost uses the same $\Phi$, it preserves $e_\F(a)$ in \eqref{energy} exactly. Every finite list in $\B_-$ has such an image in $\B_+$. Thus $\en_{\B_+}(a)=\infty$ for all $a>0$.

For $\B_0$ or $\B_+$ take a list below the cutoff $\rho$, with union $U$, and a nonnegative simple function $h$ supported on $U$. Write $m=\min_i\av_{R_i}h$. If $m\ge\theta>0$, the modular estimate above gives
\[
       |U|\le C_\rho\int_U w(2h/m)
                 \le \frac{C_{\rho,\theta}}{m}\int_U\Phi(h).
\]
Indeed the maximal function of $2h/m$ exceeds one throughout $U$, and $\ell(2z/m)\lesssim_\theta\ell(z)$. For $a\le1/C_{\rho,\theta}$ the payoff in \eqref{identity} is then nonpositive. If $m<\theta$ it is below $\theta$. Lemma~\ref{finite} gives $\en(a,\rho)\le\theta$. For $\B_0$ this is uniform even without a cutoff. This proves the remaining limits, and in particular $L_{\B_+}=0$. Recurrence would preserve unrestricted energy below every cutoff, so $\B_+$ is not recurrent.
\end{proof}

\subsection{Counting by pointwise extrema}

Analytical equivalence means equality of the upper and lower extrema of signed averages for every locally integrable real input, point and strict upper diameter cutoff. Assume translation invariance. For each open rational box $I$, integer $N>0$ and rational $r>0$, choose a countable $L^1$-dense set of indicators among members containing $I$, contained in $(-N,N)^d$ and of diameter below $r$. Such a set exists since $L^1$ on the enclosing cube is separable, as is every subspace. Ignore empty collections. Keep their translation orbits. Given $x\in R$ below a strict cutoff, choose $I\ni x$ inside $R$, an enclosing cube and an intermediate rational cutoff. Approximation within this triple preserves eligibility and yields convergence of averages by absolute continuity. Hence countably many generators suffice, giving at most $\cc^{\aleph_0}=\cc$ classes, where $\cc=2^{\aleph_0}$.

Suppose the family consists of finite unions of open boxes and contains all ordinary cubes. Replace each member by the interior of its closure. This adds only a null set and preserves diameter. The result is again a finite box union by subdivision at all coordinate endpoints, taking both adjacent intervals and their common endpoint at an internal grid coordinate when necessary. For $x\in\operatorname{int}\overline R$ choose $x_n\in R$ tending to $x$. The translates $x-x_n+R$ contain $x$ and their indicators tend in $L^1$ to $\ind_R$ by translation continuity. Since the sets are uniformly bounded and differ from the completed set in measure tending to zero, their averages converge for every locally integrable input. In the other direction each original average is already a completed average at each original observation point. Thus all signed extrema are preserved, even under arbitrary diameter restrictions. Choose any $Y\subset(0,1)^d$. For every $u>0$ adjoin all translates of $u((0,1)^d\setminus\{y\})$ for $y\in Y$. Each punctured cube is a finite union of open boxes, is absent from the completed family and has the same integral and diameter as the corresponding cube. At a fixed size the punctured orbits are distinct by their bounding cubes and relative punctures. Completion commutes with scaling, and the punctures accompany the cubes at every scale. Hence recurrence is preserved when present. Each punctured average used at an admissible point equals the cube average already available there. Finite lists correspond in both directions up to null changes, preserving the energies because the incidence measures and the unrestricted halo are unchanged. There are $2^\cc$ choices, the upper bound for families of open sets. Finally, two classes with the same upper and lower extrema below every finite cutoff have the same unrestricted maximal estimates by increasing exhaustion.

\section{The original arrays and the restricted indicator identities}\label{bands}

For any $I\subset(0,\infty)$ let $M_{\B,I}$ use precisely the members with diameter in $I$, taking the empty supremum of nonnegative averages to be zero. Write $\Phi_{\B,I}$ for its indicator constant. The strict superlevel sets are open, without a measurability requirement on $I$. In particular, $I$ may be an interval with either endpoint included or excluded, or a singleton.

\begin{theorem}[Coincidence for arbitrary diameter restrictions]\label{bandmain}
In every $\R^d$, $d\ge1$, there are translation-invariant Busemann--Feller density bases of finite unions of open axis-parallel boxes
$\B_0\subset\B_+\subset\B_-$ with the following properties.
\begin{enumerate}
\item For every $I\subset(0,\infty)$, every measurable set $E$ and every point $x$,
\begin{equation*}\tag{G.a}\label{bandidentity}
 M_{\B_0,I}\ind_E(x)=M_{\B_+,I}\ind_E(x)=M_{\B_-,I}\ind_E(x).
\end{equation*}
Consequently their halo functions agree at every $t>1$ for that restriction. For \emph{every nonempty} $I$ the common function satisfies
\[
          \Phi_I(t)\sim 2^d t\ell(t)
               \sim 2^d\,\frac{t\log t}{\log\log t}
               \qquad(t\longrightarrow\infty).
\]
Both one-sided cutoffs have the unrestricted value,
\begin{equation*}\tag{G.b}\label{exacteq}
 \Phi_{(0,\rho)}(t)=\Phi_{(0,\infty)}(t)=\Phi_{(\rho,\infty)}(t)
 \qquad (t>1,\ 0<\rho<\infty).
\end{equation*}
The same holds on adding the endpoint to either restriction.
\item The bases $\B_0,\B_+$ differentiate the common native class. For $\B_-$ a nonnegative compactly supported function in the class has infinite upper derivative everywhere on $[0,1]^d$. Both $\B_0$ and $\B_-$ are recurrent.
\item The energy conclusions of Lemma~\ref{many19} hold. There are $\cc$ analytically inequivalent choices in each of the three groups, all sharing the entire collection of indicator operators in \eqref{bandidentity}. Each class has $2^\cc$ representations.
\end{enumerate}
\end{theorem}

There are two separate issues. First, for each main region we need a family of subsets that can reproduce its indicator tests at exactly the same diameter while controlling averages of general functions. Second, the sharp equivalent must still hold inside arbitrarily thin bands. To this end we include additional ordinary masks at many overlapping sizes. The proof below estimates them together with the ordinary parts of the main regions. All size choices precede the choice of $I$, $E$ and $t$.

\subsection{Subsets that preserve the diameter}

Use the modified main stages of Appendix~\ref{optimaltrans}. At depth $D$ write $v=(i,r)$ for a label, $R_v=G_{ir}\times(0,1)^{d-1}$, $r_v=|R_v|\asymp b_i$ and $P_v$ for the ordinary part. Put
\[
 C_{vj}=R_v\cap(E_j\times(0,1)^{d-1}),\quad
 T_j=\exp(J^{16}X_j),\qquad c_j=(10JT_j)^{-1}.
\]
The ordinary and rare parts partition $R_v$. Uniformly for all sufficiently large $D$ we have
\begin{equation*}\tag{G.c}\label{bandcaps}
 |P_v|>(1-1/(4D))r_v,\qquad
 \sum_{l>j}|C_{vl}|<c_jr_v/(8D)\quad(1\le j\le J).
\end{equation*}
Indeed $|C_{vl}|\le 2e^{-X_l}$, $r_v\gtrsim B^{-1}$, $\log B\le 6\log X_1$ and $X_{j+1}=J^{32}X_j$. The total rare measure divided by $r_v$ is at most $O(BJ e^{-X_1})$.

For each $v$ include all sets $S=R_v\cap O$, with $O$ a finite union of bounded rational open boxes, satisfying
\begin{equation*}\tag{G.d}\label{bandvariants}
 \begin{gathered}
   \diam S=\diam R_v,\qquad |S|>(1-1/D)r_v,\\
   \text{for some } k\in\{1,\ldots,J\},\qquad
                |S\cap C_{vj}|<c_jr_v\quad(j\ne k).
 \end{gathered}
\end{equation*}
We call $k$ a distinguished column of $S$. The allowed family is countable. The number of boxes in an individual description is finite but need not be uniformly bounded.

\begin{lemma}[Recovery of every indicator test]\label{bandrecover}
If $x\in R_v$ and $|E\cap R_v|>r_v/t$, $t>1$, some $S$ in \eqref{bandvariants} contains $x$ and has $|E\cap S|>|S|/t$.
\end{lemma}
\begin{proof}
Write $z=|E\cap R_v|/r_v$ and take the first $k$ with $z>c_k/2$, or $J$ if there is no such index. Earlier rare parts meet $E$ in at most $c_jr_v/2$ each. The total discarded mass from later parts is below $zr_v/(4D)$ by \eqref{bandcaps} if $k<J$, and zero otherwise.

Let $b=1-1/(2D)$. From $P_v\cup C_{vk}\cup\bigcup_{j<k}(E\cap C_{vj})$ select a measurable subset of volume $br_v$ maximizing its intersection with $E$. This is possible by nonatomicity and $|P_v|>br_v$. The captured volume is at least
\[
          r_v\min\{b,(1-1/(4D))z\}>br_v/t.
\]
This also covers $z=1$. Approximation in measure by $R_v\cap O$ preserves all strict inequalities, including every volume cap. To enforce the diameter, take two points of $\overline{R_v}$ at its diameter. Adjoin to $O$ rational open boxes containing these points and $x$, with total volume sufficiently small to keep the strict inequalities. The closure of the resulting intersection contains both extremal points and the intersection contains $x$. This proves the claim.
\end{proof}

\subsection{A uniform estimate for the selected rare parts}

\begin{lemma}[A bound uniform in the choice of subsets]\label{bandrare}
For any finite list of translates of the subsets \eqref{bandvariants} at one fixed main occurrence (one grid, depth and size), let $V$ be the union of the corresponding \emph{full} parents. If on each subset the integral of $h\ge0$ over its rare part exceeds one quarter of the parent volume, then
\[
                        |V|\lesssim_d\int_V w(h).
\]
\end{lemma}
\begin{proof}
Fix one parent and one witnessing $k$ per entry. Normalize the size to one. Work first in one unit translation block, translated so the origins lie in $[0,1)^d$. Denote the full union in the block by $V'$ and restrict $h$ to $V'$. In columns $j\ne k$ the contribution from $h\le T_j$ is at most $\sum_j T_jc_jr_v=r_v/10$. Enlarge the surviving parts to their full cells, keeping the condition $h>T_j$ in columns $j\ne k$.

Round the first translation coordinate to one of the two adjacent lattice shifts of mesh $1/m$ and extend the transverse factor to $(0,2)^{d-1}$. Before rounding, more than $(1/4-1/10)r_v=3r_v/20$ remains. The two translates cover those cells up to null sets with the same column labels. At the physical integration point the test $h>T_j$ is unchanged. The restricted function remains fixed while the grid sets move. Thus at least one shift gives integral $>3r_v/40\gtrsim b_i$. Retain one copy for each pair of rounded offset and label, with its own $k$. Stop at the first prefix with weight at least one, or keep all pairs if their weight is smaller. The resulting weight $W$ satisfies $0<W\le2$ for a nonempty list, with at most $2B$ pairs, and $|V'|\lesssim_d W$. Indeed before stopping, all parents giving the same pair lie in a one-mesh enlargement of the same horizontal grid set times the transverse double cube. After stopping at weight one use $|V'|\le2^d$. All retained integral bounds still refer to the input on $V'$.

At an offset $a$ let $A_i^a$ be the retained indices at level $i$ and put $w_a=\sum_i b_i|A_i^a|$. If every $|A_i^a|\le M_i/J^8$, use Lemma~\ref{prune17} simultaneously in all columns. At each other offset partition the labels by their chosen $k$ and apply the one-column assertion of that lemma to each group separately at its $k$. At least $3W/4$ survives. We keep $w_a,W$ at their values before pruning. Each offset of the second kind costs more than $1/(DJ^8)$, so there are at most $2DJ^8$ of them.

Let $Z$ count all rare memberships after this selection at the first kind of offset, and only the distinguished memberships at the second kind. Extend the count across the transverse double cube. At any one offset a symbol of type $j$ contributes at most $34W_j$. For the second kind only the one group $k=j$ can contribute. The additional memberships with $j\ne k$ at the second kind are counted only where $h>T_j$. At one offset a type $j$ carries at most $D W_j$ labels before any pruning, so the additional count $Z_0$ satisfies
\[
 Z_0\le 2D^2J^8\max_{j:\,h>T_j} W_j\lesssim\ell(h)
\]
with empty maximum zero. Here $\ell(T_j)\gtrsim J^{16}X_j/\log X_j$ and $W_j\le X_j/(\sqrt D\log X_j)$. Consequently
\[
                c_d W\le\int h Z+C_d\int_{V'} w(h).
\]

For completeness, use the finite product weights in \eqref{site17} to estimate $Z$. At order $2\le p\le B^2$ set $\theta=\log(e+p)/1000$. Let $Z_a$ be the contribution to $Z$ at offset $a$, with all its labels reading the same symbol. At each nonempty offset the weighted mean of $e^{\theta Z_a}-1$ in that model is at most
$\sum_j e^{-X_j/2}\le B^{-1}\le w_a$, since $34\theta W_j\le 0.204X_j/\sqrt D<X_j/2$. Multiplying the bounds $1+w_a$ and subtracting one gives at most $We^W$. The padded array in \eqref{site17} dominates the zero-extended count. Apply the comparison to the exponential excess at the at most $2B$ distinct offsets and integrate over the transverse double cube. Thus
\[
              \int Z^p\lesssim_d W p!\theta^{-p}.
\]
For $p>B^2$ use $Z\le2B$, $\int Z\lesssim_d W$ by summing the pair volumes, and $2B\lesssim p/\log(e+p)$. These give the hypotheses of \eqref{bandmod} with a uniform constant. Taking $\epsilon<c_d/2$ proves the block estimate. The enclosing double cubes have multiplicity at most $2^d$ almost everywhere, so summing proves the lemma. All selections were made before fixing $p$.
\end{proof}

\subsection{Ordinary parts at overlapping sizes}

We require a simultaneous bound for the ordinary cells across many sizes. We specify the grid property used in the argument, then verify its availability. A stage has a physical side $u$, parents of the form
\[
 R_v=G_v\times(0,u)^{d-1}\subset(0,u)^d,\qquad r_v=|R_v|,
\]
and ordinary parts $P_v$ of the same form, with horizontal factors contained in $G_v$. The horizontal factors are unions of open cells of length $\Delta=u/m$. At most one ordinary label occurs in each cell. We use $r_v$ here in physical units. In this subsection $M$ denotes a number of mesh intervals and is unrelated to $W_J$ in Appendix~\ref{sharptranslation}. There are absolute bounds, uniform over the stages,
\[
          r_v/u^d\gtrsim B^{-1},\qquad q_v\lesssim r_v/u^d ,
\]
where $B\ge2$ is integral and $q_v$ are the finite model weights of the ordinary labels, of sum at most one.

Each stage has dyadic lengths $h_*=\Delta/L<\Delta\le H\le u$, where $L\ge2$ is a power of two and $\Delta,H$ are powers of two with integral exponents. The intervals $[h_*,H]$ are pairwise disjoint across stages. All dyadic intervals use the grid anchored at zero. Cell bounds are understood almost everywhere. No separation of the physical sides $u$ is required. Put $M=H/\Delta$. Extend the ordinary cell indicators $I_v$ by zero outside $0,\ldots,m-1$. Require that for every interval of $M$ consecutive integers and any $1\le k\le B^2$,
\begin{equation*}\tag{G.e}\label{bandlocal}
      \frac1M\sum_{z=z_0}^{z_0+M-1}\prod_{j=1}^k I_{v_j}(z-a_j)
              \le C\prod_{a\ {\rm distinct}}q_{v(a)}.
\end{equation*}
Here the $a_j$ are integers, $v(a)$ is the unique label requested at $a$ when the requests agree, and a conflict at one offset makes both sides zero. Repeating a request does not introduce another factor. This compares a cell average with the product model using one symbol per distinct offset. We allow a fixed $C\ge1$ in the estimate that follows. For the original arrays in Theorem~\ref{bandmain}, the test \eqref{bandlocal} is imposed with $C=2$.

\begin{lemma}[A joint ordinary estimate]\label{bandordinary}
Consider any finite list of translates of these parents of union volume $W$. The following estimates are uniform over the finite list and the stages satisfying the conditions above.
\begin{enumerate}
\item If the ordinary integral of $f\ge0$ exceeds $\eta r_v$ at every member, $\eta>0$, then $W\lesssim_{d,\eta}\int w(f)$, with dependence also on the uniform constants.
\item Suppose $L\ge L_0$ at all stages in the list. If every ordinary part has integral of $\ind_E$ above $r_v/s$, then as $s\to\infty$,
\[
   W\le (A+o(1))s\ell(s)|E|,\qquad
                  A=2^{d-1}(2+1/L_0).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Assign the union disjointly to its first covering members, with volumes $w_i$. Write $Q_i=y_i+(0,u_i)^d$ for the enclosing cube, $\beta_i=w_i/u_i^d$, and $\gamma_i=w_i/r_{v_i}$. For a concentric dilation of $Q_i$ use the notation $cQ_i$.

\smallskip\noindent\emph{Removing a small weight.}
Process the list in decreasing order of side, breaking ties arbitrarily. Discard $i$ if at some point of $3Q_i$ the sum $\sum_{j\ {\rm previously\ kept}}\beta_j\ind_{3Q_j}$ exceeds $T$. Open cubes may be replaced by their closures in this test. For every such $j$ contributing at that point, $Q_i\subset9Q_j$. Hence all discarded assigned pieces lie in
$\{\sum_j\beta_j\ind_{9Q_j}>T\}$, up to boundaries. Their total volume is at most $9^d W/T$. For the remaining indices
\[
            \sum_{i\ {\rm kept}}\beta_i\ind_{3Q_i}\le T+1
\]
by considering the last contributing index at each point and using $\beta_i\le1$. In the following sums use only the kept indices. For the first assertion take $L_0=2$ in the definition of $A$. Set
\[
              Z=\sum_i\gamma_i\ind_{y_i+P_{v_i}}.
\]
We have $\int Z\le W$. The lower bound on the tested integral against $Z$ uses the retained weight at least $(1-9^d/T)W$.

\smallskip\noindent\emph{An upper function on each fine grid.}
Fix a transverse point $x'$ and in a stage use just those indices whose transverse cubes contain $x'$. Write $x_1=\Delta(z+y)$ with $z\in\mathbb Z$ and $0<y<1$. Split the phase $y$ into $L$ equal bins. In each bin replace the horizontal indicator of member $i$ by
\[
             \sum_{a} I_{v_i}(z-a),
\]
where $a$ ranges over the at most two values of $\lceil y_{i,1}/\Delta-y\rceil$ in the interior of that bin. Indeed $\lfloor z+y-y_{i,1}/\Delta\rfloor=z-\lceil y_{i,1}/\Delta-y\rceil$, so the sum dominates off grid faces. Multiply by $\gamma_i$ and sum in this stage to obtain $Y$. It is constant horizontally on cells of length $h_*$. On each dyadic horizontal interval of length $H$ put
\[
       P=\sum_i\beta_i ,
\]
including only the indices in this stage allowed by $x'$ whose enclosing horizontal intervals meet the $H$-interval, using closures. Use just these indices in defining $Y$ there. In particular the functions $P$ are supported in the corresponding enlarged cubes, and over any subcollection of stages
\begin{equation*}\tag{G.f}\label{bandbudget}
           \sum P\le T+1,\qquad \int\sum P\le 3^d W .
\end{equation*}
These assertions follow term by term since $H\le u$.

\smallskip\noindent\emph{Exponential estimate on one coarse interval.}
For an integer $p\ge2$ write $D_p(z)=\sum_{k=0}^p z^k/k!$. If $p\le B^2$ at this stage, $\theta>0$, then on every such interval
\begin{equation*}\tag{G.g}\label{bandcomp}
       \av_H D_p(\theta Y)\le \exp(\lambda P),
                 \qquad \lambda=C_1 e^{A\theta}.
\end{equation*}
Here $\av_H$ averages in $x_1$ only. For a fixed bin, $z$ runs over $M$ consecutive cells. Expand the nonconstant terms and apply \eqref{bandlocal} to every monomial. In the product model, at a given offset $a$ only one ordinary label can contribute. All translations contributing to that label and offset have horizontal origins in an interval of length at most $(1+1/L)\Delta$ and transverse origins in $x'-(0,u)^{d-1}$. Their original disjoint assigned pieces lie in the swept union of the full parent. Each horizontal grid cell sweeps length at most $(2+1/L)\Delta$ and the transverse enclosure has volume $(2u)^{d-1}$. Dividing by $r_v$ bounds the contribution at the offset by $A$.

The model draws the ordinary labels with weights $q_v$ and assigns the leftover weight to the empty outcome, independently at distinct offsets. The sum of the model means is at most $2\sum_i\gamma_i q_{v_i}\lesssim P$, by $\gamma_i q_{v_i}\lesssim w_i/u_i^d=\beta_i$. The factor two here is outside the bound $A$ on an individual offset. If $X_a$ is the contribution at offset $a$, the chord bound gives
\[
 \E e^{\theta X_a}\le1+\frac{e^{A\theta}-1}{A}\E X_a .
\]
Multiplying over offsets bounds the model exponential mean by $\exp(C_2 e^{A\theta}P)$. The comparison factor in \eqref{bandlocal} multiplies only the nonconstant terms. Using $1+C(e^z-1)\le e^{Cz}$ for $C\ge1$, $z\ge0$, and averaging the bins proves \eqref{bandcomp}.

\smallskip\noindent\emph{Combining the grids.}
For now use the stages with $B^2\ge p$, ordered from the coarsest interval $[h_*,H]$ to the finest. Denote their functions by $Y_n,P_n$. All previous functions are constant horizontally on the next $H$-interval by dyadic nesting and the ordering of the disjoint intervals. For
\[
              \mathcal H_n=D_p\left(\theta\sum_{j\le n}Y_j\right)
                         \exp\left(-\lambda\sum_{j\le n}P_j\right)
\]
we have $\av_H \mathcal H_n\le \mathcal H_{n-1}$ on each such interval by \eqref{bandcomp} and $D_p(a+b)\le D_p(a)D_p(b)$ for $a,b\ge0$. Integrate $\mathcal H_n-1$, which has bounded support, starting with $\mathcal H_0=1$. Writing $Y_*=\sum Y_n$, $P_*=\sum P_n$, this gives
\[
 \int (D_p(\theta Y_*)-1)e^{-\lambda P_*}
       \le\int(1-e^{-\lambda P_*})\le3^d\lambda W .
\]
Hence, by \eqref{bandbudget},
\begin{equation*}\tag{G.h}\label{bandmoment}
               \int Y_*^p\le 3^d W\lambda e^{\lambda(T+1)}p!\,\theta^{-p}.
\end{equation*}
For the remaining stages $B^2<p$ their actual sum in $Z$ is pointwise at most $C\sqrt p\,(T+1)$, since $\gamma_i\lesssim B\beta_i$. It has integral at most $W$, giving $L^p$ norm at most $(C\sqrt p\,(T+1))^{1-1/p}W^{1/p}$.

For the first assertion fix $T=2\cdot9^d$. With $\theta=\log(e+p)/(2A)$, \eqref{bandmoment} and the last bound give $\|Z\|_p\lesssim_d F_p W^{1/p}$ at every order for the same retained list. Since $\int fZ\ge\eta W/2$, apply \eqref{bandmod} with $\epsilon=\eta/4$.

For the second assertion choose $p=\lceil\log s\rceil$, $T=\log p$ and $\theta=(\log p-3\log\log p)/A$ for all sufficiently large $p$. Then $\lambda(T+1)=o(p)$, and $\sqrt p\,(T+1)=o(p/\log p)$. By Stirling's formula,
\[
        (1-o(1))W/s\le\int_E Z
        \le(1+o(1))\frac{A p}{e\log p}W^{1/p}|E|^{1-1/p}.
\]
For $W>0$ this yields
\[
 W\le (1+o(1))s\frac{A p}{e\log p}
                \left(s\frac{A p}{e\log p}\right)^{1/(p-1)}|E|.
\]
The last power tends to $e$ since $\log s=p+O(1)$. As $p/\log p\sim\ell(s)$ this gives the stated constant.
\end{proof}

\subsection{Realizing the grids and every diameter}

We describe two kinds of stages to which Lemma~\ref{bandordinary} applies. We will always choose $u$ to be a positive dyadic rational and may prescribe any sufficiently small dyadic $H$ before selecting the mesh. The phase subdivision $L$ may be any sufficiently large power of two. Choose $\Delta$ a sufficiently small power of two, so that $m=u/\Delta$ and $M=H/\Delta$ are integers.

\smallskip\noindent\emph{Local product comparisons.}
At a main stage use the symbols of Appendix~\ref{sharptranslation} with the modified parameters of Appendix~\ref{optimaltrans}. Require the full-symbol frequency bounds and \eqref{site17} with the padded sites through $B^2$ distinct offsets. In \eqref{bandlocal} use only the ordinary symbols with $q_{(i,r)}=(1-\sum_j e^{-X_j})b_i$. At an auxiliary stage use just one ordinary label of weight $1/B$ and the empty symbol of weight $1-1/B$, with $B$ a large integer. In both cases impose \eqref{bandlocal} with zero extension through order $B^2$ and constant two. For an auxiliary word this concerns only requests for the winning symbol. These deterministic conditions can be imposed simultaneously. The product weights used to prove existence place no further constraint on a realized word. Here are details of the finite averaging argument.

Give the $m$ cells the product weights of the corresponding symbols. After subtracting $z_0$, only offsets between $-m$ and $M$ can contribute to a nonzero product. For a given list the weighted mean of its normalized sum is at most the product on the right of \eqref{bandlocal} before the factor $C$, by zero extension. A change of one symbol alters at most $B^2$ terms and hence the average by at most $B^2/M$. For fixed parameters the positive model products have a positive minimum independent of $m$. Therefore the total weight of failures with $C=2$ tends to zero, even after summing over the polynomially many lists. Indeed if a function of $m$ symbols changes by at most $b$ at each coordinate, successive averaging over the last coordinates expresses its deviation from its mean as a sum of $m$ increments of mean zero at each preceding prefix and absolute value at most $b$. The chord bound gives a mean exponential of each increment at parameter $\theta$ of at most $\cosh(\theta b)\le e^{\theta^2b^2/2}$ at every prefix. Iteration and optimization bound the weight of either specified deviation of size $a>0$ by $\exp(-a^2/(2mb^2))$. Here $M/m=H/u$ is fixed while $m$ increases. Zero products vanish identically. The frequency and global grid tests for the main stages have vanishing total failure weight by the same argument, including the extra sites used for \eqref{site17}.

\smallskip\noindent\emph{An interval of exact diameters from one auxiliary stage.}
Write $X\subset(0,1)$ for the union of winning open cells in normalized coordinates and take the full parent $u(X\times(0,1)^{d-1})$. Put $\sigma=B^{-2}$. In addition to $1/(2B)\le |X|\le2/B$, require
\[
 [1-2\sigma,1-\sigma]\subset X-X,\qquad
 [-1/4,1/4]\subset
 (X\cap(1/4,3/4))-(X\cap(1/4,3/4)).
\]
For the first inclusion require a pair of winning cells at every integer displacement from $1$ to $\lfloor(1-\sigma/2)m\rfloor$. For the second use cells wholly in the middle half and positive displacements up to $\lfloor m/3\rfloor$. For each displacement there are $\gtrsim_\sigma m$ candidate pairs. The mean count is their number divided by $B^2$, and one symbol changes at most two terms. The preceding bound allows all these requirements simultaneously for large $m$. Differences of open cells at displacement $l$ fill $((l-1)/m,(l+1)/m)$, and zero is supplied by one nonempty cell.

Include the full parent and every subregion
\[
          u\big((X\cap(a,b))\times(0,1)^{d-1}\big),
   \qquad a,b\in X,\quad b-a\in[1-2\sigma,1-\sigma].
\]
Each has at least $(1-4/B)$ times the parent volume since at most $2\sigma$ of horizontal length is removed. The endpoints belong to the closure of the truncated factor because $X$ is open. Thus these regions realize the entire interval of diameters
\begin{equation*}\tag{G.i}\label{bandspan}
    \left[u\sqrt{d-1+(1-2\sigma)^2},\
                         u\sqrt{d-1+(1-\sigma)^2}\right].
\end{equation*}
They contain the middle portion of the mask. Each such region $S$ satisfies
$|S-S|\gtrsim_d u^d$ and $|S|\le 2u^d/B$, including in dimension one.

For each integer $B$ sufficiently large choose a finite list of positive dyadic rational sides $u$ for which the interiors in \eqref{bandspan} cover $[1/B,B]$. Repeated sides and extra entries are allowed, with no uniform bound on the number of entries per $B$. Such a finite choice exists by density of the dyadic rationals and compactness. Every prescribed diameter therefore occurs at unbounded values of $B$.

\subsection{Choice of occurrences and proof of Theorem~\ref{bandmain}}

Choose one main stage at each sufficiently large depth $D$, all the auxiliary stages just specified and infinitely many marked main stages of one fixed sufficiently large depth $D_*$. The marked stages will distinguish analytical classes. They have their own grids. Enumerate these entries, one fresh entry per round, with phase subdivisions $L$ tending to infinity. The constants in the estimates for the main stages are independent of $D_*$.

Maintain disjoint grid intervals $[h_*,H]$ and impose an additional gap only between main occurrences, including marked ones. If a main occurrence of side $u$ has normalized shortest full-parent box side $\delta$ and $v<u$ is any other main side, require
\begin{equation*}\tag{G.j}\label{bandgap}
                         v<u\delta/(32\sqrt d).
\end{equation*}
Main sides are distinct. Use the individual horizontal cells for the description of the full parents, so that $\delta=1/m$. No lower bound on the box sides in the subsets \eqref{bandvariants} is needed.

At round $n$ take the fresh main side, if applicable, reciprocal to a power of two, below $2^{-n}/(8\sqrt d)$ and sufficiently small for \eqref{bandgap} against every earlier main side. A fresh auxiliary side is already prescribed. A fresh entry of either kind uses a new grid, even if the same depth or physical size has appeared earlier. In either case take $H\le u$ below all earlier fine grid lengths and then choose the stage as above. Keep the resulting list and append two copies of it at common factors $\tau_n<2^{-n}$ and $\Lambda_n>2^n$, both powers of two. Scale all physical lengths in a copy by its factor, including $h_*,\Delta,H$. Take the first copy so small and the second so large that their grid intervals are wholly below and above the previous range, respectively, and \eqref{bandgap} holds across copies. Require all main sides in the first copy below $2^{-n}/(8\sqrt d)$ and all main members of the second copy to have diameter above $2^n$. These are finite requirements. In particular every main occurrence of side greater than one, called large, has diameter above one for each parent and its variants. Only finitely many large main occurrences can enter a given bounded upper cutoff. Each occurrence is regarded as a separate stage of Lemma~\ref{bandordinary}. In particular every copy has its own grid interval and the local comparison is unchanged by simultaneous scaling. Each finite list of occurrences belongs to the accumulated list by some finite round. All subsequent rounds copy that entire list at once. Thus there are arbitrarily contracted and enlarged copies with common factors for every such finite list. The three membership rules below apply to copies according to their new sizes and inherited markings.

\smallskip\noindent\emph{Families and pointwise equality.}
Use all translations at each occurrence. All three bases include all ordinary cubes at all sizes, all auxiliary parents and their indicated subregions, and all main variants \eqref{bandvariants}, including those at marked occurrences. At unmarked main occurrences include the full parents in $\B_-$, include them in $\B_+$ only at large occurrences, and do not separately adjoin them to $\B_0$. This rule concerns the addition of full parents. Every admissible variant remains included even if it coincides with a parent, as can happen at level $i=D$ where a label participates in only one column. For an arbitrary subset of the marked indices include the corresponding full parents in all three bases at every copy of those indices. These rules preserve recurrence of $\B_0$ and $\B_-$. Large copies of every finite list in $\B_-$ occur in $\B_+$.

Lemma~\ref{bandrecover} applies at each occurrence, with the translation and scale undone, and gives exactly the same observing point and diameter on restoring them. Testing all thresholds in $(0,1)$ proves \eqref{bandidentity} for every choice of marked indices, including comparisons between different choices. Since $\B_-$ has both small and large copies of every finite list, scaling finite active lists together with their inputs proves \eqref{exacteq} for $\B_-$ by open exhaustion. The pointwise equality just proved gives the same identities for the other two bases.

\smallskip\noindent\emph{Uniform upper coefficient.}
It suffices to bound the unrestricted halo. We record the cube comparison used here and below. Suppose every member of a family is contained in an axis-parallel cube of volume at most $A$ times that of the member. A finite list active for $|f|$ at $\lambda$ gives enclosing cubes with averages above $\lambda/A$. Select disjoint cubes in decreasing order of side, skipping every cube meeting one already selected. Each skipped cube lies in the concentric triple of a selected one, so the output has measure at most $3^d A\|f\|_1/\lambda$ by summation and finite exhaustion.

First omit main depths below $D_0>D_*$ and auxiliary parameters $B<B_0$ for fixed large $D_0,B_0$. Their joint contribution, including all repetitions, is $O_{D_0,B_0,d}(t)$ by cube comparison, since their volume fractions are uniformly bounded below. The same holds for ordinary cubes. The finitely many remaining initial entries with $L<L_0$ and all their copies are handled in the same way. These omissions concern the original indices of occurrences.

Put $\alpha=\max(D_0^{-1},4/B_0)$. Each remaining active region has a full parent of volume at most $(1-\alpha)^{-1}$ times its volume. Fix $0<\eta<1/2$. Either the ordinary part of that parent has integral of $\ind_E$ above $(1-\eta)(1-\alpha)|R|/t$, with $R$ now denoting the physical parent, or the rare part has integral above $\eta(1-\alpha)|R|/t$. For the first class use Lemma~\ref{bandordinary} with $s=t/((1-\eta)(1-\alpha))$. This controls the entire union of its parents.

For the second class use full main parents only. In a finite list process them by decreasing side and retain those disjoint from strictly larger retained parents. At a given occurrence Lemma~\ref{rarecost} and the transverse block argument of \eqref{stage17} give a bound
\[
           C_{d,\eta}D_0^{-1/2}t\ell(t)|E\cap V|
\]
for the retained parent union $V$ there, since $\alpha\le1/2$. The unions are disjoint across occurrences. Charge each skipped parent to a larger retained parent it meets. All skipped parents charged to a given occurrence of side $u$ lie within distance $u/m$ in maximum norm of its retained union by \eqref{bandgap}. That union is made of boxes of shortest side at least $u/m$. The coordinate argument of Appendix~\ref{coincidence} therefore bounds the enlarged volume by $3^d$ times the retained volume at that occurrence. This comparison uses only full parents. Consequently
\[
 \limsup_{t\to\infty}\frac{\Phi_{(0,\infty)}(t)}{t\ell(t)}
 \le\frac{2^{d-1}(2+1/L_0)}{(1-\eta)(1-\alpha)}
                          +C_{d,\eta}D_0^{-1/2}.
\]
Let $D_0,B_0,L_0\to\infty$ and then $\eta\downarrow0$. This proves the sharp upper bound. It gives finiteness at every height by monotonicity, and hence density, since the bases contain all cubes.

\smallskip\noindent\emph{Lower coefficient at a single diameter.}
Fix $r>0$. By \eqref{bandspan} the family at diameter $r$ contains shapes $S$ with $|S-S|/|S|$ arbitrarily large. For any one such $S$ test on a cube centered at zero of volume $(1+\epsilon)|S|/t$. For every $y\in S$, the translate $S-y$ contains this cube for all sufficiently large $t$. In particular each point of $S-S$ belongs to the output eventually, with a starting height that may depend on the point. Thus the lower limit of the output measure is at least $|S-S|$ by Fatou's lemma. This proves
\[
        \liminf_{t\to\infty}\Phi_{\{r\}}(t)/t
             \ge |S-S|/((1+\epsilon)|S|).
\]
The fixed-diameter family therefore fails weak type $(1,1)$. To apply Theorem~\ref{sharpcoefficient}, adjoin all ordinary cubes to it. The resulting translation-invariant basis has finite halo, still fails weak type $(1,1)$ and has halo bounded by $\Phi_{\{r\}}(t)+O_d(t)$. Subtracting this linear term gives normalized lower limit at least $2^d$ at diameter $r$ alone. Inclusion now gives the asserted equivalent for every nonempty $I$. In fact the convergence is uniform in $I$. To see this, fix the tolerance in Lemma~\ref{common18} and the two small parameters of Lemma~\ref{multicopy}. In that proof $c,n,b$ can be chosen independently of $r$. The lists in \eqref{translist} may depend on $r$ and $k$, but the heights $t_k$ and the lower estimates at those heights do not. Thinning between successive heights and subtracting the common cube bound $O_d(t)$ therefore give the same lower limit for $\inf_{r>0}\Phi_{\{r\}}(t)/(t\ell(t))$ after sending the tolerances to zero. The unrestricted upper bound is already uniform.

\smallskip\noindent\emph{Differentiation.}
The common native cost is comparable to $w$ globally. For $\B_0$ and $f\ge0$ we claim
\[
                |\{M_{\B_0}f>1\}|\lesssim_{d,D_*}\int w(f).
\]
Cubes and full marked parents have a linear bound. On auxiliary regions and main variants the parent volume fraction retained exceeds $1/2$. For an active region either the parent's ordinary integral exceeds one quarter of the parent volume or the rare integral on the actual subset does. In the former case Lemma~\ref{bandordinary} applies with $\eta=1/4$. In the latter use the same disjoint selection on full main parents, retaining an active variant for each retained parent. Apply Lemma~\ref{bandrare} at each occurrence and sum over the disjoint parent unions. This proves the claim. When no full marked parents are separately adjoined the constant is independent of $D_*$. The same estimate holds for $\B_+$ at each finite upper cutoff with a cutoff-dependent constant by the finiteness of contributing large main occurrences.

The averages of bounded truncations converge almost everywhere for a density basis by uniform approximation by simple functions. For a native $f$, apply the modular bound at any fixed threshold $\theta>0$ to the remainder $|f|\ind_{\{|f|>M\}}/\theta$. Its $w$-integral tends to zero since $w(s/\theta)\le C_\theta w(s)$. Let $M\to\infty$ and then $\theta\downarrow0$ through a countable sequence. This proves differentiation for $\B_0$ and also for $\B_+$, whose additional large main parents all have diameter greater than one.

For $\B_-$ use the following input on the fresh unmarked stage of depth $D$,
\[
      g_D=\sum_{j=1}^{J}\frac{e^{X_j}}{\sqrt D\,J W_j}
                         \ind_{E_j\times(0,1)^{d-1}} .
\]
Its $w$-integral is bounded uniformly and its average on every full label is at least $c\sqrt D$ for a fixed $c>0$. Each height $H_j=e^{X_j}/(\sqrt D\,J W_j)$ has $\ell(H_j)\lesssim\sqrt D W_j$ and the corresponding type occupies at most $2e^{-X_j}$. Indeed $X_j/\log X_j\le2\sqrt D W_j$ and the cost of each summand is $O(1/J)$. For a participating label at level $i$ the contribution from column $j$ to its average is at least a constant times
\[
       H_j e^{-X_j}\frac{2^i W_j}{M_i b_i}
                          =\frac{D2^i}{\sqrt D\,J}.
\]
There are $J/2^i$ participating columns for this label. The labels cover the unit cube off grid faces. Tile the unit cube at the fresh reciprocal-integer size, repeating $g_D$ rescaled in each tile and extending by zero. The resulting $G_D$ has the same cost and the same lower averages on the rescaled full parents.

Choose increasing depths $D(q)$ with witnessing diameters below $1/q$ and $\alpha_q=2q/(c\sqrt{D(q)})\le2^{-q}$. The union of the omitted faces of all these tilings and grids in $[0,1]^d$ is a countable union of null sets. At every $q$ cover this same null set by an open $O_q\subset(-1,2)^d$ with $w(q)|O_q|<2^{-q}$. Then
\[
 f=\sup_{q\ge1}\max\{\alpha_q G_{D(q)},q\ind_{O_q}\}
\]
has finite $w$-integral by $w(\alpha s)\le\alpha w(s)$ for $0\le\alpha\le1$ and summation, since $w$ is continuous and increasing. Redefine any infinite values on a null set, which changes none of the averages at any observation point. Off the faces the indicated full parents give averages at least $2q$ and on the faces arbitrarily small cubes in $O_q$ give averages at least $q$. Thus this same compactly supported native function differentiates almost everywhere for the first two bases and has infinite upper derivative throughout $[0,1]^d$ for the third. There is no conflict with \eqref{bandidentity}. The recovering subset in Lemma~\ref{bandrecover} may depend on the particular indicator, threshold and point. It need not recover all level sets of $f$ simultaneously.

\smallskip\noindent\emph{Energy and multiplicity of classes.}

Lemma~\ref{many19} applies directly. The tiled simple inputs on the parent unions have normalized $\Phi$-cost $O(1)$ and minimum average at least $c\sqrt D$. The large copies transfer the lists, and the required modular estimates were just proved. Thus the recurrent positive bases have vanishing energy at zero even without a cutoff, whereas the nonrecurrent positive bases have infinite unrestricted energy at every positive argument. A negative basis cannot be analytically equivalent to a positive one here because their native classes agree and the extrema at all cutoffs determine the limiting averages of real functions. The two positive groups cannot intersect as analytical classes either. Indeed equality of their unrestricted maximal estimates would give the same global modular bound, forcing the small-argument energy limit to coincide by the payoff argument of that lemma.

To see that the marked choices are distinguishable, take $D_*$ large enough for the following test. For a differing marked index use its fresh side $v$, cutoff $2\sqrt d\,v$ and the main input $g_{D_*}$ just constructed, scaled to $(0,v)^d$ and zero elsewhere. Call it $g$. We have $\int w(g)\le C v^d$, and the full labels yield averages at least $c\sqrt{D_*}$ almost everywhere in the cube. For the common family with no full main parents separately adjoined, the preceding uniform estimate applied to $2g/(c\sqrt{D_*})$ shows that the points with maximal average above $c\sqrt{D_*}/2$ have measure at most $C'v^d/\sqrt{D_*}$. The constants are independent of the marked depth.

The central halves of the ordinary horizontal cells times the transverse cube have measure at least $v^d/3$ for large $D_*$, since the total rare frequency is at most $2\sum_j e^{-X_j}$. Choose a point there outside this exceptional set. Larger main occurrences exceed the cutoff by \eqref{bandgap}. Smaller ones have diameter below $v/(32m)$, since the full parents may be described by the individual mesh cells of length $1/m$ in normalized coordinates. They cannot connect this point to the rare support of $g$. Thus the choice omitting those full labels has smaller upper extremum at the point. This works within each of the three groups and gives $\cc$ distinct classes in each. The countable approximation and relative puncture arguments of Appendix~\ref{coincidence} apply unchanged. In particular, diameter is preserved exactly under completion, and translations approximating added observation points preserve that same diameter. To keep recurrence, adjoin the chosen relative punctures at all scales of ordinary cubes. This finishes the proof of Theorem~\ref{bandmain}.\hfill$\square$

\begin{corollary}[Prescribing the coefficient on every nonempty restriction]\label{bandK}
Theorem~\ref{bandmain} holds with any prescribed $K\ge2^d$ in the equivalent for $\Phi_I$.
\end{corollary}
\begin{proof}
For $K=2^d$ keep the original bases. For $b=K/2^d>1$ adjoin to every member $R$ all finite unions of open boxes $S\subset R$ with $\diam S=\diam R$ and $|S|>|R|/b$. Denote the enlarged family by $\widetilde\B$. For each $I$,
\[
 M_{\widetilde\B,I}\ind_E=\min\{1,bM_{\B,I}\ind_E\},
 \qquad \Phi_{\widetilde\B,I}(t)=\Phi_{\B,I}(bt)\quad(t>1).
\]
The upper bound follows by volume comparison. If a parent is active at $1/(bt)$, the subset argument in Appendix~\ref{coincidence} gives strict activity at $1/t$. Append arbitrarily small neighborhoods of the observing point and a diametric pair in the closure, intersecting with the parent as in Lemma~\ref{bandrecover}. This proves the identities.

The new native cost is still comparable to $w$. All general averages of absolute values are bounded by $b$ times the corresponding parent averages. Thus the modular bounds persist, as does divergence by inclusion. Contraction and enlargement of parent lists carry their subsets along. The energy proof is unchanged. Choose the marked depth large enough depending on $b$ and apply the exceptional-set estimate at threshold $c\sqrt{D_*}/(2b)$ for the original common family. The same test distinguishes the choices because every new subset lies inside its parent and has the same diameter. In particular, smaller main parents still cannot connect the chosen point to the rare support, and larger parents remain outside the cutoff. Completion and puncturing may be performed after this enlargement. Common choices of punctures preserve the inclusions, and the corresponding lists before and after completion have identical normalized incidence measures.
\end{proof}

\section*{Acknowledgments}
The author conceived the research programme. AI tools assisted with mathematical deductions and manuscript preparation.

\end{document}